\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.85in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,xurl}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Heralded GHZ distillation on weighted hypergraphs: the exact rate--probability--fidelity surface, pure Bell separations with separated helpers, and conference key equivalence},
  pdfauthor={Jing Qian}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{apptheorem}{Theorem}[section]
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\newtheorem{example}[lemma]{Example}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\EE}{\mathbb{E}}

\newcommand{\cD}{\mathcal{D}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\iu}{\mathrm{i}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\partsub}{\mathrm{part}}
\newcommand{\LOCC}{\mathrm{LOCC}}
\newcommand{\SEP}{\mathrm{SEP}}
\newcommand{\GHZ}{\mathrm{GHZ}}
\newcommand{\CKA}{\mathrm{CKA}}
\newcommand{\Sym}{\operatorname{Sym}}

\title{\LARGE Heralded GHZ distillation on weighted hypergraphs:\\
the exact rate--probability--fidelity surface,\\
pure Bell separations with separated helpers,\\
and conference key equivalence}
\author{Jing Qian\thanks{\raggedright ORCID: \texttt{0009-0009-2961-3648}. 2020 Mathematics Subject Classification: Primary 81P45, 94A40; Secondary 81P94, 05C65, 15B48.}\\
\normalsize Independent Researcher}
\date{December 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
We determine the exact asymptotic rate--probability--fidelity surface $(R,E_p,E_F)$ for heralded Greenberger--Horne--Zeilinger (GHZ) distillation on arbitrary weighted multihypergraphs when every site is a recipient. Finite-round local operations and classical communication (LOCC) match trace-nonincreasing separable operations (SEP) across the entire surface, unifying deterministic capacity $\sigma$, stochastic LOCC rate $\lambda$, and the full intervening curve, while collapsing one-shot SEP versus LOCC-closure gaps asymptotically. Achievability pairs a sparse positive semidefinite star-check rank theorem (Appendix~\ref{app:sparse-psd}) with coherent integer score checks. Circuit sizes are polynomial per attempt throughout; under bounded supply rounding the overhead is $O(n^{1/2})$ in general, and $O(n^{1/t})$ whenever every $\le 2^{t-1}$ positive edges share a site ($O(n^{1/3})$ on five sites at positive cost). If $-\log p_n=nE+o(n)$ with $E>0$, independent trials need $2^{nE+o(n)}$ attempts on average.

With separated helpers ($T\subsetneq V$), the terminal-partition bound fails already on pure Bell-pair networks. Group Schmidt-slicing bounds show that one helper separates the heralded exponent ($D_T(2)=2$ versus $1$ on a five-site Bell windmill, whose full surface we determine), and we separate deterministic capacity from partition strength on a twelve-site Bell network and on an eight-site crossed hypergraph (Table~\ref{tab:summary-separations} gives the bounds). Conversely, at most two helpers always achieve $C=\tau$ on arbitrary weighted hypergraphs, general networks satisfy $C_{\GHZ}^{\LOCC} \ge \tau/b$ for maximum nonsingleton edge size $b$, and for three terminals on any helper forest terminal partitions govern the entire surface, making $(|T|,|V\setminus T|)=(4,1)$ sharp within helper forests. On the crossed family ($3/2\le w\le 3$) we determine exact cut cost $D_T(4)=(3-w)/3$ and prove $E_p+\frac{11}{3}E_F\ge\frac{11}{3}(R-4)+(3-w)/3$.

We rederive Nilsson's equivalence of public-transcript conference key and GHZ capacities with trusted helpers and prove the privacy-test extension of Theorems~\ref{thm:all-recipient}--\ref{thm:crossed}. Arbitrary finite exactly returned pure catalysts and $o(n)$ consumables preserve the exponent, exact-output, and vanishing-error capacity regions, whereas approximate-return catalysts break invariance. Finally, a quantitative rank-variety pencil lemma gives $F\le 31/32-1/(8s^2)$ at $K=s^2$ on the all-recipient binary Bell triangle, a four-site leaf network refutes universal literal-cut bit loss, and a triangle-removal obstruction rules out bounded simultaneous overhead for two bounded-support local maps even with complex cancellations.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

Consider a fixed finite multihypergraph on a vertex set $V$ of separated quantum laboratories, with a designated subset $T\subseteq V$ ($|T|\ge 2$) of recipients and independently supplied hyperedges $e$. Each hyperedge carries a normalized GHZ state $|G_e(D_e)\rangle = D_e^{-1/2}\sum_{a=0}^{D_e-1}|a\rangle^{\otimes e}$ with $\log D_e(n)=nw_e+o(n)$ for nonnegative real weights $w_e$ (all logarithms are base two). Under local operations and classical communication ($\LOCC$) or trace-nonincreasing separable success maps ($\SEP$), the laboratories aim to herald a shared $|T|$-party GHZ state $|G_T(M_n)\rangle$ at asymptotic rate $R=\lim_{n\to\infty} n^{-1}\log M_n$, with success probability $p_n>0$ and conditional squared overlap fidelity $F_n$, priced by budgets $E_p, E_F$ bounding the limsup exponents $\limsup_n (-n^{-1}\log p_n)$ and $\limsup_n (-n^{-1}\log F_n)$ from above.

For a partition $\pi$ of all sites $V$, write $t_e(\pi)=|\{J\in\pi : J\cap e\ne\varnothing\}|$ for the number of blocks meeting $e$ and
\[
  c_w(\pi)=\sum_e w_e\bigl(t_e(\pi)-1\bigr).
\]
Call $\pi$ a \emph{terminal partition} if every block of $\pi$ meets $T$. Define the minimum terminal cut, partition strength, and partition deficit function by
\[
  \lambda_T = \min_{|\pi|=2} c_w(\pi), \qquad
  \tau = \min_{|\pi|\ge 2} \frac{c_w(\pi)}{|\pi|-1}, \qquad
  d_{\partsub}(x) = \max_{\pi}\bigl\{(|\pi|-1)x - c_w(\pi)\bigr\},
\]
where the minima range over terminal partitions with the stated block counts and the maximum includes the trivial one-block partition $\pi=\{V\}$ (which gives $0$). When $T=V$ we write $\lambda,\sigma,d_w$ in place of $\lambda_T,\tau,d_{\partsub}$.

Prior work has determined several endpoints and special cases of this landscape. When $T=V$, Vrana and Christandl~\cite{VranaChristandl2017} identified the stochastic LOCC (SLOCC) rate as the minimum bipartite cut $\lambda$ (where success need only be positive), Sun~\cite{Sun2026} established the all-user deterministic GHZ and conference key agreement ($\CKA$) capacity $\sigma$ with finite-block zero-error achievability, and Shekhar and Elkouss~\cite{ShekharElkouss2026} proved the deterministic squared-fidelity upper bound $F_n\le\min(1,2^{n\sigma-k_n})$ for $n$ copies of fixed maximally entangled pair links (more generally replacing $n\sigma$ by the partition strength computed from the actual $\log D_e(n)$, for which deterministic rate achievability and embedding give the matching exponent $(R-\sigma)_+$), and a strong converse above the entropy-weighted threshold for general independent pure pair links. For designated recipients in pair-link networks, Ishihara, Roga, and Takeoka~\cite{IshiharaRogaTakeoka2026} give a terminal-partition capacity upper bound (Theorem~5) and examine a network repeater (Theorem~6).

With separated helpers, Pathegama and Bhattacharya~\cite{PathegamaBhattacharya2026} proved that for $2\le |T|\le |V|$, the classical partition-based Csisz\'ar--Narayan secret key bound is tight for every finite-alphabet discrete memoryless multiple source if and only if $|T|\in\{2,|V|-2,|V|-1,|V|\}$. For Bell-pair multigraphs with at most two helpers, Nilsson~\cite{Nilsson2026TwoHelpers} applies his integer packing theorem~\cite{Nilsson2026Packing} to obtain deterministic yield $\lfloor\tau\rfloor$; he also treats independent uses of pure bipartite links conditional on finite public flags, and his three-helper example gives tree rate at most $9/5$ and coherent coding yield $\tau=2$.

Two further results settle special cases. On $n$ copies of the Bell triangle, Pei~\cite{Pei2026} proves that every trace-preserving separable channel has squared fidelity at most $\min(1,2^{3n/2-m})$ with $m$ GHZ states, which gives the deterministic rate $3/2$ and the optimal exponent above it. For two terminals and copies of an arbitrary fixed pure state, Yan and Gan~\cite{YanGan2026} determine the optimal success and failure exponents with separated helpers under $\LOCC$ and $\SEP$, and treat exact catalysis on success. Theorem~\ref{thm:all-recipient}(c) below concerns the special case of uniform hyperedges, with general weight sequences and a joint probability and fidelity budget.

In addition, Bug\'ar and Vrana~\cite{BugarVrana2025} studied error exponents arising from tensor degenerations, Su~\cite{Su2026} proved a strict one-shot gap between complete separable instruments and the closure of LOCC on the doubled four-cycle, Liu~\cite{Liu2026} studies the conditional squared-fidelity exponent for common-label controlled pure pair links, and Nilsson~\cite{Nilsson2026} established trusted-helper pure-input CKA/GHZ equivalence together with, on a seven-site crossed Bell graph at internal weight $w=2b$, stabilizer rate $23/6$ and an unrestricted public-LOCC loss of at least $\tfrac{1}{2}\log b - O(1)$ bits for performance bounded away from zero (allowing limiting rate~$4$, which is not resolved here).

In this paper we resolve the full three-dimensional $(R,E_p,E_F)$ phase diagram for $T=V$ on arbitrary weighted multihypergraphs, establish the sharp structural boundary between partition sufficiency and genuine separated-helper obstructions when $T\subsetneq V$, prove catalytic and conference-key equivalences, and analyze finite-length overhead and tight-cut obstructions. Table~\ref{tab:summary-separations} summarizes the three flagship separated-helper counterexamples proved below.

\begin{table}[!htbp]
\centering
\caption{Separated-helper networks where the terminal-partition prediction fails. All bounds persist with arbitrary finite exactly returned pure catalysts or consumable $o(n)$-bit auxiliary supplies.}
\label{tab:summary-separations}
\smallskip
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.41\textwidth}@{}}
\toprule
Network & Partition prediction & Proved result \\
\midrule
Two unit Bell triangles sharing one helper ($5$ sites) & $d_{\partsub}(2)=1$ & $D_T(2)=2$ (full surface exact) \\
\addlinespace[3pt]
Nine terminals in $3$ groups, $3$ independent helpers & $\tau=7/2$ & $\frac{33}{10}\le C_{\CKA}=C_{\GHZ}^{\LOCC}\le C_{\GHZ}^{\SEP}\le \frac{66}{19}$ \\
\addlinespace[3pt]
Crossed network $H_8$ ($4$ terminals, $4$ helpers) & $\tau=4$, $d_{\partsub}(4)=0$ & $D_T(4)=\frac{1}{3}$, $\frac{23}{6}\le C_{\CKA}=C_{\GHZ}^{\LOCC}\le C_{\GHZ}^{\SEP}\le \frac{43}{11}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Statement of main results}\label{subsec:main-results}

Write $D_T(R)$ for the infimum (with $\inf\varnothing=+\infty$, for the indicated operational class) of achievable probability exponents $E_p$ with exact success output ($F_n=1$ on success), $E_F^*(R,P)$ for the infimum of achievable fidelity exponents $E_F$ under probability budget $E_p\le P$, and $E_p^*(R,f)$ for the infimum of achievable probability exponents under fidelity budget $E_F\le f$. Capacity $C_{\GHZ}$ refers to unconditional ($p_n=1$) vanishing-error ($F_n\to 1$) rates, and $C_{\CKA}$ to public-transcript conference key capacity with trusted helpers (Section~\ref{sec:model}).

\begin{theorem}[All-recipient surface, two-terminal routing, and recursive overhead]\label{thm:all-recipient}
Let $H=(V,E,w)$ be a fixed finite weighted multihypergraph with $\log D_e(n)=nw_e+o(n)$ ($w_e\ge 0$).
\begin{enumerate}
\item[(a)] \emph{(One-shot SEP partition converse, valid for any $T\subseteq V$.)} At fixed length $n$, write $c_{\log D}(\pi)=\sum_e (\log D_e(n))(t_e(\pi)-1)$ and $\lambda_{T,\log D}=\min_{|\pi|=2} c_{\log D}(\pi)$. For every terminal partition $\pi$ into $t\ge 2$ blocks and every SEP success map producing target dimension $M\ge 1$ (including mixed outputs),
\[
  p(MF)^{t-1} \le 2^{c_{\log D}(\pi)}, \qquad MF \le 2^{\lambda_{T,\log D}}.
\]
\item[(b)] \emph{(Exact all-recipient surface.)} When $T=V$, define for $P\ge 0$
\[
  s_w(P) = \min\Bigl\{\lambda,\; \min_{|\pi|\ge 2} \frac{c_w(\pi)+P}{|\pi|-1}\Bigr\}.
\]
For all finite $R,P,f\ge 0$, both $\SEP$ and finite-round $\LOCC$ of polynomial circuit size per attempt give
\begin{gather*}
  D_V(R) = \begin{cases} d_w(R) & 0\le R\le\lambda,\\ +\infty & R>\lambda, \end{cases}
  \qquad
  E_F^*(R,P) = \bigl(R - s_w(P)\bigr)_+, \\
  E_p^*(R,f) = \begin{cases} d_w\bigl((R-f)_+\bigr) & R-f\le\lambda,\\ +\infty & R-f>\lambda, \end{cases}
\end{gather*}
where $x_+=\max(x,0)$. In particular, deterministic protocols ($p_n=1$) attain $E_F^*(R,0)=(R-\sigma)_+$, and zero fidelity exponent costs exactly as much as exact heralded output ($E_p^*(R,0)=D_V(R)$).
\item[(c)] \emph{(Two recipients with arbitrary helpers.)} When $|T|=2$, both $\SEP$ and finite-round $\LOCC$ give $D_T(R)=0$ for $0\le R\le\lambda_T$, $D_T(R)=+\infty$ for $R>\lambda_T$, and $E_F^*(R,P)=(R-\lambda_T)_+$ for every $P\ge 0$.
\item[(d)] \emph{(Recursive finite-length overhead for $T=V$.)} Fix an integer $t\ge 2$; if $t>2$, assume every collection of at most $2^{t-1}$ positive-weight edges has a common site. For bounded rounding errors $\log D_e(n)=nw_e+O(1)$ and any $0\le r\le\lambda$, there is an exact finite-round $\LOCC$ protocol of polynomial circuit size per attempt with integer target dimension $K=2^k$ satisfying
\[
  nr - O(n^{1/t}) \le k \le nr, \qquad -\log p \le n d_w(r) + O(n^{1/t}).
\]
When $d_w(r)=0$, deterministic protocols ($p=1$) achieve $k=nr-O(1)$. For $r<\lambda$, exact target length $k=\lfloor nr\rfloor$ is attained for all sufficiently large $n$ with $-\log p\le nd_w(r)+O(n^{1/t})$. Five sites with one unit edge omitting each site achieve $d_w(4)=1$ with $O(n^{1/3})$ overhead.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:all-recipient}(b) relies on a real sparse positive semidefinite star-check rank theorem (Theorem~\ref{thm:sparse-psd-app} in Appendix~\ref{app:sparse-psd}), which converts the partition deficit into an exact rank count of independent local linear checks and supplies a sparse integer Gram matrix $\Sigma=C^\top C$ whose zero pattern lets the global quadratic score split locally across vertices. It also implies that on the doubled four-cycle, where Su~\cite{Su2026} found a strict one-shot separation between complete separable instruments and the closure of $\LOCC$, the entire asymptotic surface collapses to $E_F^*(R,P)=(R-\min\{4,(8+P)/3\})_+$ for both classes (Example~\ref{ex:doubled-c4}).

In contrast, when $T\subsetneq V$, separated helpers create genuine separations even when every edge is a two-party Bell pair. Form the \emph{helper graph} on $V\setminus T$ by joining two helpers whenever some hyperedge contains both.

\begin{theorem}[Group bounds, pure Bell separations, and sharp helper thresholds]\label{thm:helpers}
\leavevmode
\begin{enumerate}
\item[(a)] \emph{(Group Schmidt-slicing inequalities.)} Drop singleton edges and partition $T$ into $a\ge 2$ nonempty groups of sizes $s_1,\dots,s_a$ ($s=\sum_j s_j$). Assume every edge is either internal to one group with at least two terminals or a Bell pair between a terminal and a helper, and helpers are independent (no edge connects two helpers). Let $N_v$ be the product of input edge dimensions at terminal $v$, $L_j$ the product of internal edge dimensions in group $j$, and $B=\prod_{v\in T} N_v / \prod_{j=1}^a L_j$. Then every $\SEP$ success map satisfies
\[
  p(KF)^s \le B.
\]
If every helper touches exactly two distinct groups (forming a loopless multigraph on groups, allowing parallel helpers), then additionally
\[
  p(KF)^{s+a/2-1} \le B.
\]
\item[(b)] \emph{(One-helper pure Bell exponent separation.)} Take $g\ge 2$ disjoint terminal pairs $(u_i,v_i)$ and one helper $h$, with unit Bell edges $hu_i,hv_i,u_iv_i$. Then $d_{\partsub}(2)=g-1$, whereas for both $\LOCC$ and $\SEP$,
\[
  D_T(x)=g(2x-3)_+ \quad (0\le x\le 2), \qquad
  E_F^*(R,P)=\bigl(R-\min\{2,\; 3/2+P/(2g)\}\bigr)_+,
\]
and $D_T(x)=+\infty$ for $x>2$. At $g=2$, $D_T(2)=2>1=d_{\partsub}(2)$.
\item[(c)] \emph{(Three-independent-helper pure Bell capacity separation.)} Take three groups of $g\ge 3$ terminals and three independent helpers, one for each pair of groups, joined by unit Bell links to all $2g$ terminals of its two groups. Assign every internal clique edge within each group weight $S/\binom{g}{2}$, where $R_0=g+1/2$ and $S=gR_0+1/2-2g$. Setting $m=3(2g+S)$, the partition strength is $\tau=R_0$, yet
\[
  \frac{m}{3g+1} \le C_{\GHZ}^{\LOCC} \le C_{\GHZ}^{\SEP} \le \frac{m}{3g+1/2} < R_0,
\]
and at rate $R_0$, $E_p+(3g+1/2)E_F \ge (g-5/2)/2$. At $g=3$, $\tau=7/2$ while $33/10 \le C_{\GHZ}^{\LOCC} \le C_{\GHZ}^{\SEP} \le 66/19$.
\item[(d)] \emph{(Sharp helper thresholds.)} Over arbitrary weighted multihypergraphs:
\begin{itemize}
\item With at most two helpers ($|V\setminus T|\le 2$), exact deterministic $\LOCC$ protocols achieve capacity $C_{\GHZ}^{\LOCC}=C_{\GHZ}^{\SEP}=\tau$ for all edge sizes. With any number of helpers, $C_{\GHZ}^{\LOCC}\ge \tau/b$ where $b$ is the maximum size of a nonsingleton edge (and $C_{\GHZ}=\tau=0$ if no such edge exists).
\item If $|T|=3$ and the helper graph is a forest, then writing $U$ for the minimum three-block terminal partition cost, both $\LOCC$ and $\SEP$ satisfy
\[
  D_T(x)=(2x-U)_+ \quad (0\le x\le\lambda_T), \qquad
  E_F^*(R,P)=\bigl(R-\min\{\lambda_T,\; (U+P)/2\}\bigr)_+,
\]
with $D_T(x)=+\infty$ for $x>\lambda_T$. Thus, among helper forests (including independent helpers), the exact counts guaranteeing the partition surface are $|T|\le 3$ or $|V\setminus T|=0$; $(|T|,|V\setminus T|)=(4,1)$ is sharp.
\end{itemize}
\end{enumerate}
\end{theorem}

Next we analyze a crossed hypergraph family inspired by Nilsson's seven-site graph~\cite{Nilsson2026}, obtained by duplicating one recipient into a set $B_*$ of $m_B\ge 2$ separate recipients sharing common labels on the two incident hyperedges.

\begin{theorem}[The crossed family at its cut]\label{thm:crossed}
Let $T=\{A,C\}\cup B_*$ ($|B_*|\ge 2$) and $V\setminus T=\{r,s,p,q\}$. Give the six outer edges $Ar,As,B_*s,B_*q,Cp,Cr$ weight $2$, the internal edges $ps,qr,rs$ weight $1$, and $pq$ weight $w\in[3/2,3]$ (each $B_*$ edge carries a single shared label across $B_*$). Then $\lambda_T=4$, $\tau=\min(4,3+w/2)$, and every $\SEP$ protocol obeys
\[
  E_p + \tfrac{11}{3} E_F \ge \tfrac{11}{3}(R-4) + \frac{3-w}{3}.
\]
Moreover, finite-round $\LOCC$ achieves exact cut cost
\[
  D_T(4) = \frac{3-w}{3} \qquad (3/2\le w\le 3)
\]
and deterministic rate $4-(3-w)/6$. In particular, for the eight-site network $H_8$ ($|B_*|=2, w=2$), $\tau=4$ and $d_{\partsub}(4)=0$, whereas $D_T(4)=1/3$ and $23/6 \le C_{\GHZ}^{\LOCC} \le C_{\GHZ}^{\SEP} \le 43/11$.
\end{theorem}

Our fourth theorem extends the entire framework to private states, public conference key agreement, and arbitrary exact pure catalysis or sublinear consumable assistance.

\begin{theorem}[Private states, conference key equivalence, and catalysis]\label{thm:cka-catalysts}
\leavevmode
\begin{enumerate}
\item[(a)] \emph{(Privacy-test extension for SEP.)} For any pure network input and any private-state target with arbitrary (possibly nonlocal) shield unitaries $U_i$ and privacy-test projection $\Pi$, local controlled Fourier shield erasure converts any $\SEP$ protocol with conditional privacy-test probability $\tr(\Pi\rho)$ into a $\SEP$ GHZ protocol at the same success probability $p$ and squared GHZ fidelity at least $\tr(\Pi\rho)$. Consequently, all $\SEP$ inequalities in Theorems~\ref{thm:all-recipient}--\ref{thm:crossed} hold with $F$ replaced by $\tr(\Pi\rho)$ and unchanged constants.
\item[(b)] \emph{(Public LOCC conference key equivalence.)} On any known finite-dimensional pure input with $h$ separated trusted helpers, a public-transcript $\LOCC$ protocol producing a $K$-ary conference key within total variation distance $\epsilon$ of a uniform key independent of the transcript converts by local operations and public communication into a GHZ state of any dimension $1\le J\le K$ with squared fidelity at least
\[
  1 - 2\sqrt{2\epsilon} - 2\sqrt{3^h J/K}
\]
(at the same success probability if conditioned on a public success flag). Hence vanishing-error public $\LOCC$ conference key and GHZ capacities coincide: $C_{\CKA}=C_{\GHZ}^{\LOCC}$.
\item[(c)] \emph{(Catalysis and sublinear supplies.)} On any weighted multihypergraph with arbitrary $T\subseteq V$, allowing either arbitrary finite-dimensional exactly returned pure catalysts (at each length $n$) or consumable auxiliary states of total dimension $S_n$ with $\log S_n=o(n)$ leaves unchanged the achievable exponent region $(R,E_p,E_F)$, the exact-output region ($F_n=1$), and the unconditional vanishing-error capacities $C_{\CKA}, C_{\GHZ}^{\LOCC}, C_{\GHZ}^{\SEP}$. In contrast, linear log dimension with vanishing return error already changes the exponent and heralded exact-output regions, while the vanishing-error capacity counterexample in Example~\ref{ex:embezzle} uses superlinear log dimension (even on disconnected terminals).
\item[(d)] \emph{(Direct fixed-length catalytic converses.)} For each of the four finite-length inequalities in Theorem~\ref{thm:helpers}(a) and Section~\ref{sec:crossed} written as $p(KF)^\nu \le Q$, consuming a joint auxiliary state of total dimension $L$ satisfies $p(KF/L)^\nu \le Q$ (and $p(KF)^s \le LB$ for the first group bound), while exact pure return recovers $p(KF)^\nu \le Q$ with no loss at fixed length. In particular, the capacity intervals in Table~\ref{tab:summary-separations} hold for $C_{\CKA}=C_{\GHZ}^{\LOCC}\le C_{\GHZ}^{\SEP}$ with arbitrary exact pure catalysts or $o(n)$-bit consumables.
\end{enumerate}
\end{theorem}

Finally, we investigate finite-length cut obstructions and the gap between $O(n^{1/2})$ and $O(1)$ overhead on the binary Bell triangle.

\begin{theorem}[Quantitative cut gaps, literal-cut achievability, and triangle obstructions]\label{thm:finite-cuts}
\leavevmode
\begin{enumerate}
\item[(a)] \emph{(Quantitative three-block cut test.)} Let $\pi=\{V_1,V_2,V_3\}$ be a terminal partition. Let $a,b,c,h$ be the products over edges whose sets of incident blocks are exactly $\{1,2\},\{1,3\},\{2,3\},\{1,2,3\}$, respectively (empty products~$1$), and put
\[
  M = h \min_{\substack{0\le j\le\min(a,b)\\ j\in\ZZ}} \bigl\{(a-j)(b-j)+cj\bigr\}.
\]
Then every successful $\SEP$ map at target dimension $K\ge 1$ satisfies
\[
  1 - F \ge \frac{(K-M)_+\bigl((K-M)_+ + 1\bigr)}{2K^2},
\]
independent of $p>0$. For the binary Bell triangle with side $s=2^n$ ($n\ge 1$), all three triangle sites as recipients, and $K=s^2$, this gives $1-F \ge \frac{1}{32}+\frac{1}{8s^2}$, so vanishing error at rate $2$ forces $K\le (\frac{3}{4}+o(1))s^2$ and loses at least one whole bit for binary targets.
\item[(b)] \emph{(Exact literal-cut attainment despite positive cut cost.)} Positive exact cost $d_w(\lambda)>0$ at the minimum cut does not force a literal bit loss below $\lambda n$. On an all-terminal triangle with $D_{AB}=D_{AC}=D_{BC}=2^{20n}$ and a fourth terminal attached by a link $D_{AD}=2^{31n}$ (binary weights $(20,20,20;31)$), $\sigma=30$, $\lambda=31$, and $d_w(31)=2$, yet exact positive-probability $\LOCC$ achieves literal $31n$ bits for every $n\ge 1$, and achieves literal $31n$ bits with leading probability cost $2n+O(\sqrt{n})$ for all sufficiently large $n$.
\item[(c)] \emph{(Bounded-support Bell-triangle obstruction allowing cancellations.)} On the binary Bell triangle of side $s=2^n$ with all three triangle sites as recipients, suppose that on each refined successful branch two of the three local matrices (which may vary by branch) have at most $b$ nonzero entries per row and per column in the edge and corrected target bases, for a fixed integer $b\ge 1$, while the third matrix is arbitrary and all entries are arbitrary complex numbers. Then $K=\Omega(s^2)$, $p=\Omega(1/s)$, and $F\to 1$ cannot hold simultaneously.
\end{enumerate}
\end{theorem}

\subsection{Relation to prior results and organization}\label{subsec:prior-art}

Table~\ref{tab:prior-art} situates Theorems~\ref{thm:all-recipient}--\ref{thm:finite-cuts} relative to the existing literature.

\begin{table}[p]
\centering
\caption{Overlap with and distinctions from prior work.}
\label{tab:prior-art}
\smallskip
\scriptsize
\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.71\textwidth}@{}}
\toprule
Prior work & Overlap and distinction \\
\midrule
Pathegama--Bhattacharya~\cite{PathegamaBhattacharya2026} & For $2\le |T|\le |V|$, the classical Csisz\'ar--Narayan partition bound is tight for every finite-alphabet DMMS iff $|T|\in\{2,|V|-2,|V|-1,|V|\}$. Proposition~\ref{prop:two-helpers} gives a coherent hypergraph construction and quantum converse extending $\le 2$-helper tightness to arbitrary weighted hypergraphs, while Theorem~\ref{thm:helpers}(c) proves strict linear-rate quantum failure at three independent helpers on pure Bell pairs. \\
\addlinespace[1.5pt]
Nilsson~\cite{Nilsson2026TwoHelpers,Nilsson2026Packing} & For Bell multigraphs with at most two helpers, applies his integer packing theorem~\cite{Nilsson2026Packing} to obtain deterministic yield $\lfloor\tau\rfloor$, and treats independent uses of pure bipartite links conditional on finite public flags; his three-helper example gives tree rate at most $9/5$ and coherent coding yield $\tau=2$. Here Proposition~\ref{prop:two-helpers} handles arbitrary hyperedges (a shared label meeting $t$ blocks costs $t-1$, unlike a choice of pair), Theorem~\ref{thm:helpers}(c) separates operational capacity below $\tau$ at three independent helpers, and Theorem~\ref{thm:helpers}(b) separates heralded exponents at one helper. \\
\addlinespace[1.5pt]
Vrana--Christandl~\cite{VranaChristandl2017} & All-party SLOCC rate equals $\lambda$ (positive success only). Theorem~\ref{thm:all-recipient}(b) prices the success exponent and full intervening fidelity tradeoff. \\
\addlinespace[1.5pt]
Bug\'ar--Vrana~\cite{BugarVrana2025} & Optimizes error exponents of protocols from algebraic degenerations. Here converses apply to all $\SEP$ maps, while Proposition~\ref{prop:degen-norm} analyzes diagonal filter normalization on the Bell triangle. \\
\addlinespace[1.5pt]
Sun~\cite{Sun2026} & Establishes all-user deterministic GHZ and CKA capacity $\sigma$ with finite-block zero-error achievability. Theorem~\ref{thm:all-recipient} extends to positive heralding costs and arbitrary weight sequences, gives a converse for every recipient set, and determines the surface for all recipients or two recipients. \\
\addlinespace[1.5pt]
Shekhar--Elkouss~\cite{ShekharElkouss2026} & Proves the deterministic squared-fidelity upper bound $F_n\le\min(1,2^{n\sigma-k_n})$ for $n$ copies of fixed maximally entangled pair links (more generally using the strength computed from the actual $\log D_e(n)$; matching exponent $(R-\sigma)_+$ via rate achievability and embedding), and a strong converse above the entropy-weighted threshold for general independent pure pair links. Theorem~\ref{thm:all-recipient} retains success probability for arbitrary uniform hyperedges and attains every budget. \\
\addlinespace[1.5pt]
Ishihara--Roga--Takeoka~\cite{IshiharaRogaTakeoka2026} & For designated recipients in pair-link networks, give a terminal-partition capacity upper bound (Theorem~5) and examine a network repeater (Theorem~6). Theorem~\ref{thm:all-recipient}(a) gives a one-shot heralded $\SEP$ inequality for arbitrary weighted hypergraphs, while Theorems~\ref{thm:helpers}--\ref{thm:crossed} prove strict gaps below the partition bound. \\
\addlinespace[1.5pt]
Su~\cite{Su2026} & For integer $d\ge 2$ the optimal exact one-shot success probability at target $d^3$ over complete separable instruments is $(d^4-1)/(d^5-1)$, strictly above the $\LOCC$-closure optimum. Example~\ref{ex:doubled-c4} shows the entire asymptotic surface coincides for both classes. \\
\addlinespace[1.5pt]
Nilsson~\cite{Nilsson2026} & Establishes trusted-helper pure-input CKA/GHZ equivalence (lower bound $1-\sqrt{2\epsilon-\epsilon^2}-2\sqrt{2^h J/K}$), the Bell-basis mechanism, and on a seven-site crossed Bell graph at $w=2b$ stabilizer rate $23/6$ and unrestricted public-LOCC loss $\ge\frac{1}{2}\log b-O(1)$ bits (allowing limiting rate~$4$, not resolved here). Theorem~\ref{thm:crossed} studies a duplicated hypergraph family (cut cost $1/3$, $C\le 43/11$ at $w=2$); Theorem~\ref{thm:helpers}(b)--(c) give pure Bell gaps on the windmill and three-group networks; Theorem~\ref{thm:cka-catalysts}(a) treats $\SEP$ privacy tests directly, while (b) rederives the capacity equivalence with real signs. \\
\addlinespace[1.5pt]
Liu~\cite{Liu2026} & Studies the conditional squared-fidelity exponent for common-label controlled pure pair links. For three fixed uniform Bell links of total weight $C$ and min-cut $u$, Theorem~\ref{thm:all-recipient} gives $E_F^*(R,P)=(R-\min\{u,(C+P)/2\})_+$. Here independent uniform hyperedges allow any number of sites and separated helpers. \\
\addlinespace[1.5pt]
Lov\'asz--Saks--Schrijver~\cite{LovaszSaksSchrijver1989,LovaszSaksSchrijver2000} & Supply the connectivity threshold and corrected order argument for general-position orthogonal representations. Appendix~\ref{app:sparse-psd} gives a self-contained polynomial-identity adaptation producing rational witnesses and adds tangent-lifting and relation-differentiation steps for sparse PSD star-check ranks. \\
\addlinespace[1.5pt]
Kopparty--Moshkovitz--Zuiddam~\cite{KoppartyMoshkovitzZuiddam2023}; Vengrovski~\cite{Vengrovski2026} & Provide the geometric-rank framework and the stronger exact square subrank bound $s(s+1)/2$. Theorem~\ref{thm:finite-cuts}(a) establishes quantitative distance for approximate outputs on three-block terminal partitions of the hypergraph. \\
\bottomrule
\end{tabular}
\end{table}
\clearpage

Section~\ref{sec:model} specifies the operational model and proves the one-shot $\SEP$ partition converses. Section~\ref{sec:all-recipient} proves Theorem~\ref{thm:all-recipient} via the integer score protocol, finite-field deterministic endpoint, recursive coherent-carry checks, finite cone decomposition, and two-terminal flow routing. Section~\ref{sec:helpers} proves Theorem~\ref{thm:helpers} (group bounds, pure Bell counterexamples, local linear announcements, cover duality, two-helper capacity, and the three-terminal helper-forest surface). Section~\ref{sec:crossed} proves Theorem~\ref{thm:crossed} on the crossed family. Section~\ref{sec:cka-catalysts} proves Theorem~\ref{thm:cka-catalysts} on private states, public conference keys, and catalysis. Section~\ref{sec:finite-cuts} proves Theorem~\ref{thm:finite-cuts}, including the self-contained complex cone proof and the triangle-removal obstruction. Section~\ref{sec:verify} describes the standalone exact verification script \texttt{verify\_paperA.py}. Appendix~\ref{app:sparse-psd} gives the self-contained proof of the real sparse positive semidefinite star-check rank theorem.

\section{Model, notation, and one-shot partition converses}\label{sec:model}

Throughout the paper, all logarithms are base~$2$, with $-\log 0 = +\infty$, and $x_+ = \max(x,0)$.

\subsection{Weighted multihypergraphs and operational classes}\label{subsec:model-def}

Fix a finite set $V$ of separated laboratories (sites), a terminal subset $T\subseteq V$ of recipients with $|T|\ge 2$, and a finite list $E$ of nonempty hyperedges $e\subseteq V$ (parallel edges are allowed and use distinct registers). At block length $n\ge 1$, each hyperedge $e$ independently supplies the normalized uniform GHZ state
\[
  |G_e(D_e)\rangle = D_e^{-1/2}\sum_{a=0}^{D_e-1} |a\rangle^{\otimes e},
\]
with one $D_e$-dimensional register at each site in $e$ in a fixed order, where $D_e=D_e(n)\ge 1$ is an integer satisfying
\[
  \log D_e(n) = n w_e + o(n)
\]
for fixed nonnegative real weights $w_e\ge 0$. For $n$ copies of fixed integer dimensions $d_e\ge 1$, we have $D_e(n)=d_e^n$ and $w_e=\log d_e$; a general realization for real weights is $D_e(n)=2^{\lfloor nw_e\rfloor}$. Singleton hyperedges ($|e|=1$) are purely local states and may be prepared or discarded locally at no cost.

For any partition $\pi$ of $V$, recall $t_e(\pi)=|\{J\in\pi : J\cap e\ne\varnothing\}|$ and $c_w(\pi)=\sum_e w_e(t_e(\pi)-1)$. A \emph{terminal partition} is a partition of all sites $V$ in which every block meets $T$. Merging any helper-only block (disjoint from $T$) into a terminal block never increases $c_w(\pi)$ and preserves the number of terminal-bearing blocks; therefore maximizing $(t_T(\pi)-1)x - c_w(\pi)$ over arbitrary partitions of $V$ (with $t_T(\pi)=|\{J\in\pi:J\cap T\ne\varnothing\}|$) coincides with $d_{\partsub}(x)=\max_\pi \{(|\pi|-1)x-c_w(\pi)\}$ over terminal partitions, including the trivial partition $\{V\}$. Write $\lambda_T=\min_{|\pi|=2}c_w(\pi)$ and $\tau=\min_{|\pi|\ge 2}c_w(\pi)/(|\pi|-1)$ over terminal partitions, and $\lambda,\sigma,d_w$ when $T=V$. (For designated recipients in pair-link networks, Ishihara, Roga, and Takeoka~\cite[Theorem~5]{IshiharaRogaTakeoka2026} give a terminal-partition capacity upper bound; Theorem~\ref{thm:all-recipient}(a) establishes the one-shot heralded $\SEP$ inequality for arbitrary weighted hypergraphs.)

A \emph{separable ($\SEP$) success map} is a trace-nonincreasing completely positive map with product Kraus operators $K_z=\bigotimes_{v\in V} K_{z,v}$ satisfying $\sum_z K_z^* K_z \le I$, mapping the network input registers to output registers at $T$ (and possibly local discarded environments at all sites, which may be read out in product bases so that helpers have scalar outputs and terminal maps go directly to the target registers). In finite dimensions, finite sums suffice for general integral representations of separable maps: vectorizing each product matrix and forming its outer product specifies the map by its entries; the set of normalized product projectors is compact as the continuous image of a product of unit spheres, so by Carath\'eodory's theorem (moving coefficients along an affine dependence among more than $b+1$ points in real dimension $b$ until one first hits zero) its convex hull is compact, and normalizing any integral produces a point in this hull, hence a finite decomposition with the same completeness inequality. Every finite-round $\LOCC$ protocol (using discrete, at most countable classical message alphabets per round---or standard Borel alphabets as handled via direct integrals in Section~\ref{subsec:cka-equiv}---and local quantum instruments with no free coherent communication) produces such a refined product-Kraus record upon multiplying the local operators along each classical transcript; completeness follows by summing backwards through the local measurements. Circuit sizes are measured per attempt throughout. All upper bounds allow arbitrary discarded failure branches and mixed successful outputs.

For an integer target dimension $M=M_n\ge 1$, set $k_n=\log M_n$ (which may be real; binary constructions in Section~\ref{sec:all-recipient} produce integer bit counts $k_n$ and hence powers of two). Let $\rho_n^{\mathrm{succ}}=\sum_z K_z|\Psi_{\mathrm{in}}\rangle\langle\Psi_{\mathrm{in}}|K_z^*$ be the unnormalized successful state after all local corrections, with success probability $p_n=\tr(\rho_n^{\mathrm{succ}})>0$ and conditional squared GHZ fidelity
\[
  F_n = \frac{1}{p_n}\langle G_T(M_n)|\rho_n^{\mathrm{succ}}|G_T(M_n)\rangle \in [0,1]
\]
(without a square root). A triple $(R,E_p,E_F)\in [0,\infty)\times[0,\infty]^2$ is achievable (for the indicated operational class) if there exist protocols with $k_n/n\to R$, $\limsup_n (-n^{-1}\log p_n)\le E_p$, and $\limsup_n (-n^{-1}\log F_n)\le E_F$. Exact-output distillation requires $F_n=1$ on success, giving the optimal probability cost $D_T(R)$; with $\inf\varnothing=+\infty$ for the indicated operational class, the optimal fidelity and probability exponents are
\[
  E_F^*(R,P)=\inf\{E_F : (R,P,E_F)\text{ achievable}\}, \quad
  E_p^*(R,f)=\inf\{E_p : (R,E_p,f)\text{ achievable}\}.
\]
Unconditional GHZ capacity $C_{\GHZ}^{\LOCC}$ (respectively $C_{\GHZ}^{\SEP}$) is the supremum of rates $R$ achievable with trace-preserving operations ($p_n=1$) and vanishing error ($F_n\to 1$). For public-transcript conference key agreement ($\CKA$), the laboratories run a finite-round $\LOCC$ protocol with public classical communication (over discrete, or standard Borel, message alphabets) and trusted helpers (no eavesdropper sees private local workspaces); $C_{\CKA}$ is the supremum of rates $R=\lim_n n^{-1}\log K_n$ for which the joint distribution of the terminal key outputs and the public transcript has vanishing total variation distance from a unanimous uniform key on $[K_n]$ independent of the public transcript.

\subsection{One-shot SEP partition converses}\label{subsec:one-shot-sep}

We now prove Theorem~\ref{thm:all-recipient}(a) and deduce the converse half of Theorem~\ref{thm:all-recipient}(b)--(c).

\begin{proof}[Proof of Theorem~\ref{thm:all-recipient}(a)]
Fix a length $n$, write $D_e=D_e(n)$, and let $\pi=\{B_1,\dots,B_t\}$ be a terminal partition into $t\ge 2$ blocks. Group all sites within each block $B_i$ into a single laboratory. On the input side, embed the compressed crossing-edge state isometrically by preparing all internal edge states (those with $t_e(\pi)=1$) locally inside their containing block and coherently copying each crossing-edge basis label to all repeated vertices of that edge inside the block. This leaves one register of dimension $D_e$ per crossing edge per incident block, so the compressed input is the uniform superposition over $N=\prod_{e:t_e(\pi)\ge 2} D_e$ crossing-label tuples, whose global words are orthonormal. Precomposition with this isometry preserves $\sum_z K_z^*K_z \le I$. On the output side, within each block $B_i$ project onto the $M$-dimensional span of unanimous terminal words $|j,\dots,j\rangle$ ($0\le j<M$) and identify them with $|j\rangle$. This coisometry preserves the entire amplitude of $|G_T(M)\rangle$ and cannot increase the squared norm of any branch. We keep $p$ for the original success probability.

Write $K_{z,i}$ for the resulting local operator on block $B_i$ in record $z$, $a_{z,i,j}$ for row $j$ of $K_{z,i}$, and $b_{z,j}$ for the unnormalized amplitude of the unanimous output $|j\rangle^{\otimes t}$ in record $z$. We claim that
\begin{equation}\label{eq:row-holder}
  |b_{z,j}| \le N^{-1/2}\prod_{i=1}^t \|a_{z,i,j}\|_2.
\end{equation}
To verify~\eqref{eq:row-holder}, take absolute values inside the sum over all crossing-edge labels. Recall the elementary counting H\"older inequality for positive exponents $\alpha_1,\dots,\alpha_r$ summing to~$1$: for nonnegative lists $f_1,\dots,f_r$ (handling identically zero lists separately), normalize each to $\sum_u f_\ell(u)=1$ and use $\log_e x\le x-1$ after dividing by the weighted mean to get $\prod_\ell f_\ell(u)^{\alpha_\ell} \le \sum_\ell \alpha_\ell f_\ell(u)$, then sum over $u$ and undo normalization. In our label sum, holding all other crossing labels fixed, each crossing edge $e$ enters exactly $t_e(\pi)\ge 2$ block factors. Applying counting H\"older with equal weights $1/t_e(\pi)$ (H\"older exponents $t_e(\pi)$) replaces the sum over edge $e$ by the product of slice $\ell^{t_e(\pi)}$ norms, each bounded by the corresponding counting $\ell^2$ norm (divide by the $\ell^2$ norm so every entry is at most~$1$). Iterating over all crossing edges replaces the nested sums by the full Euclidean row norms $\|a_{z,i,j}\|_2$, proving~\eqref{eq:row-holder}. Internal edges and helper registers introduce no extra factor.

Set $q=2/t$ and write $\|b\|_q=(\sum_{j=0}^{M-1}|b_j|^q)^{1/q}$ (even when $q<1$). Applying counting H\"older over $j$ with equal weights $1/t$ to~\eqref{eq:row-holder} raised to the power $q$ gives
\[
  \|b_z\|_q^2 = \Bigl(\sum_{j=0}^{M-1} |b_{z,j}|^{2/t}\Bigr)^t
  \le N^{-1}\prod_{i=1}^t \sum_{j=0}^{M-1}\|a_{z,i,j}\|_2^2
  = N^{-1}\prod_{i=1}^t \|K_{z,i}\|_F^2.
\]
Summing over $z$ and using $\sum_z \prod_{i=1}^t \|K_{z,i}\|_F^2 = \tr\bigl(\sum_z K_z^* K_z\bigr) \le \prod_{e:t_e(\pi)\ge 2} D_e^{t_e(\pi)}$ yields
\[
  \sum_z \|b_z\|_q^2 \le N^{-1}\prod_{e:t_e(\pi)\ge 2} D_e^{t_e(\pi)}
  = \prod_{e} D_e^{t_e(\pi)-1} = 2^{c_{\log D}(\pi)},
\]
while $\sum_z \|b_z\|_2^2 \le p$. Put $\theta=1/(t-1)$. When $t=2$, $q=1$ and $\theta=1$, so
\[
  pMF = \sum_z \Bigl|\sum_{j=0}^{M-1} b_{z,j}\Bigr|^2
  \le \sum_z \|b_z\|_1^2 \le 2^{c_{\log D}(\pi)}.
\]
When $t\ge 3$, we have $\theta/q + (1-\theta)/2 = 1$, so applying H\"older's inequality first to $\sum_j |b_{z,j}|^\theta |b_{z,j}|^{1-\theta}$ and then to the sum over $z$ gives
\begin{align*}
  pMF = \sum_z \Bigl|\sum_{j=0}^{M-1} b_{z,j}\Bigr|^2
  &\le \sum_z \|b_z\|_q^{2\theta} \|b_z\|_2^{2(1-\theta)} \\
  &\le \Bigl(\sum_z \|b_z\|_q^2\Bigr)^\theta \Bigl(\sum_z \|b_z\|_2^2\Bigr)^{1-\theta}
  \le 2^{\theta c_{\log D}(\pi)} p^{1-\theta}.
\end{align*}
Raising to the power $t-1$ and dividing by $p^{t-2}$ (the bound being trivial if $p=0$) proves $p(MF)^{t-1}\le 2^{c_{\log D}(\pi)}$ with no assumption of equal branch probabilities, phases, or fidelities.

For the second inequality, fix any bipartition $\pi=\{B_1,B_2\}$ splitting $T$. Across $B_1\mid B_2$, the input state has Schmidt rank equal to $s=\prod_{e:t_e(\pi)=2} D_e = 2^{c_{\log D}(\pi)}$, because its left and right basis label lists are orthonormal. Each product Kraus operator $K_z$ cannot increase Schmidt rank. For any rank-$\le s$ output vector $|\psi_z\rangle$, let $Q_z$ be the orthogonal projector onto its $B_1$-support ($\rank Q_z\le s$). Since the reduced state of $|G_T(M)\rangle$ on $B_1$ is a rank-$M$ projector divided by $M$, we have $\|(Q_z\otimes I)|G_T(M)\rangle\|^2 \le s/M$, so Cauchy--Schwarz gives $|\langle G_T(M)|\psi_z\rangle|^2 \le (s/M)\|\psi_z\|^2$. Summing over $z$ yields $pF \le (s/M)p$, hence $MF\le s$. Minimizing over all bipartitions splitting $T$ gives $MF\le 2^{\lambda_{T,\log D}}$.
\end{proof}

\begin{corollary}[Asymptotic partition converse]\label{cor:asymp-converse}
For every $T\subseteq V$ and every achievable triple $(R,E_p,E_F)$ under $\SEP$,
\[
  (t-1)(R-E_F) \le c_w(\pi) + E_p \quad (\forall\,\text{terminal }\pi,\; t=|\pi|\ge 2),
  \qquad R - E_F \le \lambda_T.
\]
Consequently, $D_T(R) \ge d_{\partsub}(R)$ for $R\le\lambda_T$, $D_T(R)=+\infty$ for $R>\lambda_T$, $E_F^*(R,P)\ge (R-s_{w,T}(P))_+$ where $s_{w,T}(P)=\min\{\lambda_T,\min_{|\pi|\ge 2}(c_w(\pi)+P)/(|\pi|-1)\}$, and $E_p^*(R,f)\ge d_{\partsub}((R-f)_+)$ for $R-f\le\lambda_T$ (and $+\infty$ for $R-f>\lambda_T$).
\end{corollary}

\begin{proof}
Taking binary logarithms in Theorem~\ref{thm:all-recipient}(a) yields $(t-1)k_n \le c_{\log D}(\pi)-\log p_n-(t-1)\log F_n$ and $k_n \le \lambda_{T,\log D}-\log F_n$. Dividing by $n$, taking $\limsup_{n\to\infty}$, and using $\limsup_n(x_n+y_n)\le\limsup_n x_n+\limsup_n y_n$ gives both displayed inequalities without passing to separate subsequences. Rearranging yields all lower bounds.
\end{proof}

\section{All-recipient surface, integer protocols, and recursive overhead}\label{sec:all-recipient}

In this section we prove parts~(b), (c), and~(d) of Theorem~\ref{thm:all-recipient}. We first construct exact finite-round $\LOCC$ protocols of polynomial circuit size per attempt for unit-weight multihypergraphs and integer rates, using the real sparse positive semidefinite star-check rank theorem proved in Appendix~\ref{app:sparse-psd}.

\subsection{Coherent integer score protocol with \texorpdfstring{$O(\sqrt{l})$}{O(sqrt(l))} overhead}\label{subsec:integer-protocol}

Consider a fixed multihypergraph on $V$ ($|V|\ge 2$) with $m$ unit-weight hyperedge copies, each supplied with $l$ binary bits, and an integer target rate $1\le r\le \lambda$ (where $\lambda$ is the unweighted min-cut). Set $d=m-r$ and $D_*=d_w(r)$ for unit weights, so Theorem~\ref{thm:sparse-psd-app} (and its hypergraph specialization~\eqref{eq:app-hypergraph}) supplies an integral $d\times m$ matrix $C$ of rank~$d$, with every $d$ columns independent and Gram matrix $\Sigma=C^\top C$ vanishing on every pair of disjoint edge copies, such that the local star-check spaces $U_{S_i}=E_{S_i}\cap \im\Sigma$ ($S_i=\{e:i\in e\}$) have combined dimension
\[
  h = \dim\sum_{i\in V} U_{S_i} = d - D_*.
\]
By rational elimination and clearing denominators, choose an integral $m\times r$ basis matrix $B$ for $\ker C$, and choose $h$ linearly independent integral rows forming a matrix $A\in\ZZ^{h\times m}$ by selecting a basis from the union of rational bases of the individual spaces $U_{S_i}$ and clearing denominators, assigning each row of $A$ to its owning vertex $i$. Then $AB=0$ and $CB=0$, and because every $r$ rows of $B$ are linearly independent (complementary minors of $C$) and $|S_i|\ge r$, each restriction $B_{S_i}$ has full column rank~$r$ and admits a fixed rational left inverse.

\begin{proposition}[$O(\sqrt{l})$ exact polynomial-size integer protocol]\label{prop:sqrt-protocol}
For fixed unit-weight multihypergraph incidence and integer $1\le r\le\lambda$ with $D_*>0$, there is an exact ($F=1$) finite-round $\LOCC$ protocol using reversible Boolean gates, Hadamard and Pauli gates, computational-basis measurements, and classical communication, of polynomial circuit size per attempt in $l$, achieving binary target length $k$ and success probability $p$ with
\begin{equation}\label{eq:sqrt-overhead}
  k = lr - O(\sqrt{l}), \qquad -\log p \le l D_* + O(\sqrt{l}),
\end{equation}
where the implicit constants depend only on the incidence and $r$.
\end{proposition}

\begin{proof}
We divide the $l$ bits per edge into reserved bits (bounded below) and $ab$ data bits, organized into $b$ columns of $a$ bits each with $Q=2^a$ and labels in $\{0,\dots,Q-1\}$. The data input is the uniform superposition over $Q^{mb}$ orthonormal words $x=(x_1,\dots,x_b)$ with $x_j\in\{0,\dots,Q-1\}^m$.

\emph{Local syndromes with controlled centers.}
Select $h$ pivot columns of $A$ forming an invertible $h\times h$ submatrix (when $h=0$, use a single center $x^0=(Q/2,\dots,Q/2)^\top$). For a single column, prescribe centers $x^0\in\ZZ^m$ whose nonpivot coordinates equal $Q/2$ and whose pivot coordinates vary independently over the integers in $[Q/2,Q/2+Q/4)$. By invertibility of the pivot block, the $(Q/4)^h$ syndromes $Ax^0$ are pairwise distinct. In each column $j=1,\dots,b$, every vertex $i\in V$ coherently computes its own rows of $Ax_j$ \emph{over the integers} into clean ancillas, measures them, and broadcasts the results. No measurement of $Cx_j$ is performed. From the public syndrome $Ax_j$, all sites solve for the unique pivot coordinates of $x_j^0$ and abort if any coordinate is nonintegral or outside $[Q/2,Q/2+Q/4)$.

Fix an integer $c_{\mathrm{box}}\ge 1$ such that $2^{c_{\mathrm{box}}}\ge 8\max\bigl(1,\max_{1\le e\le m}\sum_{\ell=1}^r |B_{e,\ell}|\bigr)$, assume $a\ge\max(2,c_{\mathrm{box}})$, and set $L=2^{a-c_{\mathrm{box}}}$. For every retained center $x^0$, every vector
\begin{equation}\label{eq:box-words}
  x = x^0 + By, \qquad y\in\{0,\dots,L-1\}^r,
\end{equation}
satisfies $|(By)_e|\le Q/8$, hence lies strictly inside $\{0,\dots,Q-1\}^m$, produces the designated syndrome $Ax=Ax^0$, and is uniquely recovered from its restriction to any single star $S_i$ via the fixed rational left inverse of $B_{S_i}$.

\emph{Coherent score test.}
Consider the nonnegative integer quadratic score
\[
  S = \sum_{j=1}^b \|C(x_j - x_j^0)\|_2^2 = \sum_{i\in V} s_i.
\]
Expanding via $\Sigma=C^\top C$, assign each diagonal term $\Sigma_{ee}(x_{j,e}-x_{j,e}^0)^2$ to a fixed endpoint of edge copy $e$, and each nonzero cross term $2\Sigma_{ef}(x_{j,e}-x_{j,e}^0)(x_{j,f}-x_{j,f}^0)$ ($e<f$) to a fixed vertex in $e\cap f$; disjoint pairs have $\Sigma_{ef}=0$ and do not appear. Summing over $j=1,\dots,b$ yields local signed integers $s_i$ computable at site $i$. With $K_0=\max\bigl(1,\sum_{e,f}|\Sigma_{ef}|\bigr)$, we have $\sum_{i\in V}|s_i|\le K_0 b Q^2$. Take a register of $q=\lceil\log(1+K_0 b Q^2)\rceil$ qubits initialized to $|0\rangle$. Addition modulo $2^q$ distinguishes $S=0$ from every nonzero attainable total $S$.

Transport this $q$-qubit accumulator along a fixed spanning tree of the site-adjacency graph (two sites are adjacent if they share a hyperedge; positive min-cut $\lambda\ge 1$ ensures connectedness, since any component gives a zero cut). Each site adds its local score $s_i\bmod 2^q$ once into the register using clean scratch space that is immediately uncomputed. After completing a closed depth-first walk back to the root, measure the accumulator in the computational basis and accept only outcome~$0$. Because the final register value depends only on $S\bmod 2^q$, acceptance acts as a single coherent projector with no record of partial sums. By nonnegativity of each squared norm, acceptance holds if and only if $C(x_j-x_j^0)=0$ for every column $j=1,\dots,b$.

On the accepted subspace, each $x_j-x_j^0=By_j$ has a unique real solution $y_j\in\RR^r$, reconstructible locally at every vertex $i$ from $(x_j-x_j^0)|_{S_i}$ by its rational left inverse. One designated vertex coherently computes and measures the binary predicate testing whether every $y_j$ belongs to $\{0,\dots,L-1\}^r$, accepting only if true; this selects precisely the box~\eqref{eq:box-words} in every column. Each vertex $i$ then performs the reversible local relabeling: compute $(y_1,\dots,y_b)$ into a fresh $rb(a-c_{\mathrm{box}})$-qubit target register, uncompute all local scratch bits, and XOR the string reconstructed from $(x_j^0+By_j)|_{S_i}$ into the original star register to erase it to~$0$ (extending arithmetic reversibly to invalid strings via a validity bit and default output so the circuit is unitary everywhere). No label-dependent phase or garbage remains, leaving the exact GHZ state $|G_V(2^k)\rangle$ with $k=rb(a-c_{\mathrm{box}})$.

\emph{Tree teleportation and exact probability.}
To build each Bell pair needed for tree teleportation, assign each link of the spanning tree to a hyperedge containing both endpoints. On one reserved binary copy of that hyperedge, measure every endpoint outside the two link sites in the Hadamard basis, broadcast the outcomes, and apply a local Pauli-$Z$ parity correction at one link site; the two computational amplitudes remain equal in modulus and acquire the same phase, yielding $(|00\rangle+|11\rangle)/\sqrt{2}$. Teleporting a qubit $X$ over this pair via CNOT from $X$ to the sender's half, Hadamard on $X$, and computational measurements $(u,v)$ leaves the receiver with the unnormalized map $\frac{1}{2}X_{\mathrm{Pauli}}^v Z^u$ on $X$, so the inverse Pauli correction gives $\frac{1}{2}I$ on every outcome, independent of all data labels. The closed depth-first walk traverses each of the $|V|-1$ tree links twice, so reserving $2(|V|-1)q$ binary units per edge copy suffices even when multiple links share one copy type.

Since the input words are orthonormal and distinct center tuples produce disjoint syndromes, there are exactly $(Q/4)^{hb} L^{rb}$ surviving words across all accepted syndrome tuples. Summing over all teleportation and syndrome outcomes yields
\begin{equation}\label{eq:exact-prob}
  p = \frac{(Q/4)^{hb} L^{rb}}{Q^{mb}} = 2^{-D_* a b - (2h+c_{\mathrm{box}} r)b}.
\end{equation}
No uniform-fiber assumption is needed. Choose $a=\lceil\sqrt{l}\rceil$, $q_0=2a+\lceil\log(1+K_0 l)\rceil$, reserve $s=2(|V|-1)q_0$ bits per edge copy, and set $b=\lfloor(l-s)/a\rfloor$. Then $q\le q_0$ and $ab=l-O(\sqrt{l})$, proving~\eqref{eq:sqrt-overhead} (for the finitely many small $l$ where $l<s$ or $a<\max(2,c_{\mathrm{box}})$, output $k=0$ bits deterministically). Every integer in the arithmetic has $O(\sqrt{l}+\log l)$ bits, fixed rational left-inverse solves reduce to integer multiplications by fixed numerators followed by divisibility checks and exact division, and every polynomial-size Boolean circuit becomes reversible via Toffoli/CNOT/NOT gates with uncomputation.
\end{proof}

\subsection{Deterministic endpoint with bounded loss}\label{subsec:deterministic-endpoint}

\begin{proposition}[Bounded-loss deterministic protocol at $D_*=0$]\label{prop:det-endpoint}
For a fixed unit-weight multihypergraph and integer $0\le r\le\lambda$ with $d_w(r)=0$, there is a deterministic ($p=1$, $F=1$) finite-round polynomial-size $\LOCC$ protocol achieving $k = lr - O(1)$ bits.
\end{proposition}

\begin{proof}
For $r=0$ output $0$ bits; for $d=m-r=0$ all $m$ edge copies already span all vertices and give $k=lr$. Otherwise $h=d>0$, so the local integer check matrix $A\in\ZZ^{d\times m}$ of Section~\ref{subsec:integer-protocol} spans the row space of $C$. Consequently, for every star $S_i$, the submatrix $A_{S_i^c}$ obtained by restricting $A$ to columns outside $S_i$ has full column rank $m-|S_i|$ (since $\ker C_{S_i^c}=\{0\}$ and $\ker A=\ker C$).

We specialize $A$ over a finite field of characteristic~$2$. Assign an independent formal variable to each allowed entry of $A$ (i.e., coordinates in the owning star of each row). Fix one nonzero $d\times d$ minor of $A$ and, for each $i\in V$, one nonzero $(m-|S_i|)\times(m-|S_i|)$ minor of $A_{S_i^c}$. Each formal determinant contains a permutation monomial with coefficient $\pm 1$ unique to that permutation, so each remains a nonzero polynomial over $\FF_2$, as does their product $P$. There exist irreducible binary polynomials of arbitrarily large degree (one plus the product of all irreducibles up to any degree has an irreducible factor outside the list), and quotienting $\FF_2[X]$ by an irreducible of degree $a_0$ yields a field $\FF_{2^{a_0}}$ by polynomial division and B\'ezout's identity. Pick $a_0$ so that $2^{a_0}$ exceeds the degree of $P$ in every variable; by induction on the number of variables using the univariate root bound, there exists a specialization $\widehat{A}\in\FF_{2^{a_0}}^{d\times m}$ with the same star-support pattern where all chosen minors remain nonzero.

Group the $l$ bits per edge into $\lfloor l/a_0\rfloor$ independent columns of $a_0$-bit elements of $\FF_{2^{a_0}}$. In each column, each site measures and announces its own rows of $\widehat{A}x$ over $\FF_{2^{a_0}}$. Because $\rank(\widehat{A})=d$, every syndrome fiber has uniform cardinality $2^{a_0 r}$. Given the syndrome and a star $x|_{S_i}$, the full-column-rank system on $S_i^c$ uniquely determines the remaining coordinates of $x$. Fixing a common set of $r$ free coordinates of $\ker\widehat{A}$, each site reversibly extracts these $r$ field symbols and uncomputes its star register as in Proposition~\ref{prop:sqrt-protocol}, producing $k=r a_0\lfloor l/a_0\rfloor = lr - O(1)$ exact GHZ bits with probability~$1$.
\end{proof}

\subsection{Recursive coherent-carry checks and \texorpdfstring{$O(n^{1/t})$}{O(n\textasciicircum(1/t))} overhead}\label{subsec:recursive-carry}

When high-order hyperedge intersections exist, we can compress the coherent score from $O(l^{1/2})$ bits down to $O(l^{1/t})$ bits by recoding integer sums recursively with coherent shared carries.

\begin{lemma}[Recoding an integer sum with unique bounded carries]\label{lem:carry-recode}
Let $d\ge 1$, $A\ge 1$, and $a\ge 1$ be integers, set $Q=2^a$ and $b=\lceil A/a\rceil$, and let $z_1,\dots,z_d\in\ZZ$ satisfy the strict magnitude bound $|z_\nu|<2^A$ for every $\nu$. Expand each $|z_\nu|$ in base $Q$ and attach the sign of $z_\nu$ to every digit, obtaining signed digits $z_{\nu,j}\in\{-(Q-1),\dots,Q-1\}$ ($0\le j<b$) with $z_\nu=\sum_{j=0}^{b-1} z_{\nu,j} Q^j$. Then $\sum_{\nu=1}^d z_\nu=0$ if and only if there exist integers $c_0,\dots,c_b$ with $c_0=c_b=0$ and $|c_j|\le d$ such that
\begin{equation}\label{eq:carry-sum}
  \sum_{j=0}^{b-1} h_j^2 = 0, \qquad
  h_j = \sum_{\nu=1}^d z_{\nu,j} + c_j - Q c_{j+1}.
\end{equation}
Moreover, when $\sum_{\nu=1}^d z_\nu=0$, the carry tuple $(c_1,\dots,c_{b-1})$ is unique.
\end{lemma}

\begin{proof}
If $h_j=0$ for all $j$, multiplying by $Q^j$ and summing over $j=0,\dots,b-1$ gives $\sum_\nu z_\nu = Q^b c_b - c_0 = 0$. Conversely, suppose $\sum_\nu z_\nu=0$ and define $c_0=0$ and recursively $c_{j+1}=(\sum_\nu z_{\nu,j}+c_j)/Q$. Inductively, the partial sum $Q^{j+1} c_{j+1} = \sum_\nu \sum_{i=0}^j z_{\nu,i} Q^i \equiv \sum_\nu z_\nu = 0 \pmod{Q^{j+1}}$, so $c_{j+1}$ is an integer and unique. Moreover, $|c_j|\le d$ implies $|c_{j+1}| \le (d(Q-1)+d)/Q = d$, and after $j=b-1$ we have $Q^b c_b = \sum_\nu z_\nu = 0$, hence $c_b=0$.
\end{proof}

Each carry $c_j\in[-d,d]$ is encoded by the nonnegative offset integer $c_j+d\in\{0,\dots,2d\}$ using $q_\ell=\lceil\log(2d+1)\rceil$ bits (at layer $\ell$ with $d=d_\ell$). For any integer upper bound $U$ on the magnitudes of the summands at a layer, take the strict bit bound $A=\max(1,\lceil\log(1+U)\rceil)$ so that $|z_\nu|<2^A$. Expanding each $h_j^2$ in~\eqref{eq:carry-sum} produces products of at most two original digit functions and carry functions; grouping by index pairs and summing over $j=0,\dots,b-1$ yields a bounded number of new integer terms (depending only on $d$), each computable on the intersection of the availability sets of its constituent old terms (carry-only terms being available everywhere), with bit length at most $2a+O_d(\log(b+1))$.

\begin{proposition}[$O(l^{1/t})$ exact integer protocol]\label{prop:recursive-integer}
Fix an integer $t\ge 2$. If $t>2$, assume that every collection of at most $2^{t-1}$ edge copies in a fixed unit-weight multihypergraph has a common site. For any integer $1\le r\le\lambda$ with $D_*>0$, there is an exact ($F=1$) finite-round $\LOCC$ protocol of polynomial circuit size per attempt and $O_{|V|}(1)$ classical rounds achieving
\[
  k = lr - O(l^{1/t}), \qquad -\log p \le l D_* + O(l^{1/t}).
\]
\end{proposition}

\begin{proof}
For $t=2$ this is Proposition~\ref{prop:sqrt-protocol}. Fix $t\ge 3$ and put $u=\lceil l^{1/t}\rceil$. Reserve $s_{\mathrm{res}}=O(u)$ bits per edge copy as quantified below, leaving $L=l-s_{\mathrm{res}}$ data bits per copy (for the finitely many small $l$ below threshold, output $k=0$ bits deterministically). Partition the $L$ data bits into $b_1=\lceil L/u^{t-1}\rceil$ columns of widths $a_1,\dots,a_{b_1}\in\{\lfloor L/b_1\rfloor,\lceil L/b_1\rceil\}$ summing to $L$---using \emph{every} remaining data bit so no whole column of width $\Theta(u^{t-1})$ is wasted. Then $b_1\le u$, $\max_j a_j \le u^{t-1}$, and $\min_j a_j\to\infty$.

Run the local integer syndrome projection of Proposition~\ref{prop:sqrt-protocol} independently on each column $j$ (with $Q_j=2^{a_j}$), giving $2^{h(L-2b_1)}$ distinct center tuples and $2^{r(L-c_{\mathrm{box}} b_1)}$ box words per center tuple. The initial nonnegative score
\[
  S_1 = \sum_{j=1}^{b_1} \|C(x_j - x_j^0)\|_2^2
\]
expands into terms aggregated over columns for each interacting pair of edge copies, each available on their common vertex set and of strict magnitude bound $<2^A$ with $A=\max(1,\lceil\log(1+U_1)\rceil)=2u^{t-1}+O(\log u)$ (for an explicit integer magnitude bound $U_1$). Apply Lemma~\ref{lem:carry-recode} recursively $t-2$ times with digit widths $u^{t-2},u^{t-3},\dots,u$ (padding with leading zero digits to fixed lengths computed using $b_1\le u$ and the $1+U$ rule before reservation). At each layer, the number of digits is $O(u)$, the number of grouped term types stays bounded by a constant depending only on the incidence and $t$, and each new term is available on the intersection of at most twice as many edge copies as at the previous layer. After $t-2$ recodings, every term requires the intersection of at most $2^{t-1}$ edge copies---which is nonempty by hypothesis---and has bit length $O(u)$.

Let $q_{\mathrm{tot}}=\sum_\ell (b_\ell-1)q_\ell=O(u)$ be the total number of binary bits needed for all guessed carries across all $t-2$ layers. The root prepares $|+\rangle^{\otimes q_{\mathrm{tot}}}$ and distributes coherent copies down a fixed spanning tree: along each tree link, the parent XORs each carry bit into a fresh ancilla and teleports the ancilla to the child using one reserved Bell unit per bit. Immediately after broadcast and \emph{before} evaluating any recoded terms or running the final accumulator, one designated site coherently computes and measures the single binary predicate checking that every carry code at every layer $\ell$ lies in $[0,2d_\ell]$, aborting on failure. Because all copies agree in the computational basis, acceptance keeps unnormalized amplitude $2^{-q_{\mathrm{tot}}/2}$ on every valid carry tuple and eliminates all unused codes. This pre-check is essential to prevent modular overflow: for instance, with $d=2$ three-bit inputs and radix~$2$, valid carries produce a score at most $6^2+8^2+4^2=116<128$, whereas on inputs $(4,4)$ the invalid carry codes $(6,0)$ would decode to carries $(4,-2)$ and residuals $(-8,8,0)$, yielding a spurious score $128\equiv 0\pmod{128}$. (If there are no carries, the predicate is identically true.)

Let $B_{\mathrm{sum}}$ be an integer upper bound on the sum of absolute values of all final-layer terms over all valid carry codes, and set $q_{\mathrm{acc}}=\lceil\log(1+B_{\mathrm{sum}})\rceil=O(u)$. Test the final sum modulo $2^{q_{\mathrm{acc}}}$ via the coherent tree accumulator of Proposition~\ref{prop:sqrt-protocol}, accepting only~$0$. Reserving $s_{\mathrm{res}}=(|V|-1)(q_{\mathrm{tot}}+2q_{\mathrm{acc}})=O(u)$ units per edge copy covers both the one-way broadcast of $q_{\mathrm{tot}}$ bits and the closed-walk transport of $q_{\mathrm{acc}}$ bits, even when a single edge supplies multiple tree links. Teleporting all qubits on each traversal in parallel requires $O_{|V|}(1)$ classical rounds independent of $l$.

By induction over the layers using Lemma~\ref{lem:carry-recode}, every word with $S_1=0$ has a \emph{unique} valid carry tuple passing the accumulator test, whereas no word with $S_1>0$ passes for any valid carry tuple. Keep the carry registers untouched until the final box-membership test at one site. On acceptance, every site decodes the same box tuple $(y_1,\dots,y_{b_1})$ from its star, reconstructs the entire data word and hence all unique carries across every layer, and reversibly XOR-erases its local carry registers and data star without revealing any information or incurring any further postselection loss. Counting amplitudes yields
\begin{equation}\label{eq:recursive-prob}
  k = r(L - c_{\mathrm{box}} b_1), \qquad -\log p = D_* L + (2h+c_{\mathrm{box}} r)b_1 + q_{\mathrm{tot}}.
\end{equation}
Since $l-L$, $b_1$, and $q_{\mathrm{tot}}$ are all $O(u)=O(l^{1/t})$, the claimed overhead bounds follow.
\end{proof}

\begin{example}[Five-site positive-cost network with $O(n^{1/3})$ overhead]\label{ex:five-site-t3}
For any fixed $t\ge 2$, let $v=2^{t-1}+1$ and take $v$ sites with $m=v$ unit-weight hyperedges, each omitting one site. Every collection of at most $2^{t-1}$ edges omits at most $2^{t-1}$ sites and therefore shares a common site. A singleton cut has cost $v-1$, and any cut with both sides of size at least~$2$ splits every edge (cost $v$), so $\lambda=v-1$. At $r=v-1$, the all-singleton partition gives deficit $(v-1)^2-v(v-2)=1$, while $h=d-d_w(r)\ge 0$ gives $d_w(r)\le m-r=1$, hence $d_w(v-1)=1$. At $t=3$, five sites with five $4$-edges achieve exact output at positive cost~$1$ with $O(n^{1/3})$ overhead.
\end{example}

\begin{remark}[Relation to Exactly-$N$ protocols and obstruction on the Bell triangle]
The recursive carry-squaring hierarchy is analogous to the degree doubling in the promised equality subproblem of the $\mathrm{ExactlyN}$ protocol~\cite[Sections~2.3--3]{HPSSS2023} (the outer problem uses number-on-the-forehead, whereas the recursive equality subproblem uses number-in-hand); here the carries remain coherent and~\eqref{eq:recursive-prob} pays their exact probability charge $2^{-q_{\mathrm{tot}}}$. On the three-site Bell triangle, the initial mixed terms already have singleton, mutually distinct owners, so their cross-products in~\eqref{eq:carry-sum} are not local: a product involving all three variables can have nonzero third mixed difference, whereas any sum of pairwise functions has vanishing third mixed difference.
\end{remark}

\subsection{Alternative score-selection and coherent dynamic-programming indexing}\label{subsec:dp-indexing}

For completeness we note a second exact implementation of polynomial circuit size per attempt (without box truncation or coherent teleported accumulation, at $O(l/\log l)$ overhead). Using $A=LC$ over $\QQ$ for the integral matrices of Section~\ref{subsec:integer-protocol}, pick a fixed prime $\ell$ avoiding all denominators of $L$ and one nonzero full-rank minor of $A$, $C$, and each complementary submatrix $C_{S_i^c}$. Work modulo $Q=\ell^a$ with $Q\in[l,\ell l]$ in $b$ columns. Every selected minor is a unit modulo $Q$, so square systems invert by the adjugate, row maps are surjective with fiber sizes $Q^{m-h}$ and $Q^r$, and a star together with $Cx\bmod Q$ uniquely determines $x$. Given an announced syndrome $Ax\bmod Q$, solve for a representative with nonpivots set to zero and apply $C$ to obtain a compatible residue $Cx\bmod Q$; keep on paper a most populous integer lift $g_j$ of that residue among attainable $Cx_j$ (at most a fixed $J$ choices per column since integer coordinates have range $O(Q)$, leaving at least $Q^r/J$ words on the lift).

Splitting $\sum_{j=1}^b \|Cx_j-g_j\|_2^2$ into local scores (assigning linear terms to endpoints and constants to one fixed vertex), project locally onto a most populous total score tuple $s=(s_i)_{i\in V}$ among sequences on the lifts (necessarily $\sum_i s_i=0$). By nonnegativity, a word passes all local syndrome and score projections if and only if it belongs to the chosen lifts and attains tuple $s$, giving at least $Q^{rb} J^{-b} (1+O(bQ^2))^{-|V|}$ surviving words. Let $\cW_j$ be the lexically ordered word list on lift $g_j$ and $v_j(x)\in\ZZ^{|V|}$ its local score vector. The suffix table
\[
  H_{b+1}(u) = \one_{u=0}, \qquad H_j(u) = \sum_{x\in\cW_j} H_{j+1}\bigl(u-v_j(x)\bigr)
\]
has at most $(b+1)(1+O(bQ^2))^{|V|}$ entries of $O(mb\log Q+1)$ bits each, selects a maximizing tuple $s$ by a fixed tie rule, and defines inverse polynomial-size ranking and unranking bijections on $[0,H_1(s))$ by summing prefix interval lengths $H_{j+1}(u-v_j(x))$. Each site reconstructs the word from its star and the public lifts modulo $Q$, computes its rank into a clean register, reverses the reconstruction, unranks to XOR-erase the old star, and reverses the unranking. Let $H=H_1(s)$ be the chosen fiber size and $W=(1+O(bQ^2))^{|V|}$ an explicit uniform upper bound on the number of score tuples from the local ranges. Choose the largest power of two $M\le Q^{rb} J^{-b}/W$ (so $M\ge 1$ for all sufficiently large $l$), and project the rank to $[0,M)$ at one site. There are $Q^{hb}$ syndromes and $M$ retained words in each, giving conditional probability $Q^{hb}M/Q^{mb}$ after input reduction. Reducing $2^l$ binary labels to $Q^b$ by projecting onto the first $Q^b\lfloor 2^l/Q^b\rfloor$ labels (costing at most $m$ bits in total, while indexing over fixed $m,|V|$ remains of polynomial circuit size per attempt) and taking $b=\lfloor l/\log Q\rfloor$ yields $O(l/\log l)$ overhead. The coherent sum of Section~\ref{subsec:integer-protocol} eliminates this table-size bottleneck.

\subsection{Real weights, finite cone decomposition, padding, and two-terminal routing}\label{subsec:real-weights}

We first record deterministic dimension reduction for arbitrary integer edge dimensions.

\begin{lemma}[Deterministic dimension reduction]\label{lem:dim-red}
A uniform hyperedge $|G_e(D)\rangle$ can be reduced deterministically ($p=1,F=1$) by one-round $\LOCC$ to $|G_e(L)\rangle$ for any integer $1\le L\le D$. When $L=2^k$, the reduction is implemented by an exact binary reversible circuit.
\end{lemma}

\begin{proof}
One endpoint applies the instrument with Kraus operators
\[
  K_s = L^{-1/2}\sum_{j=0}^{L-1} |j\rangle\langle (s+j)\bmod D|, \qquad 0\le s<D.
\]
Each input index lies in exactly $L$ cyclic intervals, so $\sum_{s=0}^{D-1} K_s^* K_s = I$ and every outcome occurs with probability $1/D$. After broadcasting $s$, every other endpoint subtracts $s\bmod D$ and restricts to $\{0,\dots,L-1\}$, leaving $|G_e(L)\rangle$. When $L=2^k$, the first endpoint prepares $L^{-1/2}\sum_{j=0}^{L-1}|j\rangle$ via $k$ Hadamard gates, computes $s=x-j\bmod D$ into a clean register, erases $x$ using $s$ and $j$, and measures $s$. Similarly, $n$ base-$d_e$ input digits pack reversibly into one label in $\{0,\dots,d_e^n-1\}$ by repeated multiply-add and inverse division, so reducing to $L=2^{\lfloor\log D_e(n)\rfloor}$ loses less than $1$ bit per edge.
\end{proof}

\begin{lemma}[Finite rational cone decomposition]\label{lem:cone-decomp}
For a fixed hypergraph incidence on $V$, there exists a finite list of nonzero integral pairs $(v^j,r_j)\in\ZZ_{\ge 0}^{|E|}\times\ZZ_{\ge 0}$ (with $r_j\le \lambda(v^j)$) such that for every real weight vector $w\in\RR_{\ge 0}^{|E|}$ and every $0\le x\le\lambda(w)$, there exist coefficients $\alpha_j\ge 0$ satisfying
\begin{equation}\label{eq:cone-decomp}
  (w,x) = \sum_j \alpha_j (v^j, r_j), \qquad
  d_w(x) = \sum_j \alpha_j d_{v^j}(r_j),
\end{equation}
and every summand with $\alpha_j>0$ has support contained in $\{e:w_e>0\}$ and satisfies $d_{v^j}(r_j)=0$ whenever $d_w(x)=0$.
\end{lemma}

\begin{proof}
Fix a maximizing partition $\pi_0$ for $d_w(x)$ and consider the polyhedral cone $\mathcal{C}(\pi_0)$ of pairs $(v,y)\in\RR^{|E|}\times\RR$ defined by the homogeneous integer linear inequalities
\begin{gather*}
  v\ge 0, \qquad y\ge 0, \qquad y\le c_v(\rho)\ \text{for every cut }\rho, \\
  (|\pi_0|-1)y - c_v(\pi_0) \ge (|\pi|-1)y - c_v(\pi)\ \text{for all }\pi.
\end{gather*}
Then $(w,x)\in\mathcal{C}(\pi_0)$, and on $\mathcal{C}(\pi_0)$ the function $d_v(y)=(|\pi_0|-1)y-c_v(\pi_0)$ is linear. The slice $K(\pi_0)=\mathcal{C}(\pi_0)\cap\{\sum_e v_e+y=1\}$ is a bounded polytope cut out by integer linear constraints. At any point of $K(\pi_0)$ where the active (tight) equations including $\sum_e v_e+y=1$ have deficient rank, pick a nonzero vector in their common nullspace and move in both directions to the boundary of $K(\pi_0)$; by boundedness both endpoints are finite, inactive inequalities permit a positive step in both directions, and each newly tight constraint has nonzero derivative along the line, strictly increasing the active rank. Thus every point of $K(\pi_0)$ is a convex combination of full-rank vertices of $K(\pi_0)$. There are finitely many full-rank integer linear subsystems, each with a unique rational solution by elimination. Clearing denominators gives finitely many nonzero integral generators $(v^j,r_j)\in\mathcal{C}(\pi_0)$; taking the union over all finitely many partitions $\pi_0$ yields~\eqref{eq:cone-decomp} (using the empty sum at the origin). Since $v^j\ge 0$ and $d_{v^j}(r_j)\ge 0$, zero coordinates of $w$ force $v^j_e=0$ for $\alpha_j>0$, and $d_w(x)=0$ forces $d_{v^j}(r_j)=0$ for all $\alpha_j>0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all-recipient}(b) and (d)]
Given $w\in\RR_{\ge 0}^{|E|}$ and $0\le x\le\lambda(w)$, apply Lemma~\ref{lem:cone-decomp} to write $(w,x)=\sum_j \alpha_j (v^j,r_j)$ with $d_w(x)=\sum_j \alpha_j d_{v^j}(r_j)$. Since every generator $(v^j,r_j)$ with $\alpha_j>0$ uses only positive-weight edges of $w$, if every collection of at most $2^{t-1}$ positive-weight edges of $w$ shares a common site, the same holds for the multihypergraph of copies specified by each $v^j$ with $\alpha_j>0$.

For bounded rounding errors $\log D_e(n)=nw_e+O(1)$, choose a fixed sufficiently large $c\ge 0$ (taking $c=0$ for exact powers $d_e^n$ or $2^{\lfloor nw_e\rfloor}$) and set $l_j=\lfloor(n-c)\alpha_j\rfloor$ for sufficiently large $n$; then $\sum_j l_j v^j_e \le \lfloor\log D_e(n)\rfloor$ on every positive edge. For general $o(n)$ deviations, take $c=c_n=\max\bigl(0,\max_{w_e>0}(n-\lfloor\log D_e(n)\rfloor/w_e)\bigr)=o(n)$ (taking $c_n=0$ if no edge has positive weight). Reduce each positive edge deterministically to $\lfloor\log D_e(n)\rfloor$ bits via Lemma~\ref{lem:dim-red}, split these bits reversibly into $v^j_e$ independent copies of $l_j$ bits for each active ray $j$, and run the exact protocol of Proposition~\ref{prop:det-endpoint} (when $d_{v^j}(r_j)=0$) or Proposition~\ref{prop:recursive-integer} (when $d_{v^j}(r_j)>0$) independently in parallel on the finitely many rays, requiring all successes. Any ray instance below its fixed size threshold outputs $0$ bits deterministically; enlarging the finite list of deficit constants covers these small instances uniformly even as $\alpha_j\to 0$. Since each integral generator has $\sum_e v^j_e+r_j\ge 1$, we have $\sum_j l_j\le n(\sum_e w_e+\lambda(w))$. Concatenating the output GHZ registers yields
\[
  nx - O(n^{1/t}) \le k \le nx, \qquad -\log p \le n d_w(x) + O(n^{1/t})
\]
for bounded rounding errors (with $p=1$ and $k=nx-O(1)$ when $d_w(x)=0$), and adds at most $o(n)$ for general $\log D_e(n)=nw_e+o(n)$.

Because the overhead constants on the finite generator list are uniform over $x\in[0,\lambda(w)]$, when $r<\lambda(w)$ and rounding errors are bounded we may run the construction at $x=r+C n^{1/t-1}$ (for $C$ larger than the uniform bit-deficit constant) and apply Lemma~\ref{lem:dim-red} to hit the literal target $k=\lfloor nr\rfloor$ for all sufficiently large $n$; since $d_w$ has slope at most $|V|-1$, the log-cost increases by at most $O(n^{1/t})$. Conversely, even at $r=\lambda(w)$ with $d_w(r)>0$, decreasing the design rate to $r-C'n^{1/t-1}$ saves at least $C'n^{1/t}$ in total log cost (as any maximizing positive-cost line has slope at least~$1$), yielding $-\log p\le nd_w(r)$ with $k\ge nr-O(n^{1/t})$. This completes part~(d). (For bounded rounding errors and given inventories, set $v_e=\lfloor\log D_e(n)\rfloor/n$ on the fixed positive support $\{e:w_e>0\}$ and zero elsewhere; clip a rational lower approximation of $x$ to $\lambda(v)$ and, for deterministic designs, to $\sigma(v)$. The perturbation is $O(1/n)$ for bounded rounding errors and $o(1)$ in general, making the fixed-size cone elimination uniform, while arbitrary real sequences remain covered nonuniformly per attempt.)

For part~(b), necessity is Corollary~\ref{cor:asymp-converse}. For achievability of $(R,P,E_F)$ at finite $R,P\ge 0$, set $x=\min(R,s_w(P))$. Solving each affine inequality $(|\pi|-1)x-c_w(\pi)\le P$ shows that $x$ is the largest number in $[0,\min(R,\lambda)]$ with $d_w(x)\le P$. Run the exact protocol at rate $x$ (which is deterministic with $p=1$ when $P=0$, since then $s_w(0)=\sigma$ and $d_w(x)=0$). Reduce its output dimension if $k>\lfloor nR\rfloor$, and embed the $2^k$ surviving computational labels as the first $2^k$ labels of the target $|G_V(2^{\lfloor nR\rfloor})\rangle$. Because all common labels carry equal positive amplitude, the conditional squared fidelity is $F_n=2^{k-\lfloor nR\rfloor}$, giving $E_F=\limsup_n(\lfloor nR\rfloor-k)/n = R-x=(R-s_w(P))_+$ and $E_p\le d_w(x)\le P$. When $\lambda=0$, $s_w(P)=0$ and the all-zero product state gives $p=1$ and $E_F=R$. For the dual parameterization $E_p^*(R,f)$, $E_F\le f$ forces $x\ge(R-f)_+$ in Corollary~\ref{cor:asymp-converse} (impossible if $R-f>\lambda$), while running at $x=(R-f)_+$ and padding attains $E_p\le d_w((R-f)_+)$ (or the product state if $f\ge R$). Exact specified finite exponents $(R,P,f)$ above the surface are realized by thinning success with $\lfloor n(P-d_w(x))\rfloor$ fair coins and replacing the output by an orthogonal product word except with probability $2^{-\lfloor n(f-(R-x))\rfloor}$ (using a one-bit target if $R=0$); infinite budgets correspond to $s_w(+\infty)=\lambda$, superexponential thinning, or orthogonal output.
\end{proof}

\begin{example}[Asymptotic collapse on the doubled four-cycle]\label{ex:doubled-c4}
Take $V=\{0,1,2,3\}$ with two unit binary Bell copies on each edge of the $4$-cycle ($m=8$). Two-block cuts cost at least $4$, three-block partitions at least $6$, and four blocks cost $8$ (all attained), so $\lambda=4$, $\sigma=8/3$, and $d_w(x)=(3x-8)_+$ on $[0,4]$. At $x=3$, $h=4$ and $d_w(3)=1$. Theorem~\ref{thm:all-recipient}(b) gives
\[
  E_F^*(R,P) = \bigl(R - \min\{4,\; (8+P)/3\}\bigr)_+,
\]
since $(6+P)/2$ and $4+P$ dominate $(8+P)/3$ for $0\le P\le 4$, while $\lambda=4$ binds for $P>4$ (multiplying $4,6,8$ by $\log d_0$ for fixed pair dimension $d_0$). Su~\cite{Su2026} showed that for one-shot exact distillation to dimension $d_0^3$, complete separable instruments achieve $(d_0^4-1)/(d_0^5-1)$ whereas the closure of $\LOCC$ has a strictly smaller optimum. Theorem~\ref{thm:all-recipient}(b) sandwiches both complete separable instruments and $\overline{\LOCC}$ between finite-round $\LOCC$ of polynomial circuit size per attempt and $\SEP$ across the entire asymptotic surface; for binary pairs ($d_0=2$), this attains $2^{-n+o(n)}$ exact success at $3n-o(n)$ bits (and for fixed pair dimension $d_0\ge 2$, both rate and log-cost scale by $\log d_0$).
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:all-recipient}(c)]
Let $T=\{s,t\}\subseteq V$. The converse $E_F^*(R,P)\ge(R-\lambda_T)_+$ and $D_T(R)=+\infty$ for $R>\lambda_T$ follow from Corollary~\ref{cor:asymp-converse}. For achievability, reduce each edge deterministically via Lemma~\ref{lem:dim-red} to $b_e=\lfloor\log D_e(n)\rfloor$ binary units. Form a directed capacity network by adding two nodes $e^-,e^+$ for each hyperedge $e$ with a directed arc $e^-\to e^+$ of capacity $b_e$, and for every $v\in e$ adding directed arcs $v\to e^-$ and $e^+\to v$ of capacity $M_\infty=1+\sum_e b_e$. Every $s$--$t$ vertex cut $(S,S^c)$ of $V$ extends to a cut of this directed graph with capacity $\sum_{e\text{ split}} b_e$ by placing both $e^-,e^+$ on the side containing $e$ when $e$ is uncut, and placing $e^-$ on $S$ and $e^+$ on $S^c$ when $e$ is split. Conversely, any minimum $s$--$t$ cut avoids all arcs of capacity $M_\infty$ and can be put into this form without increasing cost by moving the auxiliary nodes $e^-,e^+$ of each uncut edge to the side containing $e$, so the minimum directed $s$--$t$ cut capacity equals $\lambda_{T,b}=\min_{|\pi|=2} c_b(\pi)=n\lambda_T+o(n)$.

Starting from zero flow, repeatedly augment by one integer unit along a simple residual $s$--$t$ path (using unused forward capacity or canceling backward flow). Conservation, integrality, and capacity constraints persist while flow value increases by~$1$ per step, bounded above by $\lambda_{T,b}$. At termination, the set of vertices reachable from $s$ in the residual graph defines an $s$--$t$ cut with saturated forward arcs and zero reverse flow, so the final flow value equals $\lambda_{T,b}$. Repeatedly extract unit-flow simple $s$--$t$ paths and subtract them from the flow (at positive flow value such a path exists since otherwise the positive-flow reachable set from $s$ has no outgoing positive flow). Each path uses one dedicated binary copy of each hyperedge it traverses; on each hyperedge along a path, measure all endpoints outside the two consecutive path vertices in the Hadamard basis with parity-$Z$ correction to leave a unit Bell pair between those two vertices, and swap these Bell pairs along the path by local Bell measurements at the intermediate helpers. This deterministically produces $\lambda_{T,b}=n\lambda_T+o(n)$ Bell pairs between $s$ and $t$ using $O(n)$ paths. Dimension reduction and padding (as in part~(b)) yield $D_T(R)=0$ on $[0,\lambda_T]$ and $E_F^*(R,P)=(R-\lambda_T)_+$ for all $P\ge 0$.
\end{proof}

\section{Group bounds, pure Bell separations, and sharp helper thresholds}\label{sec:helpers}

In this section we prove Theorem~\ref{thm:helpers}. Throughout, drop all singleton hyperedges (which are preparable locally).

\subsection{Group Schmidt-slicing inequalities}\label{subsec:group-bounds}

We prove Theorem~\ref{thm:helpers}(a) in full generality, including parallel helpers connecting the same pair of terminal groups.

\begin{proof}[Proof of Theorem~\ref{thm:helpers}(a)]
Partition the terminal set $T$ into $a\ge 2$ nonempty groups of sizes $s_1,\dots,s_a$ with $s=\sum_{j=1}^a s_j$. Every edge in the network is either internal to a single group (with at least two terminals) or a Bell pair between a terminal and a helper, and helpers are pairwise nonadjacent. Recall $N_v$ (product of all input edge dimensions at terminal $v$), $L_j$ (product of internal edge dimensions in group $j$), $B_j=(\prod_{v\in j} N_v)/L_j$ (dividing by $L_j$ once), and $B=\prod_{j=1}^a B_j$.

\emph{Record normalization and group compression.}
Fix a successful product Kraus record with helper bras $h_\ell$ and terminal matrices $J_v$. Evaluate the instrument on the comparison input consisting of the maximally mixed product state across all input registers. Its record weight is
\[
  u = \prod_\ell \frac{\|h_\ell\|_2^2}{\dim\cH_\ell} \prod_{v\in T} \frac{\|J_v\|_F^2}{N_v}, \qquad \sum_z u_z \le 1.
\]
Records with $u=0$ produce zero actual output and are omitted. For $u>0$, set $G_v=\sqrt{N_v}\,J_v/\|J_v\|_F$ (so $\|G_v\|_F^2=N_v$) and let $\phi=\bigotimes_\ell (h_\ell/\|h_\ell\|_2)$ be the tensor product of normalized helper coefficient arrays, viewed as a unit state on the outer ports grouped by terminal group. At each group $j$, apply the coisometry projecting the group's output onto the $K$-dimensional span of unanimous words $|i,\dots,i\rangle$ ($1\le i\le K$) and identifying them with $|i\rangle$. This preserves the amplitude on $|G_T(K)\rangle$ as the inner product with the compressed target $G=G_{[a]}(K)=K^{-1/2}\sum_{i=1}^K |i\rangle^{\otimes a}$ and cannot increase branch norms. The compressed output vector for this record is
\[
  \psi = \sqrt{u}\,\Bigl(\bigotimes_{j=1}^a R_j\Bigr)\phi,
\]
where row $i$ of $R_j$ contracts rows $i$ of $\{G_v:v\in j\}$ against the normalized internal edges of group $j$, leaving the outside helper-link labels open. Indeed, each outer Bell normalization $d^{-1/2}$ is matched precisely by the helper factor $(\dim\cH_\ell)^{-1/2}$ in $\sqrt{u}$. Summing over all records gives $\sum_z \|\psi_z\|^2 \le p$ and $\sum_z |\langle G_{[a]}(K)|\psi_z\rangle|^2 = pF$.

Holding the outside labels of group $j$ fixed, the counting H\"older argument of~\eqref{eq:row-holder} applied to the internal edges of group $j$ yields
\[
  \|(R_j)_{i,:}\|_2 \le L_j^{-1/2}\prod_{v\in j} \|(G_v)_{i,:}\|_2,
\]
after squaring and summing over the disjoint lists of outside labels at each terminal in group $j$. Applying counting H\"older over $i=1,\dots,K$ with equal exponents $s_j$ gives
\[
  \sum_{i=1}^K \|(R_j)_{i,:}\|_2^{2/s_j}
  \le L_j^{-1/s_j}\prod_{v\in j}\Bigl(\sum_{i=1}^K \|(G_v)_{i,:}\|_2^2\Bigr)^{1/s_j}
  = B_j^{1/s_j}.
\]
The same upper bound holds for the singular values $\sigma_{j,r}$ of $R_j$: the diagonal entries $\|(R_j)_{i,:}\|_2^2$ of $R_j R_j^*$ are convex averages of the eigenvalues $\sigma_{j,r}^2$ with doubly stochastic weights (squared moduli of the unitary eigenvector matrix), and $x\mapsto x^{1/s_j}$ is concave on $[0,\infty)$, so
\begin{equation}\label{eq:group-sv-moment}
  \sum_r \sigma_{j,r}^{2/s_j} \le \sum_{i=1}^K \|(R_j)_{i,:}\|_2^{2/s_j} \le B_j^{1/s_j}.
\end{equation}

\emph{Proof of $p(KF)^s\le B$.}
Fix $H>0$ and set $M_j=\sqrt{B_j}\,H^{-s_j/2}$. At each group $j$, discard the left singular subspace of $R_j$ with singular values strictly greater than $M_j$; by~\eqref{eq:group-sv-moment}, the discarded dimension is at most $B_j^{1/s_j}/M_j^{2/s_j}=H$. Let $P_j$ be the orthogonal projector onto the retained space (or any subspace thereof obtained by discarding additional dimensions below), and put $T_j=P_j R_j$. Then
\begin{equation}\label{eq:group-trunc-bounds}
  \|T_j\|_{\op} \le M_j, \qquad
  \|T_j\|_F^2 = \sum_r \sigma_r(T_j)^2 \le M_j^{2-2/s_j}\sum_r \sigma_{j,r}^{2/s_j} \le H M_j^2.
\end{equation}
For the ideal vector $G=K^{-1/2}\sum_{i=1}^K |i\rangle^{\otimes a}$, whose one-group reduced states are $I_K/K$, the union bound for commuting projectors gives $\|(I-\bigotimes_j P_j)G\|^2 \le D_{\mathrm{disc}}/K$, where $D_{\mathrm{disc}}$ is the sum of all discarded dimensions across the $a$ groups.

Using only the initial singular-value truncations ($D_{\mathrm{disc}}\le aH$), we bound the retained overlap via
\begin{align*}
  \Bigl\|\Bigl(\bigotimes_{j=1}^a T_j^*\Bigr)G\Bigr\|_2
  &\le \|(T_1^*\otimes I)G\|_2 \prod_{j=2}^a \|T_j\|_{\op} \\
  &= \frac{\|T_1\|_F}{\sqrt{K}}\prod_{j=2}^a \|T_j\|_{\op}
  \le \sqrt{\frac{H}{K}}\prod_{j=1}^a M_j
  = \sqrt{\frac{H}{K}}\sqrt{B}\,H^{-s/2}.
\end{align*}
Therefore, for each record,
\[
  |\langle G|\psi_z\rangle| \le \sqrt{\frac{aH}{K}}\|\psi_z\| + \sqrt{u_z}\sqrt{\frac{HB}{K}} H^{-s/2}.
\]
Taking the Euclidean norm over $z$ (using $\sum_z\|\psi_z\|^2\le p$ and $\sum_z u_z\le 1$) gives
\begin{equation}\label{eq:group-basic-rec}
  \sqrt{pF} \le \sqrt{\frac{aHp}{K}} + \sqrt{\frac{HB}{K}} H^{-s/2}.
\end{equation}
If $F=0$ the bound is trivial. For $F>0$, set $H=KF/(4a)$; absorbing the first term into the left-hand side and squaring yields $p(KF)^s \le 4(4a)^{s-1} B$. Applying this inequality to $j_0$ independent tensor-power repetitions of the instrument (raising $p,F,K,B$ to their $j_0$-th powers) and taking $j_0$-th roots as $j_0\to\infty$ removes the constant factor, proving $p(KF)^s\le B$.

\emph{Refinement $p(KF)^{s+a/2-1}\le B$ for pairwise helpers.}
Assume now that every helper connects to exactly two distinct groups, forming a loopless multigraph on the $a$ groups (parallel helpers allowed). Pass to the $j_0$-fold tensor power of the entire instrument, keeping the same group multigraph by treating all $j_0$ copies of a given helper as a single bipartite helper laboratory; write $p,F,K,B$ temporarily for the $j_0$-th powered quantities.

Each normalized helper array is a bipartite unit vector between its two incident groups. Order its Schmidt coefficients decreasingly and partition the Schmidt index set into dyadic intervals $[l_e, 2l_e)$ with $l_e\in\{1,2,4,\dots\}$. On piece $l_e$, the rank is at most $l_e$ and every Schmidt coefficient is at most $l_e^{-1/2}$ (since the sum of squares up to index $l_e$ is at most~$1$). Because each original helper has fixed input dimension, the tensor product of all helpers expands into at most $J=\poly(j_0+1)$ dyadic pieces $\phi=\sum_{\ell} \phi_\ell$. For a piece with parameters $(l_e)$, set $d_i=\prod_{e\ni i} l_e$ for each group $i=1,\dots,a$. If $\min_i d_i < H$, select one group $i$ with $d_i<H$; on this piece, $\phi_\ell$ has rank at most $d_i$ across group $i$ versus the rest, so $(\bigotimes_j R_j)\phi_\ell$ has support of dimension at most $d_i<H$ at group $i$. Enlarge the discarded space at that group by adding this support. Doing so for every low piece kills all low pieces at a total additional dimension cost at most $JH$, leaving $D_{\mathrm{disc}}\le (a+J)H$ while preserving~\eqref{eq:group-trunc-bounds}.

Every surviving piece satisfies $d_i\ge H$ for all $i=1,\dots,a$, whence multiplying over all $a$ groups gives $\prod_e l_e^2 = \prod_{i=1}^a d_i \ge H^a$, i.e., $\prod_e l_e^{-1/2}\le H^{-a/4}$. Fix such a surviving piece and expand each helper in its Schmidt basis. For each target index $x\in\{1,\dots,K\}$, the amplitude $\langle x,\dots,x|(\bigotimes_j T_j)\phi_\ell\rangle$ is a multilinear contraction of the $a$ group row arrays $(T_i)_{x,:}$ (in the Schmidt bases) weighted by the Schmidt coefficients, each bounded by $l_e^{-1/2}$. Moving each helper's diagonal Schmidt matrix onto one of its two incident endpoints scales the Euclidean norm of that row slice by at most $l_e^{-1/2}$. Since every helper connects two \emph{distinct} groups (even with parallel helpers), iterated counting Cauchy--Schwarz over the helper indices bounds the contraction magnitude for index $x$ by $\bigl(\prod_e l_e^{-1/2}\bigr)\prod_{i=1}^a \|(T_i)_{x,:}\|_2$. Summing over $x=1,\dots,K$, applying Cauchy--Schwarz across $x$ using the Frobenius bounds~\eqref{eq:group-trunc-bounds} on \emph{two} groups (say $i=1,2$) and the operator-norm bounds $\|(T_i)_{x,:}\|_2\le\|T_i\|_{\op}\le M_i$ on the remaining $a-2$ groups yields
\begin{align*}
  \bigl|\langle G|(\textstyle\bigotimes_j T_j)\phi_\ell\rangle\bigr|
  &\le \frac{H^{-a/4}}{\sqrt{K}}\sum_{x=1}^K \prod_{i=1}^a \|(T_i)_{x,:}\|_2 \\
  &\le \frac{H^{-a/4}}{\sqrt{K}}\|T_1\|_F \|T_2\|_F \prod_{i=3}^a \|T_i\|_{\op}
  \le \frac{H^{1-a/4}}{\sqrt{K}}\sqrt{B}\,H^{-s/2}.
\end{align*}
Summing over all at most $J$ surviving pieces and taking the Euclidean norm over records gives
\begin{equation}\label{eq:group-dyadic-rec}
  \sqrt{pF} \le \sqrt{\frac{(a+J)Hp}{K}} + J\sqrt{\frac{B}{K}}\,H^{1-a/4-s/2}.
\end{equation}
For $F>0$, setting $H=KF/[4(a+J)]$, absorbing the first term, and squaring gives $p(KF)^{s+a/2-1} \le 4J^2[4(a+J)]^{s+a/2-2} B$. Since the prefactor is polynomial in $j_0+1$, taking $j_0$-th roots and letting $j_0\to\infty$ proves $p(KF)^{s+a/2-1}\le B$.
\end{proof}

\subsection{One-helper pure Bell exponent separation}\label{subsec:windmill}

\begin{proof}[Proof of Theorem~\ref{thm:helpers}(b)]
Take $g\ge 2$ disjoint terminal pairs $(u_i,v_i)$ and a single helper $h$, with unit Bell edges $hu_i,hv_i,u_iv_i$ ($i=1,\dots,g$). For $D_e=2^n$ the following equalities and bounds are literal; for general unit weights ($\log D_e(n)=n+o(n)$) add $o(n)$ to the exponents on the right. Grouping the terminals into the $g$ pairs gives $a=g$, $s=2g$, $N_{u_i}=N_{v_i}=2^{2n}$, $L_i=2^n$, hence $B_i=2^{3n}$ and $B=2^{3gn}$. Theorem~\ref{thm:helpers}(a) and Theorem~\ref{thm:all-recipient}(a) (using the singleton cut at $u_1$, of weight~$2$) yield
\[
  p(KF)^{2g} \le 2^{3gn}, \qquad KF \le 2^{2n}.
\]
Taking logarithms gives $2g(R-E_F)\le 3g + E_p$ and $R-E_F\le 2$, hence $E_F^*(R,P)\ge (R-\min\{2,3/2+P/(2g)\})_+$, $D_T(x)\ge g(2x-3)_+$ for $x\le 2$, and $D_T(x)=+\infty$ for $x>2$.

For achievability, consider the all-site partition function $d_w(x)$ on $V=T\cup\{h\}$. For any partition $\pi$ of $V$, if triangle $i$ is split into $b_i\in\{1,2,3\}$ blocks, its edges contribute $0,2,3$ respectively, while $|\pi|-1\le \sum_{i=1}^g (b_i-1)$ because the block containing $h$ is shared across all $g$ triangles. For $0\le x\le 2$, each triangle contributes at most $\max(0,x-2,2x-3)=(2x-3)_+$, so $d_w(x)=g(2x-3)_+$ (attained by the all-singleton partition when $x\ge 3/2$ and the one-block partition when $x\le 3/2$), and every all-site cut has weight at least~$2$. Running the all-site protocol of Theorem~\ref{thm:all-recipient}(b) and deleting $h$ from the output GHZ state by measuring $h$ in the Hadamard basis with a local Pauli-$Z$ parity correction at one terminal attains the entire surface $E_F^*(R,P)=(R-\min\{2,3/2+P/(2g)\})_+$ and $D_T(x)=g(2x-3)_+$ on $[0,2]$.

In contrast, any terminal partition $\pi$ of $V$ must place $h$ in the same block as at least one terminal, say $u_1$. Then triangle~$1$ can split into at most two blocks (contributing at most $x-2\le 0$ at $x=2$), while each remaining triangle contributes at most $2x-3=1$. Merging $h$ with $u_1$ and leaving all other terminals as singletons attains $d_{\partsub}(2)=g-1 < g = D_T(2)$. At $g=2$ ($5$ sites), $D_T(2)=2$ against $d_{\partsub}(2)=1$.
\end{proof}

\begin{remark}[Persistence on arbitrary helper trees and larger terminal counts]\label{rem:windmill-ext}
The strict separation at $g=2$ persists on a connected helper tree of any prescribed size: attaching a path of extra helpers to $h$ via unit links (or subdividing an outer Bell link into a path of helpers) preserves all terminal-partition minima, while grouping the extra helpers with $h$ preserves the converse and Bell swapping preserves achievability. Likewise, for any $|T|\ge 4$ and any nonempty helper forest, one may embed the $g=2$ windmill on four terminals and one helper of the forest, add the remaining forest edges with no further terminal incidences, and attach each additional terminal via a weight-$2$ Bell link to an existing terminal: for achievability up to rate~$2$, the neighbor copies the computational-basis label coherently into a fresh local ancilla by controlled XOR and teleports that ancilla over the new Bell link; grouping new terminals with their neighbors preserves the converse, and co-location preserves the partition deficit~$1$ at $x=2$.
\end{remark}

\subsection{Deterministic pure Bell separation with three independent helpers}\label{subsec:bell-groups}

\begin{proof}[Proof of Theorem~\ref{thm:helpers}(c) (converse and partition strength)]
Take three groups $G_1,G_2,G_3$ of $g\ge 3$ terminals each, and three independent helpers $h_1,h_2,h_3$, where $h_k$ is joined by a unit Bell link to every terminal in $\bigcup_{j\ne k} G_j$. Within each group $G_j$, place a complete graph with uniform edge weight $w=S/\binom{g}{2}$, where $R_0=g+1/2$ and $S=gR_0+1/2-2g$. (All weights are rational and denominators may be cleared; at $g=3$, $R_0=7/2$, $S=5$, and $w=5/3$.) Each terminal has total incident weight $2+2S/g$, each group has internal weight $S$ and total weight $m/3=2g+S$, so $m=3(2g+S)$ and the group parameter in Theorem~\ref{thm:helpers}(a) is $B=2^{nm+o(n)}$ (with literal equality $B=2^{nm}$ when $D_e=2^{nw_e}$). Since $s=3g$ and $a=3$ with every helper touching two distinct groups, Theorem~\ref{thm:helpers}(a) gives
\begin{equation}\label{eq:bell-groups-bound}
  p(KF)^{3g+1/2} \le B = 2^{nm+o(n)},
\end{equation}
whence $(3g+1/2)(R-E_F)\le m + E_p$. Substituting $m=3(gR_0+1/2)$ yields
\[
  C_{\GHZ}^{\SEP} \le \frac{m}{3g+1/2} = \frac{gR_0+1/2}{g+1/6} < R_0
\]
(since $g\ge 3 > 5/2$), and at $R=R_0$, $E_p+(3g+1/2)E_F \ge (3g+1/2)R_0 - m = (g-5/2)/2$. At $g=3$, $m=33$, giving $C_{\GHZ}^{\SEP}\le 66/19 < 7/2$ and $E_p+\frac{19}{2}E_F\ge \frac{1}{4}$ at rate $7/2$.

We now prove $\tau=R_0$. Color every vertex by its block in a terminal partition $\pi$, and let $k\in\{1,2,3\}$ be the number of distinct colors used on the three helpers. We must show $c_w(\pi) - (|\pi|-1)R_0 \ge 0$. Assign each group $G_j$ an initial charge of $2g+S - gR_0 = 1/2$, paying for all $2g$ incident helper links and all internal edges of $G_j$ while crediting each terminal with its own block ($-R_0$). Now adjust for merged blocks:
\begin{itemize}
\item A non-helper color appearing on $b>0$ terminals of $G_j$ saves $w\binom{b}{2}$ on internal edges and loses $(b-1)R_0$ in block credits, changing the charge by at least $(b-1)R_0 - w\binom{b}{2}\ge 0$ (the concave charge is $0$ at $b=1$ and $g-1$ at $b=g$, hence is nonnegative throughout). Counting each group separately only underestimates lost credits when a non-helper color spans multiple groups.
\item A helper color appearing on $b>0$ terminals of $G_j$, where $\nu\in\{0,1,2\}$ of the two helpers incident to $G_j$ bear that color, saves $\nu b$ on outer links plus $w\binom{b}{2}$ internally and loses $b$ terminal credits (since the helper color is charged globally below), changing the charge by
\[
  f_\nu(b) = (R_0-\nu)b - w\binom{b}{2}.
\]
By concavity in $b\in[1,g]$, the minimum occurs at $b=1$ or $b=g$, where $f_\nu(1)=R_0-\nu$ and $f_\nu(g)=g(R_0-\nu)-S=(2-\nu)g-1/2$. For $\nu\in\{0,1\}$, $f_\nu(b)\ge R_0-1$; for $\nu=2$, $f_2(b)\ge -1/2$.
\end{itemize}
Finally, subtract $(k-1)R_0$ from the sum of the three group charges to account for the $k$ helper colors (relative to the $-1$ in $|\pi|-1$).
\begin{itemize}
\item If $k=1$, the single helper color has $\nu=2$ in every group, so each group contributes at least $1/2-1/2=0$, and $(k-1)R_0=0$.
\item If $k=2$, the group incident to the two like-colored helpers pays at least $1/2-1/2=0$, while each of the other two groups pays at least $1/2$. Because $\pi$ is a terminal partition, the minority helper color must appear on at least one terminal; that color has $\nu\le 1$ in every group and therefore adds at least $R_0-1$, making the net total at least $0+1/2+1/2+(R_0-1)-R_0=0$.
\item If $k=3$, all three helper colors have $\nu\le 1$ everywhere and each must appear on at least one terminal, giving total at least $3/2+3(R_0-1)-2R_0 = R_0-3/2 = g-1 \ge 0$.
\end{itemize}
Thus $c_w(\pi)\ge (|\pi|-1)R_0$ for all terminal partitions. Equality holds for the $k=2$ partition placing $G_1\cup\{h_2,h_3\}$ in one block, $h_1$ with one terminal of $G_2$ in a second block, and all remaining $2g-1$ terminals as singletons. Hence $\tau=R_0$.
\end{proof}

The achievable lower bound $C_{\GHZ}^{\LOCC}\ge m/(3g+1)$ ($33/10$ at $g=3$) will be proved in Section~\ref{subsec:announcements} immediately after establishing the local linear announcement criterion.

\subsection{Local linear announcements, cover duality, and sharp thresholds}\label{subsec:announcements}

For integer edge weights with total weight $m=\sum_e w_e$, write $f(S)=\sum_{e:e\cap S\ne\varnothing} w_e$ for the weight of edges meeting $S\subseteq V$ and $e(S)=m-f(V\setminus S)$ for the weight of edges contained in $S$.

\begin{lemma}[Local linear announcements over binary extension fields]\label{lem:local-announcements}
Consider an integer-weighted multihypergraph of total weight $m$, an integer target fiber dimension $l\ge 0$, and integers $b_J\ge 0$ prescribed for a collection of terminal subsets $J\subseteq T$. Suppose nonnegative integers $(q_v)_{v\in V}$ satisfy $q(V)=m-l$ (where $q(S)=\sum_{v\in S} q_v$) and
\begin{equation}\label{eq:announcement-cond}
  q(S)\le f(S)-b_J \quad (\forall\,S\supseteq J), \qquad
  q(S)\le f(S) \quad (\forall\,S\subseteq V).
\end{equation}
Then over a sufficiently large finite field $\FF_{2^a}$, there exists a linear map assigning $q_v$ public linear forms over $\FF_{2^a}$ supported on the incident edges of each site $v\in V$, such that the $m-l$ forms are linearly independent and, on every syndrome fiber (an affine space of dimension~$l$ over $\FF_{2^a}$), the joint observations of each stipulated subset $J$ have rank at least $b_J$. Moreover, if the joint observations of all terminals $T$ are injective on the fiber (rank~$l$), then measuring all helper registers in the binary Fourier basis leaves a pure state on $T$ with local Pauli-$Z$ phase corrections and uniform superposition over the fiber.
\end{lemma}

\begin{proof}
Construct a bipartite graph between the $m-l$ announcement rows (each owned by a vertex $v$ and adjacent to the $f(\{v\})$ edge coordinates incident to $v$) and the $m$ edge coordinates. Because rows of the same owner have identical neighborhoods, Hall's condition for matching all $m-l$ rows to distinct edge coordinates is exactly $q(S)\le f(S)$ for all $S\subseteq V$. (Hall's matching theorem follows by the alternating-path argument recalled in the proof of Lemma~\ref{lem:birkhoff} below.) For each stipulated $J$, to ensure that appending the $f(J)$ coordinate rows seen by $J$ achieves total rank at least $m-l+b_J$, contract those $f(J)$ coordinate pivots and match at least $\max(0,m-l+b_J-f(J))$ announcement rows to the $m-f(J)$ coordinates outside them. For any owner set $S$, its neighborhood outside the $J$-coordinates has size $f(S\cup J)-f(J)$, so its deficiency is at most
\[
  q(S) - \bigl(f(S\cup J)-f(J)\bigr)
  \le q(S\cup J) - f(S\cup J) + f(J) \le f(J) - b_J
\]
by~\eqref{eq:announcement-cond}. Adjoining $f(J)-b_J$ dummy columns adjacent to all rows satisfies Hall's condition and yields the required matching of size at least $\max(0,m-l+b_J-f(J))$.

Assign an independent formal variable to each allowed entry of every announcement row. Each matching specifies a square minor with a unique permutation monomial of coefficient $\pm 1$, nonzero over $\FF_2$. By the finite-field specialization argument of Proposition~\ref{prop:det-endpoint}, all finitely many minors remain simultaneously nonzero at some specialization over a sufficiently large binary extension field $\FF_{2^a}$.

Announcing the $m-l$ syndromes yields a uniform outcome and leaves the uniform superposition over the affine fiber; subtracting a fixed public representative locally shifts it to the $l$-dimensional kernel $K\subseteq\FF_{2^a}^m$. If the joint terminal observation map $\Phi_T\colon K\to\bigoplus_{v\in T}\FF_{2^a}^{f(\{v\})}$ is injective, then measuring all helper registers in the binary Fourier basis (viewing $\FF_{2^a}\cong\FF_2^a$) yields a phase $(-1)^{\ell(x)}$ for a binary linear form $\ell\colon K\to\FF_2$. By injectivity of $\Phi_T$, $\ell$ factors through $\Phi_T(K)$ and extends by basis extension to a binary linear form on $\bigoplus_{v\in T}\FF_{2^a}^{f(\{v\})}$, which splits as a sum of local binary linear forms at the terminals and is removed by local Pauli-$Z$ gates (even when no individual terminal sees the full word $x$). Injectivity of $\Phi_T$ also ensures that distinct kernel words produce orthogonal terminal states, so the Fourier outcomes do not bias amplitudes.
\end{proof}

\begin{lemma}[Exact-cover duality and rational batch implementation]\label{lem:cover-duality}
Let $g(S)\in\RR$ be given for every nonempty $S\subseteq V$. The system of real inequalities $q(S)\le g(S)$ ($\varnothing\ne S\subseteq V$) and $q(V)\ge g(V)$ in variables $(q_v)_{v\in V}$ is feasible if and only if every fractional exact cover $W=(W_S)_{\varnothing\ne S\subseteq V}$ (meaning $W_S\ge 0$ and $\sum_{S\ni v} W_S=1$ for all $v\in V$) satisfies
\begin{equation}\label{eq:cover-dual}
  \sum_{\varnothing\ne S\subseteq V} W_S\, g(S) \ge g(V).
\end{equation}
If all $g(S)$ are rational and~\eqref{eq:cover-dual} holds, there exists a rational feasible solution $q\in\QQ^V$.
\end{lemma}

\begin{proof}
Necessity is immediate by summing $W_S q(S)\le W_S g(S)$ over $S$ and using $q(V)\ge g(V)$. For sufficiency, apply Fourier--Motzkin elimination one variable $q_v$ at a time: retain all inequalities where $q_v$ has coefficient~$0$, and for every pair consisting of a lower bound and an upper bound on $q_v$, form their nonnegative combination canceling $q_v$. The eliminated system is sufficient because any solution to it leaves a nonempty interval (possibly unbounded) for $q_v$, from which a rational value can be chosen by back substitution when all coefficients are rational. If the original system is infeasible, elimination produces a nonnegative combination of the original inequalities with zero left-hand side and strictly negative right-hand side. Because every constraint $q(S)\le g(S)$ has a nonzero nonnegative normal vector, the sole constraint $-q(V)\le -g(V)$ must enter with strictly positive coefficient $\alpha>0$. Dividing the other coefficients by $\alpha$ gives nonnegative weights $W_S$ satisfying $\sum_{S\ni v} W_S=1$ for all $v$ and $\sum_S W_S g(S) < g(V)$, violating~\eqref{eq:cover-dual}.
\end{proof}

When applying Lemma~\ref{lem:local-announcements} to rational weights $v_e\le w_e$ and rational $l,b_J$, Lemma~\ref{lem:cover-duality} yields rational $q_v$. Clearing all denominators simultaneously (including $v_e,l,b_J,q_v$) by a single positive integer $D$ yields an integer instance; over $\FF_{2^a}$, one batch consumes $aDv_e$ binary units on edge $e$ and yields $aDl$ fiber bits. At length $n$, run
\[
  \min\biggl(\Bigl\lfloor\frac{n}{aD}\Bigr\rfloor,\;\min_{v_e>0}\Bigl\lfloor\frac{\lfloor\log D_e(n)\rfloor}{aDv_e}\Bigr\rfloor\biggr)
\]
parallel batches (whose count divided by $n$ tends to $1/(aD)$ even with $o(n)$ supply deviations; zero-supply designs need no protocol). For irrational real weights $w$ in Propositions~\ref{prop:two-helpers} and~\ref{prop:tau-over-b}, choose a sequence of rational design weights $v^{(j)}\le w$ supported on $\{e:w_e>0\}$ converging to $w$ from below (so $\tau(v^{(j)})\to\tau(w)$ by continuity of finite minima of linear functions), and switch from design $j$ to $j+1$ along a strictly increasing sequence $N_j$ chosen so that every length $n\ge N_j$ using design $j$ attains its rate and cost per copy within $1/j$.

\begin{proof}[Proof of Theorem~\ref{thm:helpers}(c) (achievable lower bound)]
In the three-group Bell network of Section~\ref{subsec:bell-groups}, set $r=m/(3g+1)$ (with $m=3(2g+S)$) and assign rational announcement weights $q_v=2+2S/g-r$ to every terminal and $q_h=2g-2r/3$ to every helper. Since $g\ge 3$ implies $3\le r\le 3g/2$ and $2+2S/g = 2g-1+1/g > r$, all weights are nonnegative and $3g q_v + 3 q_h = m - r$. For any subset $U\subseteq V$ containing $h\in\{0,1,2,3\}$ helpers and $b_i\in\{0,\dots,g\}$ terminals from group $i$, let $\nu_i\in\{0,1,2\}$ be the number of selected helpers incident to group $i$. Each helper contributes $2g$ incident outer edges while each group contributes $b_i(2+2S/g)-w\binom{b_i}{2}$ minus $\nu_i b_i$ double-counted outer edges, so
\[
  f(U) - q(U) = \frac{2hr}{3} + \sum_{i=1}^3 \Bigl[b_i(r-\nu_i) - w\binom{b_i}{2}\Bigr].
\]
For $b_i>0$, concavity in $b_i\in[1,g]$ bounds the $i$-th summand below by $\min\bigl(r-\nu_i,\, g(r-\nu_i)-S\bigr) = \min\bigl(r-\nu_i,\, g(2-\nu_i)-r/3\bigr)$ (using $S=m/3-2g=gr+r/3-2g$). Since $3\le r\le 3g/2$, this minimum is at least $r$, $r/3$, and $-r/3$ for $\nu_i=0,1,2$ respectively.
\begin{itemize}
\item For $h=0$: every $\nu_i=0$, so $f(U)-q(U)\ge r$ whenever $U\cap T\ne\varnothing$ and $0$ if $U=\varnothing$.
\item For $h=1$: one group has $\nu_i=0$ and two have $\nu_i=1$, so any occupied group contributes at least $r/3$, giving $f(U)-q(U)\ge 2r/3+r/3=r$ whenever $U\cap T\ne\varnothing$ (and $\ge 2r/3\ge 0$ if $U\cap T=\varnothing$).
\item For $h=2$: at most one group has $\nu_i=2$, so $f(U)-q(U)\ge 4r/3 - r/3 = r$ for all $U$.
\item For $h=3$: all three groups have $\nu_i=2$, so $f(U)-q(U)\ge 2r - 3(r/3) = r$ for all $U$.
\end{itemize}
Thus~\eqref{eq:announcement-cond} holds with $l=r$ and $b_{\{v\}}=r$ for every terminal $v\in T$. By Lemma~\ref{lem:local-announcements} (after clearing denominators), every terminal individually sees the entire $r$-symbol fiber, giving exact deterministic GHZ distillation at rate $r=m/(3g+1)$ ($33/10$ at $g=3$). (This rate is tight for the single-terminal constraint system~\eqref{eq:two-helper-lp}: the fractional cover placing weight $1/2$ on each terminal singleton and $1/2$ on each group together with its two incident helpers has total weight $W=(3g+3)/2$ and $\sum_U W_U f(U)-m=m/2$.)
\end{proof}

We now prove all three assertions of Theorem~\ref{thm:helpers}(d) in turn. For at most two helpers, tightness of the partition bound was proved for every finite-alphabet classical discrete memoryless multiple source by Pathegama and Bhattacharya~\cite{PathegamaBhattacharya2026} and for Bell-pair multigraphs (via exact integer tree packing) by Nilsson~\cite{Nilsson2026TwoHelpers,Nilsson2026Packing}; Proposition~\ref{prop:two-helpers} gives a coherent hypergraph construction and quantum converse extending capacity tightness to arbitrary weighted multihypergraphs of unrestricted edge size via cover uncrossing and local linear announcements.

\begin{proposition}[At most two helpers always attain $\tau$]\label{prop:two-helpers}
If $|V\setminus T|\le 2$, then exact deterministic finite-round $\LOCC$ protocols achieve $C_{\GHZ}^{\LOCC}=C_{\GHZ}^{\SEP}=\tau$ on every weighted multihypergraph.
\end{proposition}

\begin{proof}
The upper bound $C_{\GHZ}^{\SEP}\le\tau$ follows from Corollary~\ref{cor:asymp-converse}. By rational approximation from below (Section~\ref{subsec:announcements}), assume rational weights and rational $0\le r\le\tau$. Applying Lemma~\ref{lem:local-announcements} with $l=r$ and $b_{\{v\}}=r$ for all $v\in T$ requires a rational solution to
\begin{equation}\label{eq:two-helper-lp}
  q(V) = m-r, \qquad
  q(S) \le f(S) - r \quad (S\cap T\ne\varnothing), \qquad
  q(S) \le f(S) \quad (S\cap T=\varnothing).
\end{equation}
Complementing singletons $S=V\setminus\{v\}$ gives $q_v=q(V)-q(V\setminus\{v\})\ge m-f(V\setminus\{v\})=e(\{v\})\ge 0$ ($V\setminus\{v\}$ always meets $T$, so the two $r$ terms cancel). By Lemma~\ref{lem:cover-duality}, feasibility is equivalent to showing that every fractional exact cover $W$ of $V$ by nonempty sets satisfies
\[
  \sum_S W_S \bigl(f(S) - r\,\one_{S\cap T\ne\varnothing}\bigr) \ge m-r.
\]
Choose a minimizing exact cover $W$ (compactness holds because all sets are nonempty) that maximizes the secondary objective $\sum_S W_S |S|^2$. Notice that $f$ is submodular: $f(A)+f(B)\ge f(A\cap B)+f(A\cup B)$. If two incomparable supported sets $A,B$ either intersect in a terminal, or have nonempty intersection with at least one being helper-only, then shifting $\delta=\min(W_A,W_B)>0$ from $\{A,B\}$ to $\{A\cap B, A\cup B\}$ preserves exact coverage, preserves the total subtracted bonus $r\,\one_{S\cap T\ne\varnothing}$, does not increase $\sum_S W_S f(S)$ by submodularity, and strictly increases $\sum_S W_S|S|^2$ since $|A\cup B|^2+|A\cap B|^2-|A|^2-|B|^2 = 2|A\setminus B||B\setminus A|>0$, a contradiction. Therefore, supported sets sharing a terminal are nested, and helper-only sets are nested with every supported set they meet.

Because $|V\setminus T|\le 2$, we can decompose $W$ into a probability mixture of partitions of $V$ indexed by time $t\in[0,1]$:
\begin{enumerate}
\item Assign all supported sets containing \emph{both} helpers disjoint subintervals of $[0,1]$ of lengths equal to their weights $W_S$.
\item On the remaining time interval (of length $1-\sum_{S\supseteq\{h_1,h_2\}} W_S$ for each list), schedule sets containing helper $h_1$ alone disjointly in time, and independently schedule sets containing helper $h_2$ alone disjointly in time. (For one helper, use just one list.) Two simultaneous sets containing different helpers cannot share a terminal, since sets sharing a terminal are nested and would therefore force both helpers into the larger set.
\item Finally, schedule sets containing \emph{no} helper in decreasing order of cardinality. For each such set $S$, every already-scheduled set meeting $S$ must be a superset of $S$ (by nestedness with both terminal-bearing and helper-only sets), and these supersets are disjoint in time. Exact coverage at any vertex of $S$ guarantees that their combined time measure leaves at least $W_S$ unused time on which to place $S$.
\end{enumerate}
At almost every $t\in[0,1]$, the active sets form a partition $\pi_t$ of $V$. Merging every helper-only block of $\pi_t$ into a terminal block produces a terminal partition $\widetilde{\pi}_t$ with $c_w(\widetilde{\pi}_t)\le c_w(\pi_t)$ and the same number of terminal-bearing blocks. Thus
\[
  \sum_{S\in\pi_t}\bigl(f(S)-r\,\one_{S\cap T\ne\varnothing}\bigr)
  = m + c_w(\pi_t) - |\widetilde{\pi}_t| r
  \ge m + c_w(\widetilde{\pi}_t) - |\widetilde{\pi}_t| r
  \ge m - r
\]
by $r\le\tau$. Integrating over $t\in[0,1]$ proves feasibility of~\eqref{eq:two-helper-lp}. Clearing denominators and applying Lemma~\ref{lem:local-announcements} yields deterministic GHZ distillation at rate~$r$.
\end{proof}

\begin{proposition}[General helper lower bound $\tau/b$]\label{prop:tau-over-b}
On any weighted multihypergraph with arbitrary separated helpers: if there are no hyperedges of size at least~$2$, then $\tau=C_{\GHZ}^{\LOCC}=C_{\GHZ}^{\SEP}=0$; otherwise, letting $b=\max_{e:|e|\ge 2}|e|$, we have $C_{\GHZ}^{\LOCC}\ge \tau/b$ (in particular $C_{\GHZ}^{\LOCC}\ge\tau/2$ for every Bell network). Moreover, $C_{\GHZ}^{\LOCC}\ge\lambda_T/(|T|-1)$.
\end{proposition}

\begin{proof}
If every edge is a singleton, Theorem~\ref{thm:all-recipient}(a) gives $MF\le 1$ and $\tau=C_{\GHZ}^{\SEP}=C_{\GHZ}^{\LOCC}=0$. Otherwise $b\ge 2$ is well defined. (The elementary bound $\lambda_T/(|T|-1)$ follows immediately by allocating equal $1/(|T|-1)$ fractions of the inventory to the $|T|-1$ two-terminal routing protocols of Theorem~\ref{thm:all-recipient}(c) from one root terminal to every other terminal, and teleporting coherent copies of a common label.)

For $C_{\GHZ}^{\LOCC}\ge\tau/b$, by rational approximation from below take rational weights and $r=\tau/b$, and test the dual of~\eqref{eq:two-helper-lp} via Lemma~\ref{lem:cover-duality}. As proved in the helper-only elimination step of Proposition~\ref{prop:three-terminal-forest} below (which uses only submodularity and zero bonus on helper-only sets), we may restrict to a fractional exact cover $W$ supported entirely on sets meeting $T$. Let $W_{\mathrm{tot}}=\sum_S W_S\ge 1$ be its total weight. Sample sets independently with probabilities $W_S/W_{\mathrm{tot}}$ until every vertex has appeared, and label each vertex by the draw on which it first appeared. Pick one designated terminal $t_S\in S\cap T$ per supported set $S$; by exact coverage ($\sum_{S'\ni t_S} W_{S'}=1$), the probability that $t_S$ receives its label from a draw of $S$ is precisely $W_S$. Distinct sets that first hit their designated terminals produce distinct terminal-bearing blocks, so the expected number of terminal-bearing blocks in the random partition $\pi$ satisfies $\EE[t_T(\pi)]\ge W_{\mathrm{tot}}$; merging any helper-only blocks yields a terminal partition $\widetilde{\pi}$ with $\EE[|\widetilde{\pi}|]\ge W_{\mathrm{tot}}$ and $c_w(\widetilde{\pi})\le c_w(\pi)$.

Now bound $\EE[t_e(\pi)-1]$ for an edge $e$ of size $k\le b$. Put $1+\delta=\sum_{S:S\cap e\ne\varnothing} W_S$ ($\delta\ge 0$). We claim $\EE[t_e(\pi)-1]\le k\delta$. Proceed by induction on $k=|e|\ge 1$ (trivial for $k=1$ since $t_e(\pi)-1=0$). Condition on the first draw $S_1$ meeting $e$, which leaves a random uncovered subset $U=e\setminus S_1$. Each vertex $v\in e$ has probability $1/(1+\delta)$ of belonging to $S_1$, so $\EE|U| = k(1-1/(1+\delta)) = k\delta/(1+\delta)$. If $U=\varnothing$, the excess $t_e(\pi)-1$ is~$0$. Otherwise, future draws meeting $U$ are independent with union weight $\sum_{S\cap U\ne\varnothing} W_S \le 1+\delta$; by the induction hypothesis on $|U|<k$, the conditional expected excess $t_e(\pi)-1$ (counting $1$ for $S_1$ plus the excess on $U$) is at most $1 + |U|\delta \le |U|(1+\delta)$ (since $|U|\ge 1$). Taking expectation gives $\EE[t_e(\pi)-1]\le (1+\delta)\EE|U|=k\delta$.

Multiplying by $w_e$ and summing over all edges $e$ gives
\[
  \tau(W_{\mathrm{tot}}-1) \le \EE\bigl[c_w(\widetilde{\pi})\bigr] \le \EE\bigl[c_w(\pi)\bigr]
  \le b\sum_e w_e\Bigl(\sum_{S:S\cap e\ne\varnothing} W_S - 1\Bigr)
  = b\Bigl(\sum_S W_S f(S) - m\Bigr).
\]
Dividing by $b$ yields $\sum_S W_S f(S) - W_{\mathrm{tot}} r \ge m - r$, proving feasibility of~\eqref{eq:two-helper-lp} at $r=\tau/b$.
\end{proof}

\begin{proposition}[Three-terminal surface on helper forests]\label{prop:three-terminal-forest}
Let $|T|=3$, let $U=\min_{|\pi|=3} c_w(\pi)$ be the minimum three-block terminal partition cost, let $0\le r\le\lambda_T$, and put $D=(2r-U)_+$. Suppose that every fractional exact cover $W$ of $V$ by sets each containing \emph{exactly one} terminal satisfies
\begin{equation}\label{eq:single-term-cover}
  \sum_S W_S f(S) - m \ge 2r - D.
\end{equation}
Then exact finite-round $\LOCC$ achieves rate $r$ at probability exponent $D$ (deterministically if $D=0$). In particular, whenever the helper graph on $V\setminus T$ is a forest,~\eqref{eq:single-term-cover} holds for all $0\le r\le\lambda_T$, and both $\LOCC$ and $\SEP$ yield
\[
  D_T(x) = (2x-U)_+ \quad (0\le x\le\lambda_T), \qquad
  E_F^*(R,P) = \bigl(R - \min\{\lambda_T,\; (U+P)/2\}\bigr)_+,
\]
with $D_T(x)=+\infty$ for $x>\lambda_T$.
\end{proposition}

\begin{proof}
We first verify that every helper forest satisfies~\eqref{eq:single-term-cover} for all $0\le r\le\lambda_T$. Given a single-terminal exact cover $W$, assign each vertex $v\in V$ marginal probabilities $p_{v,i}=\sum_{S\ni v,i} W_S$ for $i\in T=\{1,2,3\}$ (so $\sum_i p_{v,i}=1$, with terminals deterministic). For any edge $e$, its contribution to $\sum_S W_S f(S)$ is at least $w_e\sum_{i=1}^3 \max_{v\in e} p_{v,i}$ (since the sets containing $i$ and meeting $e$ include those containing $i$ and any fixed $v\in e$). If $e$ contains at most one helper, then under any random coloring of vertices matching the marginals $p_{v,\cdot}$, the expected number of distinct colors on $e$ equals $\sum_i \max_{v\in e} p_{v,i}$ (each terminal has deterministic color, and the single helper adds color $i$ with probability $p_{h,i}$ whenever $i$ is not already present on $e$). If $e$ contains two helpers $u,v$, couple their random colors $(X_u,X_v)$ so that $\Pr(X_u=X_v=i)=\min(p_{u,i},p_{v,i})$ for each $i=1,2,3$, pairing the remaining disjoint marginal masses arbitrarily; then $\Pr(i\in\{X_u,X_v\})=\max(p_{u,i},p_{v,i})$, so the expected number of distinct colors on $e$ again equals $\sum_i\max_{x\in e} p_{x,i}$ even when terminals also lie in $e$. Because the helper graph is a forest, no hyperedge contains three or more helpers. Root each connected component of the helper forest, sample the root color from its marginal, and recursively sample each child conditionally via the pairwise coupling with its parent. Every edge's pair marginal is realized simultaneously, and each realization is a terminal partition $\pi$ into $3$ blocks (since each terminal keeps its own color), giving $\sum_S W_S f(S) - m \ge \EE[c_w(\pi)] \ge U \ge 2r-D$.

\emph{Two-level cover calculation.}
Assume first rational weights and rational $r,D$ satisfying~\eqref{eq:single-term-cover}. Put $l=r+D$ and assign bonuses $b(S)=0,r,l$ according to whether $|S\cap T|$ is $0$, $1$, or $\ge 2$. We prove feasibility of
\begin{equation}\label{eq:three-term-lp}
  q(V) = m - l, \qquad q(S) \le f(S) - b(S) \quad (\varnothing\ne S\subseteq V),
\end{equation}
which automatically implies $q_v\ge 0$ by complementing singletons. By Lemma~\ref{lem:cover-duality}, let $W$ minimize $\sum_S W_S(f(S)-b(S))$ over all fractional exact covers, maximizing $\sum_S W_S|S|^2$ among minimizers. Uncrossing preserves total bonus and cannot increase cost for any helper-only set meeting any other set, and for any two terminal-bearing sets intersecting in a terminal \emph{except} two distinct double-terminal types (where $|A\cap B\cap T|=1$ and $|(A\cup B)\cap T|=3$ could drop the bonus from $2l$ to $r+l$).

We first eliminate all helper-only sets from the minimizing cover. By uncrossing, every supported helper-only set $H$ is comparable to every other supported set it meets. Pick an inclusion-maximal supported helper-only set $H$. All vertices of $H$ belong to the exact same terminal-bearing supported sets, hence have identical missing coverage $\eta\in(0,1]$ supplied by supported helper-only subsets of $H$. Delete all helper-only subsets of $H$ and redistribute their missing coverage by adjoining the entire set $H$ to portions of terminal-bearing sets previously disjoint from $H$ (the total terminal-bearing mass is at least~$1$; its part meeting $H$ contains all of $H$ and has mass $1-\eta$, leaving at least $\eta$ disjoint from $H$). Each unit of addition increases $f$ by at most $f(H)$ by subadditivity, whereas the deleted helper-only subsets of $H$ covered every vertex of $H$ to weight $\eta$ and therefore contributed at least $\eta f(H)$ (counting each edge meeting $H$ at a single incident vertex in $H$). Since distinct maximal helper-only sets are disjoint, repeating this leaves a minimizing cover supported entirely on terminal-bearing sets. Re-maximize $\sum_S W_S|S|^2$ inside this class (using only terminal-intersecting uncrossings). Now any supported set containing all three terminals must be comparable to every supported set; exact coverage precludes any $S$ with $T\subseteq S\subsetneq V$ (an excluded vertex would receive strictly smaller coverage than a terminal), so the only such set is $V$ itself. Deleting $V$ removes its exact cost $m-l$ per unit weight, so renormalizing the remainder (if nonempty) reduces to a cover using only single-terminal sets and double-terminal sets.

Call the supported sets of type $\{i\}$ \emph{positive sets} $A_i$ (total mass $a_i$), and write each supported set of type $T\setminus\{i\}$ as the complement $V\setminus B_i$ of a \emph{negative set} $B_i$ containing terminal $i$ alone (total mass $b_i$). Uncrossing makes each list $A_i$ a chain (nested) and each list $B_i$ a chain (as complements of a nested list), and makes $A_i$ disjoint from $B_j$ for $i\ne j$ (since $A_i$ and $V\setminus B_j$ intersect at terminal $i\ne j$, uncrossing forces comparability, and $V\setminus B_j\subseteq A_i$ is impossible as $|(V\setminus B_j)\cap T|=2>1=|A_i\cap T|$; hence $A_i\subseteq V\setminus B_j$, i.e., $A_i\cap B_j=\varnothing$). Writing $\mathbf{1}_+(v,i)$ and $\mathbf{1}_-(v,i)$ for the sums of weights covering $v$ in the $A_i$ and $B_i$ lists respectively, exact coverage at every vertex $v\in V$ reads $\sum_i \mathbf{1}_+(v,i) + \sum_i(b_i-\mathbf{1}_-(v,i))=1$, so the net positive minus negative coverage at $v$ equals a constant
\[
  c = 1 - \sum_{i=1}^3 b_i = a_i - b_i \qquad (i=1,2,3),
\]
where the second equality comes from evaluating at terminal $i$.

Because $A_i\cap B_j=\varnothing$ for $i\ne j$, any vertex having both positive and negative memberships has both at a single type $i$. Order each chain $A_i$ (and $B_i$) from smallest to largest on a time interval of length $a_i$ (respectively $b_i$), so membership of any vertex is a final subinterval. If $c\ge 0$, remove the last $c$ units of each positive chain $A_i$: every vertex with both signs now has equal membership lengths in $A_i$ and $B_i$, while any vertex with positive membership alone had total length $c$ and disappears. The case $c<0$ is symmetric with signs reversed. Thus the truncated equal-length chains of mass $\min(a_i,b_i)$ agree pointwise almost everywhere, pairing positive sets $A_i$ with complements $V\setminus A_i$. Each matched pair is a terminal bipartition, costing $f(A_i)+f(V\setminus A_i)-r-l \ge (m+\lambda_T)-r-l \ge m-l$ per unit mass (since $\lambda_T\ge r$).

If $c>0$, dividing the residual positive sets by $c$ yields a single-terminal exact cover of total weight~$3$ (bonus $3r$), whose cost per unit of $c$ is $\sum_S W_S f(S) - 3r \ge m + 2r - D - 3r = m - l$ by~\eqref{eq:single-term-cover}. If $c<0$, dividing the residual negative sets by $-c$ yields a single-terminal exact cover $\beta$ whose complements cover every vertex twice (total weight~$3$, bonus $3l$). Since $f(V\setminus B)=m-e(B)$, the needed bound $3m-\sum_B\beta_B e(B)-3l \ge 2(m-l)$ is equivalent to
\begin{equation}\label{eq:neg-cover-bound}
  m - \sum_B \beta_B e(B) \ge l.
\end{equation}
For each edge $e$, let $z_i=\sum_{B\in\text{type }i,\, e\subseteq B}\beta_B$ and $z=\sum_{i=1}^3 z_i$, so $\sum_B \beta_B e(B)=\sum_e w_e z(e)$. Because the negative sets of type $i$ form a chain, the mass of type-$i$ sets meeting $e$ equals $\max_{v\in e}\sum_{B\ni v,\, B\text{ type }i}\beta_B \le 1 - z + z_i$ (as every vertex has total coverage~$1$ and at least $z-z_i$ coverage from full-containment sets of the other two types). Thus the split mass of $e$ within type $i$ is at most $(1-z+z_i)-z_i = 1-z$. When $D=0$ ($l=r$), averaging the isolating cuts of type~$1$ gives $r\le \sum_{B\text{ type }1}\beta_B c_w(\{B,V\setminus B\}) \le \sum_e w_e(1-z(e)) = m-\sum_B\beta_B e(B)$, proving~\eqref{eq:neg-cover-bound}. When $D>0$ ($l=3r-U$), fix a minimizing three-block terminal partition $\{P_1,P_2,P_3\}$ attaining $U$ with $i\in P_i$, and take the isolating cut of $B\cap P_i$ for each type-$i$ set $B$. Summing over all $B$ with weights $\beta_B$ gives at least $3r$. For an edge $e$ meeting $t_e$ blocks of $\{P_1,P_2,P_3\}$: if $t_e=1$ (say $e\subseteq P_1$), only type-$1$ sets can split $e$, contributing at most $1-z$; if $t_e\ge 2$, the split mass of $e$ in any type $i$ meeting $e$ is at most $1-z+z_i$, summing over the $t_e$ active blocks to at most $t_e(1-z)+z \le t_e - z = (t_e-1)+(1-z)$. Summing over all edges yields $3r \le U + m - \sum_B \beta_B e(B)$, giving~\eqref{eq:neg-cover-bound}. The matched pairs, positive remainder, and complementary remainder have weights summing to $\sum_i\min(a_i,b_i)+c_+ + 2(-c)_+ = 1$, completing the dual proof of~\eqref{eq:three-term-lp}.

\emph{Turning the linear fiber into exact GHZ states.}
Clearing denominators and applying Lemma~\ref{lem:local-announcements} to~\eqref{eq:three-term-lp} produces a uniform superposition over an $l$-dimensional vector space $L\cong\FF_{2^a}^l$ in which each terminal observation map $\Phi_i$ has rank at least~$r$ and any two together are injective (so helpers are Fourier-erased with local terminal phase corrections). Let $K_i=\ker\Phi_i\subseteq L$; pairwise injectivity means $K_i\cap K_j=\{0\}$ for $i\ne j$. Choose a basis $\{w_1,\dots,w_b\}$ of $K_3\cap(K_1+K_2)$ and write $w_j=x_j+y_j$ with $x_j\in K_1$, $y_j\in K_2$. The lists $\{x_j\}$ and $\{y_j\}$ are each linearly independent by pairwise disjointness. Extend them to bases of $K_1$ and $K_2$, and extend $\{w_j\}$ to a basis of $K_3$ (whose additional vectors are independent modulo $K_1+K_2$). Extend the resulting basis of $K_1+K_2+K_3$ to all of $L$.

Because terminal $i$'s observation is canonically isomorphic to $L/K_i$, on each paired plane $\operatorname{span}(x_j,y_j)$ the three terminals observe (after invertible local linear relabeling over $\FF_{2^a}$) the triple $(x,y,x+y)\in\FF_{2^a}^3$, while every remaining basis coordinate is observed by exactly two terminals (if in one kernel) or all three terminals (if outside $K_1+K_2+K_3$). Representing each field element by its $a$-bit vector in $\FF_2^a$ and applying Hadamard gates on all $a$ bits of each terminal's plane register sends the normalized state $2^{-a}\sum_{x,y\in\FF_2^a}|x,y,x\oplus y\rangle$ to
\[
  2^{-5a/2}\sum_{u,v,w\in\FF_2^a}\Bigl(\sum_{x,y\in\FF_2^a} (-1)^{(u\oplus w)\cdot x + (v\oplus w)\cdot y}\Bigr)|u,v,w\rangle
  = 2^{-a/2}\sum_{u\in\FF_2^a}|u,u,u\rangle,
\]
which is one exact $a$-bit three-party GHZ symbol. Compressing all $b$ planes this way converts the $l$-symbol fiber into a terminal-only multihypergraph on $T$ with total symbol weight $l-b$: each plane replaces $2$ fiber symbols (one observed symbol per terminal) by $1$ three-party GHZ symbol (still one observed symbol per terminal), preserving every terminal's observed degree $\ge r$. Consequently, the resulting terminal-only multihypergraph has minimum cut at least~$r$ (every singleton degree $\ge r$) and three-block cost equal to the sum of terminal degrees minus total weight $(l-b)$, which is at least $3r-(l-b)\ge 3r-l = 2r-D$. Repeat the rational batch $N$ times and apply Theorem~\ref{thm:all-recipient}(b) jointly to the resulting terminal-only inventory, with the denominator and field degree restored. Per design unit, the limiting exact-output rate is $r$ and the log-probability cost is at most $D$, with deterministic success ($p=1$) if $D=0$.

\emph{General real weights and pointwise cone approximation.}
For helper forests, approximating real $w$ from below by rational $v^{(j)}$ supported on $\{e:w_e>0\}$ and choosing rational rates $r^{(j)}\to r$ below the clips $\lambda_T(v^{(j)})$ (and $U(v^{(j)})/2$ when $D=0$) preserves the forest property and gives the full surface by padding as in Theorem~\ref{thm:all-recipient}(b). Outside forests, when~\eqref{eq:single-term-cover} holds at a single point $(w,r)$, let $C_\pi(v)=c_v(\pi)$ for three-block terminal partitions $\pi$ and $A_W(v)=\sum_S W_S f_v(S)-m(v)$ for the finitely many extreme rational vertices $W$ of the bounded single-terminal exact-cover polytope (as in Lemma~\ref{lem:cone-decomp}). Define a rational homogeneous cone in $(v,y)$ with $v\ge 0$, $v_e=0$ whenever $w_e=0$, and $0\le y\le \lambda_T(v)$, retaining one branch containing $(w,r)$:
\begin{itemize}
\item if $2r\le U(w)$ (including ties $2r=U(w)$), impose $2y\le C_\pi(v)$ for every three-block $\pi$ and $A_W(v)\ge 2y$ for every cover vertex $W$;
\item if $2r>U(w)$, fix a minimizing three-block $\pi_0$ at $w$ and impose $C_{\pi_0}(v)\le C_\pi(v)$ for every $\pi$, $C_{\pi_0}(v)\le 2y$, and $A_W(v)\ge C_{\pi_0}(v)$ for every cover vertex $W$.
\end{itemize}
Decomposing $(w,r)$ into nonnegative combinations of finitely many integral cone generators (as in Lemma~\ref{lem:cone-decomp}) and rounding the nonnegative coefficients down to rationals yields rational pairs $(v,y)$ with $v\le w$, $y\to r$, $(2y-U(v))_+\to D$ (preserving zero cost in the first branch), and~\eqref{eq:single-term-cover} satisfied at every approximant. Applying the rational batch construction along a diagonal sequence of block lengths completes the proof.
\end{proof}

Combining Theorem~\ref{thm:all-recipient}(b)--(c), Theorem~\ref{thm:helpers}(b), Remark~\ref{rem:windmill-ext}, and Propositions~\ref{prop:two-helpers}--\ref{prop:three-terminal-forest} completes the proof of Theorem~\ref{thm:helpers}(d): among helper forests (including independent helpers), the partition surface holds universally if and only if $|T|\le 3$ or $|V\setminus T|=0$, and $(|T|,|V\setminus T|)=(4,1)$ is the first violating pair.

\section{The crossed network family at its cut}\label{sec:crossed}

In this section we prove Theorem~\ref{thm:crossed}. The starting topology and the use of two crossing flattenings are inspired by Nilsson's seven-site Bell graph~\cite[Section~8, Theorems~17--18]{Nilsson2026}, where at internal weight $w=2b$ Nilsson obtains stabilizer rate $23/6$ and an unrestricted public-LOCC loss of at least $\tfrac{1}{2}\log b - O(1)$ bits for performance bounded away from zero (his bound allows limiting rate~$4$, which is not resolved here). Duplicating the recipient gives a family on $6+m_B$ sites with two $(m_B+1)$-party hyperedges ($H_8$ at $m_B=2$). It has positive cut exponent and a strict gap below the partition strength for $16/9 < w < 3$, proved self-contained below.

\subsection{Topology and partition certificate}\label{subsec:crossed-topo}

Let $T=\{A,C\}\cup B_*$ with $|B_*|=m_B\ge 2$ separate recipients, and let $V\setminus T=\{r,s,p,q\}$ be four separated helpers. Assign binary weights per copy as follows:
\begin{itemize}
\item weight $2$ on each of the six outer hyperedges $Ar$, $As$, $B_* s$, $B_* q$, $Cp$, $Cr$ (each $B_*$ edge is a single $(m_B+1)$-party GHZ state carrying one shared index across all sites of $B_*$);
\item weight $1$ on each of the three internal Bell edges $ps$, $qr$, $rs$;
\item weight $w\in[3/2,3]$ on the internal Bell edge $pq$.
\end{itemize}
The eight-site network $H_8$ is the case $m_B=2$ (say $B_*=\{B,B'\}$) and $w=2$.

\begin{lemma}[Partition invariants of the crossed family]\label{lem:crossed-part}
For every $m_B\ge 2$ and $w\in[3/2,3]$, $\lambda_T=4$ and $\tau=\min(4,3+w/2)$. In particular, at $w=2$, $\tau=4$ and $d_{\partsub}(4)=0$.
\end{lemma}

\begin{proof}
First identify all vertices of $B_*$ into a single terminal $B$. For two-block terminal cuts: isolating $A$ crosses the two edge-disjoint paths $ArC$ and $AsB$ of capacity $2$ each, costing at least~$4$ (attained by the singleton cut at $A$). Isolating $B$ crosses the path $BsA$ (capacity~$2$) together with two units along $Bq$ routed to $C$ along $qrC$ and $qpC$ (capacity~$1$ each, valid for all $w\ge 1$), costing at least~$4$. Isolating $C$ costs at least~$4$ by the symmetry $B\leftrightarrow C$, $s\leftrightarrow r$, $q\leftrightarrow p$.

For a three-block terminal partition (separating $A,B,C$), color every helper by the terminal in its block. At $r$ and $s$, the four incident outer links of weight~$2$ cost at least~$4$ in total, plus~$2$ for each of $r,s$ taking a nonneighbor's color (i.e., $r=B$ or $s=C$). Moreover, the path $CpqB$ has edge weights $(2,w,2)$, so it costs at least $\min(2,w)$. If either $r$ or $s$ takes a nonneighbor color, the outer cost is at least~$6$ and $CpqB$ costs at least $\min(2,w)$, giving total cost at least $6+\min(2,w)=\min(8,6+w)$. Otherwise $r\in\{A,C\}$ and $s\in\{A,B\}$. For $(p,q)=(C,B)$, both $ps$ and $qr$ cross while $pq$ costs $w$, giving total cost at least $4+w+2=6+w$ (attained at $r=s=A,p=C,q=B$). For any other distinct colors $p\ne q$, $CpqB$ costs at least $2+w$ (total $\ge 6+w$). For $p=q\in\{B,C\}$, $r$ and $s$ cannot both share that color (since $r\ne B$ and $s\ne C$), so the path $psrq$ changes color at least twice (costing $\ge 2$) while $CpqB$ costs $2$, giving total cost at least $8$. Finally, for $p=q=A$, the two end edges $Cp,Bq$ of $CpqB$ cost~$4$, giving total cost at least $4+4=8$ (attained at $r=s=p=q=A$). Thus the minimum three-block cost is $\min(8,6+w)$, so $\tau=\min(4,\min(8,6+w)/2)=\min(4,3+w/2)$.

Now restore the separate terminals $B_*$. If a terminal partition $\pi$ splits $B_*$ across distinct blocks, merging two blocks containing sites of $B_*$ produces a partition $\pi'$ with $|\pi'|=|\pi|-1$ and reduces $t_e(\pi)$ by~$1$ on each of $B_* s$ and $B_* q$ (saving~$4$ in cost) while never increasing any other edge's cost. Since $4\ge\tau$, we have $c_w(\pi)-\tau(|\pi|-1) \ge c_w(\pi')-\tau(|\pi'|-1)$. Applying the merged estimate and inducting backwards gives $c_w(\pi)\ge\tau(|\pi|-1)$ for all terminal partitions $\pi$. Moreover, any two-block terminal cut splitting $B_*$ already crosses both shared edges $B_* s$ and $B_* q$ (of total weight~$4$), while cuts keeping $B_*$ together cost at least~$4$ by the merged analysis. Keeping $B_*$ merged attains the upper witnesses, proving $\lambda_T=4$ and $\tau=\min(4,3+w/2)$.
\end{proof}

\begin{remark}[Elementary all-site upper bound at $w=2$]\label{rem:h8-all-site}
Treating all $8$ sites of $H_8$ as recipients gives a quick finite upper bound $D_T(4)\le 7$: every all-site cut has weight at least~$4$ (a helper-only side containing $r$ or $s$ crosses at least $4$ outer units, and any nonempty subset of $\{p,q\}$ has cut weight at least~$5$), the all-singleton cost is~$21$, and merging any subset $J$ of singletons saves $\sum_e w_e(|e\cap J|-1)_+\le 4(|J|-1)$ (removing vertices of $J$ in the order $B',A,B,C,r,s,p,q$ down to one vertex decreases the sum by at most~$4$ at each step). Thus $d_w(4)=7\cdot 4-21=7$, achievable by Theorem~\ref{thm:all-recipient}(b) followed by Hadamard deletion of the helpers. In Section~\ref{subsec:crossed-protocols} we bring this all the way down to the exact value $D_T(4)=1/3$.
\end{remark}

\subsection{Basic crossing obstruction via partial matchings}\label{subsec:basic-crossing}

We first prove the basic crossing bound on the crossed family at $w=2$ via Birkhoff--von Neumann partial-matching decomposition, which introduces the crossing flattenings and contraction Bessel inequality needed both here and in Section~\ref{sec:cka-catalysts}.

\begin{lemma}[Partial-matching decomposition of doubly substochastic rectangles]\label{lem:birkhoff}
Every entrywise nonnegative rectangular matrix $P$ whose row sums and column sums are all at most~$1$ is a convex combination of partial-matching matrices ($0$--$1$ matrices with at most one~$1$ in each row and column).
\end{lemma}

\begin{proof}
Augment $P\in\RR_{\ge 0}^{r\times c}$ to the $(r+c)\times(r+c)$ doubly stochastic matrix
\[
  \widetilde{P} = \begin{pmatrix} P & \diag(\one - P\one) \\ \diag(\one - P^\top\one) & P^\top \end{pmatrix}.
\]
In the bipartite graph of positive entries of $\widetilde{P}$, every set $S$ of rows has neighborhood $N(S)$ of size at least $|S|$, because $|S|=\sum_{i\in S}\sum_{j\in N(S)} \widetilde{P}_{ij} \le \sum_{j\in N(S)} 1 = |N(S)|$. By Hall's alternating-path argument, a maximum matching covers all rows: otherwise, starting from an unmatched row and following alternating paths (unmatched edge forward, matched edge backward) either reaches an unmatched column (augmenting the matching) or terminates with a reached row set $S$ whose neighborhood $N(S)$ consists entirely of columns matched back into $S$, giving $|N(S)|=|S|-1<|S|$, a contradiction. Subtracting the smallest matched entry $\alpha>0$ along this permutation matrix from $\widetilde{P}$ preserves equal row and column sums $1-\alpha$, reduces the number of positive entries by at least~$1$, and allows renormalization and induction. Restricting the resulting convex combination of permutation matrices to the upper-left $r\times c$ block expresses $P$ as a convex combination of partial-matching matrices.
\end{proof}

\begin{lemma}[Contraction Bessel inequalities]\label{lem:bessel}
Let $C_1,\dots,C_K$ be the rows of a $K\times D^2$ matrix of operator norm at most~$1$, reshaped as $D\times D$ matrices. Then for every positive semidefinite $D\times D$ matrix $P\succeq 0$,
\begin{equation}\label{eq:bessel}
  \sum_{i=1}^K C_i P C_i^* \le (\tr P) I_D, \qquad
  \sum_{i=1}^K C_i^* P C_i \le (\tr P) I_D.
\end{equation}
\end{lemma}

\begin{proof}
Viewing the reshaped rows $C_i$ as vectors in $\CC^{D\times D}$ with the Frobenius inner product $\langle X,Y\rangle_F=\tr(X^*Y)$, the contraction hypothesis is equivalent to the Bessel inequality $\sum_{i=1}^K |\langle X,C_i\rangle_F|^2 \le \|X\|_F^2$ for all $X\in\CC^{D\times D}$ (equivalently, the synthesis map $(c_i)\mapsto\sum_i c_i C_i$ has operator norm at most~$1$, and the same holds after entrywise conjugation or attaching unit phases to any sublist). For a rank-one $P=yy^*$ and any $x\in\CC^D$,
\[
  \sum_{i=1}^K x^* C_i y y^* C_i^* x = \sum_{i=1}^K |\langle xy^*, C_i\rangle_F|^2 \le \|xy^*\|_F^2 = \|x\|_2^2 \|y\|_2^2 = (\tr P)\|x\|_2^2,
\]
and testing $yx^*$ gives the second inequality. Summing over a spectral decomposition of $P\succeq 0$ proves~\eqref{eq:bessel}.
\end{proof}

\begin{proposition}[Basic crossing inequality on the crossed family at $w=2$]\label{prop:basic-crossing}
On the crossed family at $w=2$ ($m_B\ge 2$) with the exact binary inventory $D=2^{2n}$ ($N=D^2$) on the six outer links, $D_{ps}=D_{qr}=D_{rs}=2^n$, and $D_{pq}=2^{2n}$, every $\SEP$ success map producing target dimension $K\ge 1$ satisfies
\begin{equation}\label{eq:basic-h8}
  p^{1/5} F \le \frac{N}{K} D^{-1/30},
\end{equation}
and consequently $E_p + 5E_F \ge 5(R-4) + 1/3$.
\end{proposition}

\begin{proof}
Group any extra sites of $B_*$ beyond $B,B'$ into $B'$; this can only strengthen $\SEP$. At the grouped $B'$ precompose with the input copy isometry (cloning each shared label $(b,u)$ across the grouped sites of $B'$) and postcompose with the coisometry projecting onto unanimous output words $|i,\dots,i\rangle$ ($1\le i\le K$) and identifying them with $|i\rangle$. The target overlap on $|G_T(K)\rangle$ is unchanged and the compressed branch vectors satisfy $\sum_z\|\psi_z\|^2\le p$. Each outer label has dimension $D$: denote the labels at $A$ by $(a,a')$ in the order $(r,s)$, those at each of $B,B'$ by $(b,u)$ in the order $(s,q)$, and those at $C$ by $(v,c)$ in the order $(p,r)$. For a fixed product Kraus record, contract the four helper bras against the four normalized internal Bell states ($ps,qr,rs$ of dimension $D^{1/2}$ and $pq$ of dimension $D$), leaving the six outer indices open as an array $H(a,a',b,u,v,c)$. When $H\ne 0$, set $\phi=H/\|H\|_2$. Across any split of the four helpers, expanding in the internal Bell labels crossing the split expresses $\phi$ as a sum of product tensors, bounding the flattening rank by the product of crossing internal dimensions. Isolating $\{p,q\}$ (crossing $ps,qr$) and $\{r,q\}$ (crossing $rs,pq$) yields
\begin{equation}\label{eq:flatten-ranks}
  \rank_{(u,v)\mid(a,a',b,c)}\phi \le D, \qquad
  \rank_{(a,u,c)\mid(a',b,v)}\phi \le D^{3/2}.
\end{equation}

\emph{Contraction estimate.}
For four $K\times N$ matrices of operator norm at most~$1$ with reshaped rows $A_i(a,a')$, $B_i(b,u)$, $B'_i(b,u)$, and $C_i(c,v)$ ($1\le i\le K$, where $C_i(c,v)=J_C(i;(v,c))$ up to the normalization specified below), set
\[
  Z(a,a',b,u,v,c) = \sum_{i=1}^K A_i(a,a') B_i(b,u) B'_i(b,u) C_i(c,v).
\]
We claim that the bilinear contraction over all six indices satisfies
\begin{equation}\label{eq:contraction-est}
  \Bigl|\sum_{a,a',b,u,v,c} \phi(a,a',b,u,v,c) Z(a,a',b,u,v,c)\Bigr| \le 2 D^{11/12}.
\end{equation}
By Cauchy--Schwarz and the contraction hypothesis on $B,B'$, the nonnegative $K\times N$ matrix $P_{i,(b,u)}=|B_i(b,u) B'_i(b,u)|$ has every row sum and every column sum at most~$1$. By Lemma~\ref{lem:birkhoff}, attaching the phases of $B_i B'_i$ to the matched entries and using the triangle inequality reduces~\eqref{eq:contraction-est} to a single partial matching---a subset of indices $i$ paired with distinct pairs $(b_i,u_i)$---after absorbing the unit phases into $A_i$.

For each $u$, define $G_u=\sum_{i:u_i=u} C_i^* C_i$. Put $L=D^{5/6}$ and let $P_u$ be the spectral projector of $G_u$ onto eigenvalues strictly greater than $L$. Since each $u$ matches at most $D$ distinct pairs $(b_i,u)$ and $\|C_i\|_F\le 1$, we have $\tr G_u\le D$, and Lemma~\ref{lem:bessel} with $P=I_D$ gives $\sum_u G_u\le D I_D$, whence
\[
  \tr P_u \le D/L, \qquad \sum_u P_u \le L^{-1}\sum_u G_u \le (D/L) I_D.
\]
Split each $C_i = C_i(I-P_{u_i}) + C_i P_{u_i}$, inducing $Z = Z_{\mathrm{lo}} + Z_{\mathrm{hi}}$.
\begin{itemize}
\item For $Z_{\mathrm{lo}}$, view it as a linear map from $(u,v)$ to $(a,a',b,c)$. Acting on slices $x_u(v)$, at each fixed $(b,c)$ the output on $(a,a')$ is a synthesis by $\{A_i:b_i=b\}$ with coefficients $[C_i(I-P_{u_i})x_{u_i}]_c$. Since synthesis by $A_i$ is a contraction, summing the squared output norm over $(b,c)$ yields at most
\[
  \sum_u x_u^* (I-P_u) G_u (I-P_u) x_u \le L\sum_u \|x_u\|_2^2,
\]
so $\|Z_{\mathrm{lo}}\|_{\op} \le \sqrt{L}$ in the first flattening of~\eqref{eq:flatten-ranks}.
\item For $Z_{\mathrm{hi}}$, view it as a map from $(a',b,v)$ to $(a,u,c)$. On input slices $Y_b(a',v)$, the output slice at $u$ is $\sum_{i:u_i=u} A_i Y_{b_i} (C_i P_u)^\top$. Pairing against $X_u(a,c)$ via $\tr(X_u^* A_i Y_{b_i} P_u^\top C_i^\top)$ and inserting $P_u^\top=(P_u^\top)^2$, Frobenius Cauchy--Schwarz and Cauchy--Schwarz over $i$ bound the modulus by
\[
  \Bigl(\sum_i \|X_{u_i}\overline{C_i P_{u_i}}\|_F^2\Bigr)^{1/2}
  \Bigl(\sum_i \|A_i Y_{b_i} P_{u_i}^\top\|_F^2\Bigr)^{1/2}.
\]
The first square sum equals $\sum_u \tr\bigl(X_u^* X_u \sum_{i:u_i=u}\overline{C_i} P_u^\top C_i^\top\bigr)\le (D/L)\sum_u\|X_u\|_F^2$ by the conjugate of~\eqref{eq:bessel} with $P_u^\top$ (since $\tr P_u^\top\le D/L$). The second is at most $\sum_i \|Y_{b_i} P_{u_i}^\top\|_F^2 \le \sum_b \tr\bigl(Y_b^* Y_b \sum_u P_u^\top\bigr) \le (D/L)\sum_b\|Y_b\|_F^2$ because $\|A_i\|_{\op}\le 1$ and each pair $(b_i,u_i)$ appears at most once. Thus $\|Z_{\mathrm{hi}}\|_{\op} \le D/L$ in the second flattening of~\eqref{eq:flatten-ranks}.
\end{itemize}
Because any matrix of Frobenius norm one and rank $s$ has nuclear norm at most $\sqrt{s}$ (by Cauchy--Schwarz on its singular values), its Frobenius inner product with a matrix of operator norm $a$ has modulus at most $\sqrt{s}\,a$ (applying entrywise conjugation to $\phi$ preserves ranks and Frobenius norm). Using~\eqref{eq:flatten-ranks} gives $|\sum\phi Z| \le \sqrt{D}\sqrt{L} + D^{3/4}(D/L) = 2D^{11/12}$, proving~\eqref{eq:contraction-est}.

\emph{Comparison input and truncation.}
Let $J_j$ ($j\in\{A,B,B',C\}$) be the four terminal Kraus matrices of record $z$ (after the input copy isometry and unanimous output coisometry at grouped $B'$). On the comparison input that replaces all six outer states by independent maximally mixed registers at every endpoint (including both copies at $B,B'$) while keeping the four internal Bell states unchanged, the record probability is
\[
  u_z = \frac{\|H\|_2^2}{D^6}\prod_{j\in\{A,B,B',C\}}\frac{\|J_j\|_F^2}{N}, \qquad \sum_z u_z \le 1.
\]
Omitting records with $u_z=0$, put $G_j=\sqrt{N}\,J_j/\|J_j\|_F$ ($\|G_j\|_F^2=N$). On the actual input, expanding the six outer states (amplitude $D^{-3}$) shows that the unnormalized compressed output vector $\psi_z\in(\CC^K)^{\otimes 4}$ (indexed by separate terminal outputs $(i_A,i_B,i_{B'},i_C)$) has entries equal to $\sqrt{u_z}$ times the contraction of $\phi$ with $G_A,G_B,G_{B'},G_C$ sharing the same input $(b,u)$ at $B,B'$; hence $\sum_z\|\psi_z\|^2\le p$.

For $t>0$, project each terminal output away from the left singular subspace of $G_j$ with singular values $>t$, obtaining a product retaining projector $P$. Each discarded dimension is at most $N/t^2$, so $\|(I-P)|G_T(K)\rangle\|^2 \le 4N/(Kt^2)$ by uniform one-site marginals. On the retained part, each projected matrix divided by $t$ is a contraction, so~\eqref{eq:contraction-est} yields
\[
  |\langle G_T(K)|\psi_z\rangle| \le \frac{2\sqrt{N/K}}{t}\|\psi_z\| + 2\sqrt{u_z}\,t^4 D^{11/12}/\sqrt{K}.
\]
Taking the Euclidean norm over $z$ gives $\sqrt{pF}\le 2\sqrt{N/K}(\sqrt{p}/t + t^4 D^{-1/12})$. If $p=0$ then~\eqref{eq:basic-h8} is vacuous; for $p>0$, setting $t=(\sqrt{p}\,D^{1/12})^{1/5}$, squaring, and dividing by $p^{4/5}$ gives $p^{1/5}F \le 16(N/K)D^{-1/30}$. Applying this estimate to $j$ independent repetitions of the instrument (raising $p,F,N,K,D$ to their $j$-th powers) and taking $j$-th roots as $j\to\infty$ removes the factor~$16$, proving~\eqref{eq:basic-h8}.
\end{proof}

\subsection{Weighted crossing estimate and four comparison inputs}\label{subsec:sharp-crossing}

We now sharpen~\eqref{eq:basic-h8} to all $w\in[3/2,3]$ and improve the fidelity exponent from $5$ to $11/3$. For general weight sequences $\log D_e(n)=nw_e+o(n)$, take $D_0=2^{2n+o(n)}$ to be the maximum upward binary rounding of the six outer link dimensions (any protocol on the original inventory runs on the enlarged one via Lemma~\ref{lem:dim-red}), and round each internal link dimension up separately to a binary power $\widehat{D}_e$. Put $s_0=\widehat{D}_{ps}\widehat{D}_{qr}=2^{2n+o(n)}$ and $\chi=\widehat{D}_{rs}\widehat{D}_{pq}=2^{(1+w)n+o(n)}$ for the resulting crossing-dimension products across $\{p,q\}$ and $\{r,q\}$, with $N=D_0^2$.

\begin{lemma}[Weighted crossing contraction]\label{lem:weighted-crossing}
Let $\phi(a,a',b,u,v,c)$ be a normalized array with flattening ranks $\rank_{(u,v)\mid\mathrm{rest}}\phi\le s_0$ and $\rank_{(a,u,c)\mid(a',b,v)}\phi\le\chi$. Let $A_i(a,a'),C_i(c,v)$ ($1\le i\le K$) be reshaped rows of two contractions, and let $M_{i,b,u}\in\CC$ and $l_{b,u}>0$ satisfy
\[
  \sum_{b,u} |M_{i,b,u}| l_{b,u} \le h, \qquad
  \sum_{b,u} |M_{i,b,u}| / l_{b,u} \le h, \qquad
  \sum_{i=1}^K |M_{i,b,u}| / l_{b,u} \le 1.
\]
Then for $Z(a,a',b,u,v,c)=\sum_{i=1}^K A_i(a,a') M_{i,b,u} C_i(c,v)$ and every $L>0$,
\begin{equation}\label{eq:weighted-contraction}
  \Bigl|\sum \phi Z\Bigr| \le \sqrt{s_0 h L} + \sqrt{\chi}\,h D_0 / L.
\end{equation}
\end{lemma}

\begin{proof}
Set $m_{i,b,u}=|M_{i,b,u}|$, $G_u=\sum_{i,b} (m_{i,b,u}/l_{b,u}) C_i^* C_i$, and let $P_u$ be the spectral projector of $G_u$ onto eigenvalues strictly greater than $L$. Since $\|C_i\|_F^2\le 1$, $\tr G_u\le \sum_b \sum_i m_{i,b,u}/l_{b,u} \le D_0$, and by Lemma~\ref{lem:bessel},
\[
  \sum_u G_u = \sum_i \Bigl(\sum_{b,u}\frac{m_{i,b,u}}{l_{b,u}}\Bigr) C_i^* C_i \le h\sum_i C_i^* C_i \le h D_0 I_{D_0},
\]
so $\tr P_u \le D_0/L$ and $\sum_u P_u \le (h D_0/L) I_{D_0}$. Split $C_i = C_i(I-P_u) + C_i P_u$ inside the $(i,b,u)$ sum.

For $Z_{\mathrm{lo}}$, apply the first flattening $(u,v)\mapsto(a,a',b,c)$ to slices $x_u(v)$. At fixed $(b,c)$, synthesis by $A_i$ is a contraction, and weighted Cauchy--Schwarz over $u$ bounds the squared norm of the output by
\begin{align*}
  \sum_{i,b} \Bigl\|\sum_u M_{i,b,u} C_i(I-P_u) x_u\Bigr\|_2^2
  &\le \sum_{i,b} \Bigl(\sum_u m_{i,b,u} l_{b,u}\Bigr)\Bigl(\sum_u \frac{m_{i,b,u}}{l_{b,u}}\|C_i(I-P_u) x_u\|_2^2\Bigr) \\
  &\le h \sum_u x_u^*(I-P_u) G_u (I-P_u) x_u \le h L \sum_u \|x_u\|_2^2,
\end{align*}
so $\|Z_{\mathrm{lo}}\|_{\op} \le \sqrt{hL}$.

For $Z_{\mathrm{hi}}$, apply the second flattening $(a',b,v)\mapsto(a,u,c)$ to slices $Y_b(a',v)$ and test against $X_u(a,c)$. Repeating the idempotent $P_u^\top$ inside $\tr(X_u^* A_i Y_b P_u^\top C_i^\top)$ and applying Frobenius and weighted Cauchy--Schwarz bounds the pairing modulus by the product of square roots of
\[
  \sum_{i,b,u} m_{i,b,u} l_{b,u} \|X_u \overline{C_i P_u}\|_F^2
  \qquad\text{and}\qquad
  \sum_{i,b,u} \frac{m_{i,b,u}}{l_{b,u}} \|A_i Y_b P_u^\top\|_F^2.
\]
For fixed $i$ and $u$, $\sum_b m_{i,b,u} l_{b,u} \le \sum_{b,u'} m_{i,b,u'} l_{b,u'} \le h$. Summing over $b$ first in the first factor and applying the conjugate of~\eqref{eq:bessel} with $P_u^\top$ (since $\tr P_u^\top\le D_0/L$) yields
\[
  \sum_{i,b,u} m_{i,b,u} l_{b,u} \|X_u \overline{C_i P_u}\|_F^2
  \le h \sum_u \tr\Bigl(X_u^* X_u \sum_i \overline{C_i} P_u^\top C_i^\top\Bigr)
  \le \frac{h D_0}{L} \|X\|_F^2.
\]
In the second factor, $\|A_i\|_{\op}\le 1$ and $\sum_i m_{i,b,u}/l_{b,u}\le 1$, so summing over $i$ first and then using $\sum_u P_u^\top \le (h D_0/L) I_{D_0}$ gives
\[
  \sum_{i,b,u} \frac{m_{i,b,u}}{l_{b,u}} \|A_i Y_b P_u^\top\|_F^2
  \le \sum_{b,u} \|Y_b P_u^\top\|_F^2
  = \sum_b \tr\Bigl(Y_b^* Y_b \sum_u P_u^\top\Bigr)
  \le \frac{h D_0}{L} \|Y\|_F^2.
\]
Multiplying their square roots proves $\|Z_{\mathrm{hi}}\|_{\op} \le hD_0/L$. Pairing both pieces against $\phi$ with nuclear-norm bounds $\sqrt{s_0}$ and $\sqrt{\chi}$ yields~\eqref{eq:weighted-contraction}.
\end{proof}

\begin{proposition}[Sharpened SEP converse on the crossed family]\label{prop:sharp-crossing}
On the crossed family with $m_B\ge 2$ and $w\in[3/2,3]$, every $\SEP$ success map satisfies
\begin{equation}\label{eq:sharp-h8}
  p\Bigl(\frac{KF}{N}\Bigr)^{11/3} \le \eta^2, \qquad
  \eta = \frac{s_0^{1/3}\chi^{1/6} D_0^{1/3}}{\sqrt{N}} = 2^{-n(3-w)/6 + o(n)}.
\end{equation}
Consequently,
\[
  E_p + \tfrac{11}{3} E_F \ge \tfrac{11}{3}(R-4) + \frac{3-w}{3},
\]
and in particular for $m_B=2, w=2$ ($H_8$), $C_{\GHZ}^{\SEP}(H_8)\le 43/11$ (ratio $\tau/C_{\GHZ}^{\SEP}\ge 44/43$).
\end{proposition}

\begin{proof}
Keep the record normalization $u_z, G_j, \phi_z$ and grouped-$B'$ input copy isometry and unanimous output coisometry of Proposition~\ref{prop:basic-crossing} (so $\sum_z\|\psi_z\|^2\le p$). Introduce a second comparison input in which the internal Bell links are kept, $A$ and $C$'s outer ends remain independent maximally mixed, and \emph{only the two terminal copies} of $x=(b,u)$ at $B$ and $B'$ are classically equal, uniform on $[N]$, and independent of everything else. Setting $d_x=\|G_B|x\rangle\|_2\,\|G_{B'}|x\rangle\|_2$, the record probability on this second comparison input is $u_z q_z$, where
\[
  q_z = N^{-1}\sum_{x=1}^N d_x^2, \qquad \sum_z u_z q_z \le 1.
\]
Define combined reference weights $v_z=u_z(1+q_z)$ (so $\sum_z v_z\le 2$) and rescaled diagonal-output entries $M_{i,x}=G_B(i,x)G_{B'}(i,x)/\sqrt{1+q_z}$. Let $\Pi_{\mathrm{eq}}$ be the orthogonal projector on $(\CC^K)^{\otimes 4}$ onto the equal-output subspace $\operatorname{span}\{|i_A,i,i,i_C\rangle : i_A,i,i_C\in[K]\}$ (where $i_B=i_{B'}=i$). The full unnormalized output $\psi_z$ still satisfies $\sum_z\|\psi_z\|^2\le p$, while its equal-output projection $\Pi_{\mathrm{eq}}\psi_z$ has entries $(\Pi_{\mathrm{eq}}\psi_z)(i_A,i,i,i_C)$ equal to $\sqrt{v_z}$ times the contraction of $\phi_z$ with $G_A(i_A;\cdot)$, $M_{i,\cdot}$, and $G_C(i_C;\cdot)$. Putting $c_x=\sum_{i=1}^K |M_{i,x}|$, Cauchy--Schwarz gives $c_x\le d_x/\sqrt{1+q_z}$, so $\sum_x c_x^2 \le N q_z/(1+q_z) \le N$, and also $\sum_x c_x \le \|G_B\|_F\|G_{B'}\|_F/\sqrt{1+q_z} \le N$. Set $l_x=\max(1,c_x)$. Then $\sum_i |M_{i,x}|/l_x = c_x/\max(1,c_x)\le 1$, and summing over all rows $i$ gives
\[
  \sum_{i=1}^K \sum_x |M_{i,x}| l_x = \sum_x c_x \max(1,c_x) \le \sum_x (c_x + c_x^2) \le 2N.
\]

For $t>0$, let $Q_B$ be the computational-basis coordinate projector at $B$ discarding all row labels $i$ with $\sum_x |M_{i,x}|l_x > t^2$ (losing at most $2N/t^2$ rows), let $Q_A, Q_C$ discard the left singular subspaces of $G_A$ and $G_C$ with singular values $>t$ (losing at most $N/t^2$ dimensions at each), and put $P = Q_A\otimes Q_B\otimes I_{B'}\otimes Q_C$. The total discarded dimension is at most $4N/t^2$, so the truncation error on the full vector $\psi_z$ satisfies $|\langle (I-P)G_T(K)|\psi_z\rangle|\le 2\sqrt{N/K}\,\|\psi_z\|/t$. Because $\Pi_{\mathrm{eq}}|G_T(K)\rangle=|G_T(K)\rangle$ and $P$ commutes with $\Pi_{\mathrm{eq}}$ (as $Q_B$ is diagonal in the computational basis), the retained target overlap satisfies $\langle G_T(K)|P|\psi_z\rangle = \langle G_T(K)|P\Pi_{\mathrm{eq}}|\psi_z\rangle$, which equals $\sqrt{v_z/K}$ times the contraction of $\phi_z$ with the retained $Q_A G_A$, retained $M$ (rows retained by $Q_B$), and retained $Q_C G_C$. The retained $M$ satisfies all hypotheses of Lemma~\ref{lem:weighted-crossing} with $h=t^2$ (since $l_x\ge 1$ implies $\sum_x |M_{i,x}|/l_x \le \sum_x |M_{i,x}|l_x \le t^2$).

For the high-spectrum piece $Z_{\mathrm{hi}}$, dividing the retained $A$ and $C$ matrices by $t$ and applying the second term of~\eqref{eq:weighted-contraction} gives contribution at most $\sqrt{v_z/K}\,t^4 \sqrt{\chi}\,D_0/L$.

For the low-spectrum piece $Z_{\mathrm{lo}}$, we save a factor of $t$ using two further comparison inputs. Let $Q_A$ be Alice's retaining projector and define $\xi_z=(Q_A G_A\otimes I)\phi_z$. Because both of Alice's ports $(a,a')$ lie outside $(u,v)$, $\xi_z$ still has flattening rank at most $s_0$ across $(u,v)$. Now take both comparison inputs above (mixed $B,B'$ and classically tied $B,B'$) and in each restore the two true Bell pairs at $A$, leaving all other ports unchanged. Suppressing factors common to both weights, restoring Alice's two Bell pairs changes the record probability from $N^{-1}(\|J_A\|_F^2/N)$ (two independent mixed helper ports) to $\|(J_A\otimes I)\phi_z\|^2/N$ (squared joint Bell amplitude), multiplying the probability by $\|(G_A\otimes I)\phi_z\|^2$. Summing over $z$ by completeness for both restored inputs and applying the projection $Q_A$ gives
\[
  \sum_z v_z \|\xi_z\|_2^2 \le \sum_z v_z \|(G_A\otimes I)\phi_z\|_2^2 \le 2.
\]
If $\xi_z=0$, the low-spectrum contribution is zero; otherwise, running the first-flattening proof of Lemma~\ref{lem:weighted-crossing} on $\xi_z/\|\xi_z\|_2$---where the reshaped rows $A_i$ are replaced by the orthonormal standard basis vectors $e_i$ (so no factor of $t$ is spent at $A$, and only the retained $C$ matrix is divided by $t$)---bounds the low-spectrum overlap contribution by $\sqrt{v_z/K}\,\|\xi_z\|_2\,t^2\sqrt{s_0 L}$.

Combining both pieces and taking the Euclidean norm over $z$ (using $\sum_z v_z\le 2$ and $\sum_z v_z\|\xi_z\|_2^2\le 2$) gives
\begin{equation}\label{eq:sharp-rec}
  \sqrt{pF} \le \frac{2\sqrt{N/K}}{t}\sqrt{p} + \sqrt{\frac{2}{K}}\Bigl(t^2\sqrt{s_0 L} + t^4\sqrt{\chi}\,D_0/L\Bigr).
\end{equation}
Balancing $L^{3/2}=t^2 D_0\sqrt{\chi/s_0}$ makes the parenthetical expression equal $2t^{8/3} s_0^{1/3}\chi^{1/6} D_0^{1/3} = 2t^{8/3}\eta\sqrt{N}$. For $p>0$ (zero success is vacuous), setting $t^{11/3}=\sqrt{p}/\eta$ (i.e., $t=p^{3/22}\eta^{-3/11}$) gives $\sqrt{pF}\le (2+2\sqrt{2})\sqrt{N/K}\,p^{4/11}\eta^{3/11}$. Thus $p^{3/11} KF/N \le (2+2\sqrt{2})^2 \eta^{6/11}$. Raising to the power $11/3$ and removing the constant by tensor powers and roots proves~\eqref{eq:sharp-h8}. Taking logarithms yields the exponent inequality, and setting $E_p=E_F=0$ at $w=2$ gives $R\le 4-1/11=43/11$.
\end{proof}

\subsection{Matching protocols at \texorpdfstring{$w=3$}{w=3} and \texorpdfstring{$w=3/2$}{w=3/2}}\label{subsec:crossed-protocols}

\begin{proof}[Proof of Theorem~\ref{thm:crossed} (achievability)]
Every $B_*$ hyperedge delivers a computational basis label coherently to all sites of $B_*$ simultaneously: the sender XORs its label into its half of the link, measures that link register, broadcasts the outcome for local XOR correction at every site in $B_*$, and (when moving rather than copying) erases its retained copy in the Fourier basis with a local phase correction at one receiver.

\emph{Protocol at $w=3$ (deterministic rate $4$).}
Using the weight-$3$ edge $pq$, helper $p$ teleports its halves of $Cp$ (weight~$2$) and $ps$ (weight~$1$) to helper $q$. The remaining internal network on the three nodes $\{r,s,q\}$ is a unit binary Bell triangle with two outward $2$-bit bundles per node (to $A,C$ from $r$, to $A,B_*$ from $s$, and to $C,B_*$ from $q$). We apply Nilsson's Bell-basis mechanism~\cite[Sections~2 and~8]{Nilsson2026}. Label the three internal Bell bits cyclically as $x_0,x_1,x_2\in\{0,1\}$ so node $i\in\{0,1,2\}$ holds $(x_{i-1},x_i)$. Each node applies the local unitary converting $(x_{i-1},x_i)$ to two-bit Bell coordinates $(a_i,b_i)\in\{0,1\}^2$ with matrix element
\[
  2^{-1/2}(-1)^{a_i x_{i-1}}\,\one_{b_i = x_{i-1}\oplus x_i}.
\]
The resulting amplitude on label triple $((a_0,b_0),(a_1,b_1),(a_2,b_2))$ is proportional to
\[
  \sum_{x\in\FF_2^3}(-1)^{\sum_i a_i x_{i-1}}\prod_{i=0}^2 \one_{b_i=x_{i-1}\oplus x_i}.
\] For fixed $(b_0,b_1,b_2)$, solutions $x$ exist if and only if $b_0\oplus b_1\oplus b_2=0$, in which case there are two complementary solutions $x$ and $x\oplus(1,1,1)$; their signs cancel unless $a_0\oplus a_1\oplus a_2=0$ as well. Thus exactly $16$ label triples survive with equal amplitude magnitude $1/4$, satisfying $(a_2,b_2)=(a_0,b_0)\oplus(a_1,b_1)$. Each node sends its two-bit label coherently to its two incident terminal roles via the copying isometry above (erasing itself by Fourier measurement). Every terminal ($A$, $C$, and each site in $B_*$) receives two-bit labels from two different nodes, reversibly reconstructs the full four-bit word $(a_0,b_0,a_1,b_1)$, and one terminal removes the sign $(-1)^{\sum_i a_i x_{i-1}}$ computed using the unique solution $x$ with $x_2=0$. This deterministically yields $4$ GHZ bits.

\emph{Protocol at $w=3/2$ (cut cost $1/2$ at rate $4$, deterministic rate $15/4$).}
Use weight $1/2$ on each of the six half-weight terminal Steiner trees listed in Table~\ref{tab:six-trees} (treating $B_*$ as a single logical recipient role $B$). Summing edge multiplicities across these six half-weight trees uses $3/2$ on each of the six outer links, $1$ on each of $ps,qr,rs$, and $1$ on $pq$. Copying one coherent label along each tree and Fourier-erasing the intermediate helpers deterministically produces $3$ GHZ bits per copy.

\begin{table}[!htbp]
\centering
\caption{Six half-weight terminal Steiner trees used in the $w=3/2$ protocol on the crossed family.}
\label{tab:six-trees}
\smallskip
\small
\begin{tabular}{@{}ll@{\qquad\qquad}ll@{}}
\toprule
Internal edges & Outward edges & Internal edges & Outward edges \\
\midrule
$rs$ & $Ar,\, B_*s,\, Cr$ & $rq,\, qp$ & $Ar,\, B_*q,\, Cp$ \\
$rs$ & $As,\, B_*s,\, Cr$ & $sp$ & $As,\, B_*s,\, Cp$ \\
$rq$ & $Ar,\, B_*q,\, Cr$ & $sp,\, pq$ & $As,\, B_*q,\, Cp$ \\
\bottomrule
\end{tabular}
\end{table}

The unused inventory consists of $1/2$ on every outer link and $1/2$ on $pq$. Swapping along $ArC$ (giving $AC$), $AsB_*$ (giving $AB_*$), and $Cp,pq,qB_*$ (giving $CB_*$, where the shared computational label on $B_*$ acts as a single logical register during swapping and the final Pauli correction is applied at $A$ or $C$) leaves a weight-$1/2$ logical Bell triangle on $\{A,B_*,C\}$ per copy.
\begin{itemize}
\item To reach asymptotic rate $4$ with exact output, pool all residual half-weight triangles across copies before applying the cut-rate protocol of Theorem~\ref{thm:all-recipient}(b) at rate $1$ (cost $1/2$ per copy on a weight-$1/2$ triangle): one designated site in $B_*$ computes the local quadratic score for role $B_*$, reserved teleportation links delete the remaining copies in $B_*$ by Hadamard measurement, and every site in $B_*$ observes the identical surviving data and executes the same reversible decoding and uncomputation. Combining with the $3$ tree bits per copy yields asymptotic exact rate $4$ at probability exponent $1/2$.
\item For deterministic distillation, decompose the weight-$1/2$ logical Bell triangle into its three $2$-link trees of weight $1/4$ each, yielding $3/4$ deterministic GHZ bits per copy (when $B_*$ is the middle role of a $2$-link tree, one site in $B_*$ measures the XOR of its two incident labels and broadcasts it so every site in $B_*$ erases the redundant bit locally). Combining with the $3$ tree bits yields deterministic rate $15/4$.
\end{itemize}

\emph{Time-sharing for $w\in[3/2,3]$.}
Time-sharing the $w=3$ protocol with fraction $\alpha=(w-3/2)/(3/2)$ and the $w=3/2$ protocol with fraction $1-\alpha=(3-w)/(3/2)$ (using fixed rational blocks and approximating irrational $w$ from below as in Section~\ref{subsec:announcements}) consumes weight $3\alpha+\frac{3}{2}(1-\alpha)=w$ on $pq$, achieving exact rate $4$ at probability cost $\frac{1}{2}(1-\alpha)=(3-w)/3$ (matching Proposition~\ref{prop:sharp-crossing}) and deterministic rate $4\alpha+\frac{15}{4}(1-\alpha)=4-(3-w)/6$. At $w=2$ ($\alpha=1/3$), this gives $D_T(4)=1/3$ and $C_{\GHZ}^{\LOCC}(H_8)\ge 23/6$, completing the proof of Theorem~\ref{thm:crossed}.
\end{proof}

\section{Private states, conference keys, and catalysis}\label{sec:cka-catalysts}

In this section we prove Theorem~\ref{thm:cka-catalysts}. The trusted-helper pure-input conference key equivalence and local shield-erasure method are due to Nilsson~\cite[Theorem~6]{Nilsson2026}, who obtains the finite-error lower bound $1-\sqrt{2\epsilon-\epsilon^2}-2\sqrt{2^h J/K}$. We rederive Nilsson's pure-input capacity equivalence with real signs and weaker finite-error constants, separately prove the $\SEP$ privacy-test conversion, and establish catalytic invariance across both exponent and vanishing-error regimes.

\subsection{Privacy-test conversion for SEP}\label{subsec:privacy-sep}

\begin{proof}[Proof of Theorem~\ref{thm:cka-catalysts}(a)]
A private state on $K$-dimensional terminal key registers and arbitrary local terminal shield registers takes the form
\[
  \gamma = K^{-1}\sum_{i,j=1}^K |i,\dots,i\rangle\langle j,\dots,j| \otimes U_i \sigma U_j^*,
\]
where $\sigma$ is a joint shield density matrix and $U_1,\dots,U_K$ are arbitrary (possibly nonlocal) unitary twisting operators on the joint shield space. Its \emph{privacy-test projector} $\Pi = VV^*$ is the projection onto the image of the isometry $V\colon |v\rangle \mapsto K^{-1/2}\sum_{i=1}^K |i,\dots,i\rangle \otimes U_i|v\rangle$. For any normalized state $\rho$ on key and shield registers, $\Pi\sqrt{\gamma}=\sqrt{\gamma}$, and by singular value decomposition the trace norm satisfies
\[
  \|\sqrt{\rho}\sqrt{\gamma}\|_1
  = \max_{W\text{ unitary}} \bigl|\tr(W\sqrt{\rho}\,\Pi\sqrt{\gamma})\bigr|
  \le \|\sqrt{\rho}\,\Pi\|_F \|\sqrt{\gamma}\|_F
  = \sqrt{\tr(\Pi\rho)}
\]
(since diagonal entries of a unitary have modulus at most~$1$ and aligning singular bases attains the sum of singular values). Thus the conditional privacy-test probability $\tr(\Pi\rho)$ upper bounds squared fidelity to every private state with twisting $(U_i)$.

Given a pure-input $\SEP$ success map producing a (possibly mixed) key-and-shield output state of probability $p$, refine it into pure product Kraus records by reading out helper registers and all discarded local environments in product bases. For a single unnormalized pure output record, write its unanimous-key component as $\sum_{i=1}^K |i,\dots,i\rangle \otimes |v_i\rangle$, where each $|v_i\rangle$ is an unnormalized vector on the joint shield space. Its unnormalized contribution to $p\tr(\Pi\rho)$ equals
\begin{equation}\label{eq:privacy-erasure-bound}
  \frac{1}{K}\Bigl\|\sum_{i=1}^K U_i^* |v_i\rangle\Bigr\|_2^2
  \le \frac{1}{K}\Bigl(\sum_{i=1}^K \|v_i\|_2\Bigr)^2.
\end{equation}
We realize the right-hand side of~\eqref{eq:privacy-erasure-bound} as an exact GHZ overlap contribution via local label-controlled Fourier shield erasure, without implementing the nonlocal unitaries $U_i$. Proceed sequentially through the terminals $t\in T$. At terminal $t$ (with shield dimension $d$), for each key label $i\in\{1,\dots,K\}$ diagonalize the current reduced density matrix of $|v_i\rangle$ on terminal $t$'s shield (completing arbitrarily on zero eigenspaces) and let $\{|f_{i,0}\rangle,\dots,|f_{i,d-1}\rangle\}$ be the discrete Fourier basis of that eigenbasis. Apply the complete local measurement with non-Hermitian Kraus operators
\[
  M_j = \sum_{i=1}^K |i\rangle\langle i| \otimes |0\rangle\langle f_{i,j}|, \qquad 0\le j<d.
\]
For each $i$, orthonormality of $\{|f_{i,j}\rangle\}_{j=0}^{d-1}$ yields $\sum_{j=0}^{d-1} M_j^* M_j = I$, so the operation is trace-preserving and preserves the total probability~$p$. Because every Fourier vector has equal squared overlap $1/d$ with each vector of the chosen eigenbasis of the local reduced state of $|v_i\rangle$, each outcome $j$ divides $\|v_i\|_2^2$ by exactly~$d$ and resets terminal $t$'s shield to $|0\rangle$. Broadcast $j$ to all remaining terminals and repeat sequentially using the updated conditional shield vectors. After all terminals erase their shields, every unanimous component $|i,\dots,i\rangle$ carries a scalar amplitude of modulus $\|v_i\|_2 / \sqrt{D_{\mathrm{sh}}}$ (where $D_{\mathrm{sh}}$ is the product of all shield dimensions). One terminal applies a diagonal phase gate aligning all $K$ phases to be positive. Off-diagonal key words never become unanimous, and summing over all $D_{\mathrm{sh}}$ erasure outcomes yields GHZ overlap contribution precisely $K^{-1}(\sum_i \|v_i\|_2)^2$.

Conditioning this local postprocessing on each refined product record produces a valid trace-nonincreasing $\SEP$ protocol (the completed local effects sum back to the original product effect) with the same success probability~$p$ and conditional squared GHZ fidelity $F\ge\tr(\Pi\rho)$. Applying Theorems~\ref{thm:all-recipient}--\ref{thm:crossed} to the resulting GHZ protocol yields the $\SEP$ inequalities of Theorems~\ref{thm:all-recipient}--\ref{thm:crossed} with $F$ replaced by $\tr(\Pi\rho)$ and unchanged constants.
\end{proof}

\subsection{Conference key equivalence on pure inputs with trusted helpers}\label{subsec:cka-equiv}

\begin{proof}[Proof of Theorem~\ref{thm:cka-catalysts}(b)]
Consider a finite-round public-transcript $\LOCC$ protocol acting on a known finite-dimensional pure input shared across recipients $T$ and $h$ separated trusted helpers, outputting a $K$-ary classical key at every terminal within total variation distance $\epsilon$ of a unanimous uniform key independent of the public transcript $d$. Keep all private local operations coherent (including purifications of local randomness and records of private outcomes): at each public step use the isometry $\sum_{d,j} |d\rangle_{\mathrm{pub}}|j\rangle_{\mathrm{priv}}\otimes L_{d,j}$, then measure and broadcast $d$ only, retaining $|j\rangle_{\mathrm{priv}}$ privately for any later private controls. Condition on the complete transcript $d$ of positive probability.

Conditioned on a full public transcript $d$ (of probability $p_d>0$), the global state $|\Psi_d\rangle$ across terminal key registers, terminal private workspaces, and helper workspaces is pure. Write $p_{d,i}$ for the joint probability of transcript $d$ and unanimous key $(i,\dots,i)$, so the unanimous component of $|\Psi_d\rangle$ on key $i$ has norm $\sqrt{p_{d,i}/p_d}$ (and $\sqrt{p_{d,i}}$ in the unnormalized vector $|\widetilde{\Psi}_d\rangle = \sqrt{p_d}|\Psi_d\rangle$). Define ideal unnormalized vectors $|\widetilde{\Phi}_d\rangle$ supported solely on unanimous keys, aligned with the same normalized residual workspace directions (choosing arbitrary unit directions when $p_{d,i}=0$) but with amplitudes $\sqrt{p_d/K}$. Viewed as unit vectors in the direct sum over all transcripts $d$, their inner product satisfies
\[
  \sum_d \langle \widetilde{\Psi}_d | \widetilde{\Phi}_d \rangle
  = \sum_{d,i} \sqrt{p_{d,i}\cdot\frac{p_d}{K}}
  \ge \sum_{d,i} \min\Bigl(p_{d,i},\,\frac{p_d}{K}\Bigr) = 1 - \mathrm{TV} \ge 1 - \epsilon,
\]
where $\mathrm{TV}\le\epsilon$ is the total variation distance between the joint key--transcript law and the ideal unanimous uniform key with the same transcript marginal. Consequently $\|\widetilde{\Psi}-\widetilde{\Phi}\|_2 \le \sqrt{2\epsilon}$, so for any subsequent quantum protocol and positive contraction test $0\le E\le I$, the acceptance probability changes by at most $|\langle\widetilde{\Psi}|E|\widetilde{\Psi}\rangle - \langle\widetilde{\Phi}|E|\widetilde{\Phi}\rangle| \le 2\sqrt{2\epsilon}$ by Cauchy--Schwarz. (For standard Borel public message alphabets, replace the discrete transcript sum by the direct integral with respect to the transcript law $\mu$ as base measure, using regular conditional probabilities $q_i(d)$ of unanimous words and normalized conditional vectors; the overlap is at least $\int\sum_i\min(q_i(d),1/K)\,d\mu(d)=1-\mathrm{TV}\ge 1-\epsilon$. Local instruments on finite-dimensional spaces admit measurable densities relative to the scalar trace measures of their effects, giving measurable Kraus lists via positive Choi square roots; measurable eigenbases for Fourier erasure below are fixed by ordering eigenvalues and orthonormalizing the projected standard coordinate vectors in order, and the finite filter decompositions below can always perturb the first two fractional coordinates.) We design the conversion on the normalized ideal vectors $|\Phi_d\rangle = |\widetilde{\Phi}_d\rangle/\sqrt{p_d}$.

Conditioned on public transcript $d$, first erase all terminal private workspaces sequentially using the label-controlled Fourier measurement of Section~\ref{subsec:privacy-sep} (which depends only on the known normalized pure state $|\Phi_d\rangle$ and preserves every norm $\|v_i\|_2 = \sqrt{1/K}$ up to the uniform outcome factor). Next, each of the $h$ trusted helpers (of workspace dimension $d_v$) applies the complete rank-one POVM consisting of all real sign bras $2^{-d_v/2} z^\top$ ($z\in\{-1,1\}^{d_v}$); completeness follows from $\sum_{z\in\{-1,1\}^{d_v}} z z^\top = 2^{d_v} I_{d_v}$. Relative to the uniform counting probability measure over all helper sign tuples, each initially normalized key-$i$ residual vector $|w_i\rangle$ ($\|w_i\|_2=1$) contracts to a random scalar $Z_i$ satisfying $\EE[|Z_i|^2]=1$ and $\EE[|Z_i|^4]\le 3^h$. Indeed, for a single helper contracting a vector with slices $v_j$ against independent Rademacher signs $z_j$, we have $\|\sum_j z_j v_j\|_2^2 = \sum_j \|v_j\|_2^2 + 2\sum_{j<k} z_j z_k \operatorname{Re}\langle v_j, v_k\rangle$. Because the distinct products $z_j z_k$ ($j<k$) are mean-zero and pairwise orthogonal with $(z_j z_k)^2=1$, taking expectations gives $\EE\|\sum_j z_j v_j\|_2^2 = \sum_j \|v_j\|_2^2$ and
\[
  \EE\Bigl\|\sum_j z_j v_j\Bigr\|_2^4
  = \Bigl(\sum_j \|v_j\|_2^2\Bigr)^2
    + 4\sum_{j<k}\bigl(\operatorname{Re}\langle v_j, v_k\rangle\bigr)^2
  \le 3\Bigl(\sum_j \|v_j\|_2^2\Bigr)^2
\]
by Cauchy--Schwarz (since $4\sum_{j<k}\|v_j\|_2^2\|v_k\|_2^2 \le 2(\sum_j \|v_j\|_2^2)^2$); iterating conditionally across the $h$ helpers yields $\EE[|Z_i|^4]\le 3^h$ with no independence assumption across keys $i$.

After broadcasting all helper sign outcomes, one terminal applies a local diagonal phase gate so every unanimous amplitude is nonnegative. Let $u_i=|Z_i|^2/K$ be the resulting raw label weights (with $\EE\sum_{i=1}^K u_i = 1$). Fix $1\le J\le K$ and a threshold $\theta\in(0,1]$. One terminal applies a two-outcome diagonal filter with Kraus operator $D=\diag(d_i)$, where $d_i=\sqrt{\min(u_i,\theta/J)/u_i}$ for $u_i>0$ and $d_i=0$ for $u_i=0$, paired with $(I-D^*D)^{1/2}$ for the complementary discard outcome (and using a trace-preserving fallback output on all off-support or discarded words), clipping each weight to $\widetilde{u}_i=\min(u_i,\theta/J)$. Since $u_i-\widetilde{u}_i \le (J/\theta) u_i^2$, the expected discarded mass is at most
\[
  \frac{J}{\theta}\EE\sum_{i=1}^K u_i^2 = \frac{J}{\theta K^2}\sum_{i=1}^K \EE[|Z_i|^4] \le \frac{3^h J}{K\theta}.
\]
Next discard any clipped outcome whose total surviving mass $M_{\mathrm{clip}}=\sum_{i=1}^K \widetilde{u}_i$ is strictly below $\theta$, losing at most another $\theta$ of expected mass. On every surviving outcome, the renormalized distribution $p_i=\widetilde{u}_i/M_{\mathrm{clip}}$ satisfies $0\le p_i\le 1/J$ for all $i$. Every such probability vector is a convex combination $p=\sum_\ell c_\ell p^{(\ell)}$ of uniform distributions on $J$-element subsets of $\{1,\dots,K\}$: if $p$ is not already uniform on a $J$-subset, it cannot have exactly one entry in $(0,1/J)$ (since $\sum_i p_i=1$ is an integer multiple of $1/J$), so perturbing two entries in $(0,1/J)$ (say, the first two fractional coordinates) oppositely until one hits $0$ or $1/J$ in both directions expresses $p$ as a convex combination of vectors with strictly fewer intermediate entries, and induction terminates. One terminal applies the complete diagonal measurement with Kraus operators $\diag\bigl(\sqrt{c_\ell p_i^{(\ell)}/p_i}\bigr)$ on the support of $p$ (completed with a trace-preserving fallback elsewhere), broadcasts $\ell$, and all terminals identically relabel the $J$-subset to $\{1,\dots,J\}$, producing the exact state $|G_T(J)\rangle$ on every surviving ideal outcome (and an arbitrary fallback output on discarded outcomes).

On the ideal vector, the resulting GHZ fidelity is at least $1 - 3^h J/(K\theta) - \theta$. Choosing $\theta=\sqrt{3^h J/K}$ (when $\le 1$; otherwise the bound is negative and trivial) and subtracting the $2\sqrt{2\epsilon}$ discrepancy between $|\widetilde{\Psi}\rangle$ and $|\widetilde{\Phi}\rangle$ yields squared GHZ fidelity at least
\[
  1 - 2\sqrt{2\epsilon} - 2\sqrt{3^h J/K}.
\]
(If the original protocol conditioned on a public success flag of probability $p$, performing the conversion inside that flag preserves $p$ and gives the same conditional fidelity bound.) At any positive rate, eventually $J=\lfloor K/n\rfloor\ge 1$ (a diverging sublinear bit loss for fixed $h$), showing $C_{\GHZ}^{\LOCC}\ge C_{\CKA}$ (and trivially if $C_{\CKA}=0$).

Conversely, computational measurement of a GHZ state of squared fidelity $F$ produces keys whose joint law with the transcript is within $\sqrt{2(1-F)}$ in total variation of an independent uniform unanimous key with the same transcript marginal: on each refined branch $z$ of squared overlap $f_z$ with $|G_T(K)\rangle$, the phase-aligned unit vector $|\psi_z\rangle$ obeys $\||\psi_z\rangle-|G_T(K)\rangle\|_2=\sqrt{2(1-\sqrt{f_z})}\le\sqrt{2(1-f_z)}$, so the measured key distribution has total variation distance at most $\sqrt{2(1-f_z)}$ from the uniform unanimous key (by Cauchy--Schwarz on $|\psi_{z,x}|^2-|g_x|^2=(|\psi_{z,x}|-|g_x|)(|\psi_{z,x}|+|g_x|)$). Averaging over transcripts and applying Jensen's inequality gives total variation distance at most $\sqrt{2(1-F)}\to 0$ (and forgetting private records only decreases variation distance). Thus $C_{\CKA}=C_{\GHZ}^{\LOCC}$.
\end{proof}

\subsection{Catalytic partition bounds, embezzlement, and block error correction}\label{subsec:catalysts-amort}

We now prove Theorem~\ref{thm:cka-catalysts}(c). First, consider one-shot partition bounds with an arbitrary auxiliary input state of product local dimension $L=\prod_{v\in V} L_v$ (allowing consumption of the entire auxiliary state).

\begin{lemma}[One-shot catalytic partition bounds]\label{lem:cat-part}
For any terminal partition $\pi$ into $t\ge 2$ blocks and any $\SEP$ protocol assisted by an arbitrary (possibly entangled, mixed, and consumed) auxiliary state of total dimension $L=\prod_{v\in V} L_v$,
\begin{equation}\label{eq:cat-part}
  p(MF)^{t-1} \le L\,2^{c_{\log D}(\pi)}, \qquad MF \le L\,2^{\lambda_{T,\log D}}.
\end{equation}
\end{lemma}

\begin{proof}
For a pure auxiliary vector $|\tau\rangle$, expand $|\tau\rangle = \sum_\alpha \tau_\alpha |\alpha\rangle$ in a product basis across all sites ($\sum_\alpha |\tau_\alpha|^2=1$). In the proof of~\eqref{eq:row-holder}, hold $\alpha$ fixed, apply the crossing-edge bound to each slice, and apply Cauchy--Schwarz over $\alpha$; the sum of products of squared sliced row norms over all product tuples $\alpha$ factors as the product of full squared row norms, leaving the row estimate unchanged while the trace of the compressed input identity increases by~$L$. Across any bipartition splitting $T$, the auxiliary vector multiplies the Schmidt rank by at most~$L$. For a mixed auxiliary state, decompose it as a probability ensemble and absorb the square-root probabilities into the output vectors in the record sum; averaging $\sum_z \|b_z\|_q^2$ over the ensemble preserves the interpolation step of Theorem~\ref{thm:all-recipient}(a), proving~\eqref{eq:cat-part}.
\end{proof}

For $T=V$, if a finite pure catalyst of dimension $L$ is returned \emph{exactly} on success, positivity of the joint output forces the catalyst to factor as a tensor product with the successful output (a positive operator with zero trace outside a subspace is supported inside it). Repeating the protocol $j$ times sequentially on independent network copies while reusing that single catalyst and requiring all $j$ successes raises $p,F,M,2^{c_{\log D}(\pi)}$ to their $j$-th powers while keeping a single factor $L$ in~\eqref{eq:cat-part}; taking $j$-th roots as $j\to\infty$ recovers Theorem~\ref{thm:all-recipient}(a) with zero loss.

\begin{example}[Failure of approximate-return catalysis]\label{ex:embezzle}
For any terminal set $T$ with $|T|\ge 2$ on a disconnected network with no edges ($\lambda_T=0$), set $M=2^n$ and $\delta=1/(n+1)$, and supply the pure auxiliary state
\[
  |\tau\rangle = \sqrt{1-\delta}\,|0\rangle^{\otimes T} + \sqrt{\delta/M}\sum_{j=1}^M |j\rangle^{\otimes T}
\]
of linear log dimension $O(n)$. One terminal projects onto the nonzero sector; on success (probability $p=\delta$, hence $E_p=0$), all terminals transfer the index $j$ into the output register and reset their catalyst registers to $|0\rangle$, obtaining exact $|G_T(2^n)\rangle$ at rate~$1$ with catalyst return squared overlap $1-\delta\to 1$. Reporting success on the $|0\rangle^{\otimes T}$ sector as well with an orthogonal product output yields $p=1$, rate~$1$, and conditional squared fidelity $F=\delta\to 0$, hence $E_F=0$. Thus linear log dimension with vanishing return error already changes the exponent and heralded exact-output regions. Taking instead the coherent ladder $(J+1)^{-1/2}\sum_{j=0}^J |j\rangle^{\otimes T}\otimes |G_T(M^j)\rangle$ (with superlinear local log dimension $\ge J\log M$ as $J\to\infty$), testing $j\ne 0$ at one site, splitting off one $|G_T(M)\rangle$ factor and shifting $j\mapsto j-1$ on $j\ne 0$ (while outputting a fixed product fallback state on the failure branch $j=0$) achieves exact $|G_T(M)\rangle$ on $j\ne 0$ with $p=J/(J+1)\to 1$ and conditional squared return overlap $J/(J+1)\to 1$, and unconditionally gives $p=1$, squared GHZ fidelity $F\ge J/(J+1)\to 1$, and squared return overlap $(J^2+1)/(J+1)^2 = 1-2J/(J+1)^2\to 1$. Thus vanishing return error alone does not preserve the surface or capacity.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:cka-catalysts}(c)]
Ignoring an auxiliary supply or returning an unused catalyst identically shows that assistance never shrinks the achievable regions. For the converse (valid for arbitrary $T\subseteq V$, in both $\LOCC$ and $\SEP$), we amortize preparation of the auxiliary state without assuming any partition formula.

If $\lambda_T=0$, then Lemma~\ref{lem:cat-part} (with the reuse argument above for exact pure return) forces $E_F\ge R$ and exact-output rate~$0$, which are attained without resources. Otherwise $\lambda_T>0$, so all terminals $T$ lie in a single connected component $C_0\subseteq V$ of positive-weight edges. Designate one root site $v_0\in C_0$. Any site outside $C_0$ is not in $T$ and has no positive-weight edge meeting $C_0$; hence $v_0$ may simulate all sites in $V\setminus C_0$ locally, preparing their internal positive-weight edges locally and running their local operations. Grouping $V\setminus C_0$ with $v_0$ preserves product-Kraus completeness for $\SEP$ and merely turns messages into local computations for $\LOCC$. All zero-weight edges (which carry $o(n)$ bits in total) are subsumed into the sublinear consumable supply.

Inside $C_0$, prepare any known auxiliary state of product dimension $L$ (using local purification and discarding if mixed) at $v_0$, and teleport each site's register along a fixed spanning tree of positive-weight edges in $C_0$ at cost $O_V(1+\log L)$ binary units per positive edge (as in Section~\ref{subsec:integer-protocol}).

\emph{Exponent region and exact-output region.}
Let $l$ denote the block length of a given assisted protocol (with exact pure catalyst of dimension $L_l$ and/or consumable supply of dimension $S_l$ satisfying $\log S_l=o(l)$), and let $n$ denote the block length of the simulating unassisted protocol. Choose $l=l(n)\to\infty$ slowly enough that $l=o(n)$ and $\log L_l=o(n)$---for instance, let $l(n)$ be the largest integer $\le\sqrt{n}$ with $1+\log L_l\le\sqrt{n}$ (taking $l=\lfloor\sqrt{n}\rfloor$ when there is no catalyst). Prepare the catalyst once at one-time cost $a_n=O_V(1+\log L_l)=o(n)$ bits per positive edge in $C_0$. For each of $j$ sequential runs, charge each positive edge $e$ in $C_0$
\[
  b_e(l) = \lceil\log D_e(l)\rceil + O_V\Bigl(1 + \log S_l + \sum_{f:w_f=0}\lceil\log D_f(l)\rceil\Bigr) = l w_e + o(l)
\]
binary units (reducing the first term deterministically to $D_e(l)$ via Lemma~\ref{lem:dim-red}), and take
\[
  j = \min_{e\text{ positive in }C_0}\left\lfloor\frac{\lfloor\log D_e(n)\rfloor - a_n}{b_e(l)}\right\rfloor.
\]
Then $jl/n\to 1$. Requiring all $j$ successes produces independent copies conditional on success (by exact decoupling of the pure catalyst or fresh preparation of consumables), multiplying output bits and both $-\log p_l, -\log F_l$ by~$j$ (target dimension $M_l^j$). Thus $(R,E_p,E_F)$ and exact output ($F_l=1$) are achieved unassisted on the full sequence of lengths $n$.

\emph{Refutation of raw repetition for vanishing error.}
Write $\delta_l=1-F_l\to 0$. Raw repetition at $jl/n\to 1$ does \emph{not} preserve $F\to 1$ when $L_l$ grows arbitrarily fast: for example, if $\log L_l = 2^{2^l}$ and $\delta_l=1/l$ ($l\ge 2$), then $\log L_l=o(n)$ forces $l\le\log\log n$ eventually, whence
\[
  F_l^j \le \exp(-j/l) \le \exp\Bigl(-\frac{n}{2(\log\log n)^2}\Bigr) \longrightarrow 0,
\]
even though $-j\log F_l/n = O(l^{-2})\to 0$. We therefore treat consumables and unbounded exact pure catalysts by two dedicated arguments.

\emph{Vanishing error with sublinear consumables ($\log S_l=o(l)$, no unbounded catalyst).}
Set $a_n=0$ and include $O_V(1+\log S_l)$ in $b_e(l)$. Choose strictly increasing integers $m_d\ge d$ such that $\delta_l \le d^{-2}$ (and, if $p_l\to 1$ is also required, $\delta_l+(1-p_l)\le d^{-2}$) for all $l\ge m_d$. For large $n$, let $d=d(n)$ be the largest index with $d m_d\le n$ and set $l=\lfloor n/d\rfloor$. Then $d\to\infty$, $l\ge m_d$, $dl/n\to 1$, $d\delta_l\le 1/d\to 0$, and $d\log S_l=o(n)$. Set $j=\min\bigl(d,\,\min_{e\text{ pos.}}\lfloor\lfloor\log D_e(n)\rfloor/b_e(l)\rfloor\bigr)$; since every inventory ratio divided by $d$ tends to~$1$, we have $j/d\to 1$ (accommodating negative $o(n)$ supply deviations and preparation charges), $jl/n\to 1$, and $1-F_l^j\le j\delta_l\to 0$ (and $p_l=1$ stays~$1$; if $p_l\to 1$, then $1-p_l^j\le j(1-p_l)\to 0$).

\emph{Vanishing error with arbitrary finite exact pure catalysts (two-stage GHZ basis error correction).}
Now allow arbitrary finite $L_l$ with exact pure return, and take $l=l(n)$ and $j$ as in the exponent construction above (with $jl/n\to 1$). If $R=0$ the capacity claim is trivial, so suppose $R>0$ (hence $\lambda_T>0$). Reduce each $l$-block target dimension $M_l$ deterministically via Lemma~\ref{lem:dim-red} to $k=\lfloor\log M_l\rfloor$ qubits per terminal; fidelity cannot decrease, since the pulled-back target effect lies between $0$ and $I$ and has expectation~$1$ on $|G_T(M_l)\rangle$, hence dominates $|G_T(M_l)\rangle\langle G_T(M_l)|$. Write $m=jk$, so $k\to\infty$ and $m/n\to R$.

For $t=|T|$ terminals and $b$ qubits per terminal, define the orthonormal GHZ basis states
\[
  |\Phi_{u,v_2,\dots,v_t}\rangle
  = 2^{-b/2}\sum_{x\in\FF_2^b} (-1)^{u\cdot x} |x,\, x\oplus v_2,\dots, x\oplus v_t\rangle
  \qquad (u,v_2,\dots,v_t\in\FF_2^b).
\]
Distinct offset tuples $(v_2,\dots,v_t)$ have disjoint computational-basis supports, and characters $u$ are orthogonal. Applying simultaneous Pauli-$X$ flips on bit $r$ at all $t$ terminals multiplies $|\Phi_{u,v}\rangle$ by $(-1)^{u_r}$, while applying simultaneous Pauli-$Z$ flips on bit $r$ at terminals $1$ and $i$ multiplies it by $(-1)^{(v_i)_r}$. Independently randomizing all these simultaneous bit and phase flips on each $k$-bit block (and forgetting the random coins) dephases every block in the GHZ basis without changing its post-reduction fidelity $F'_l \ge F_l=1-\delta_l$ to the all-zero label $|\Phi_{0,0}\rangle$.

Conditional on all $j$ successes, the expected number of blocks with any nonzero error label is at most $j(1-F'_l)\le j\delta_l$. Put $\epsilon_l=\sqrt{\delta_l}+1/l\to 0$. By Markov's inequality, the probability that more than $\epsilon_l j$ blocks have nonzero labels is at most $\delta_l/\epsilon_l\to 0$. On the complementary good event, each concatenated $m$-bit error vector $u,v_2,\dots,v_t\in\FF_2^m$ belongs to the set $\cD\subseteq\FF_2^m$ of strings supported on at most $\epsilon_l j$ of the $j$ blocks. Counting block choices and contents gives
\[
  |\cD| \le 2^j \cdot 2^{\epsilon_l j k} = 2^{j + \epsilon_l m} = 2^{o(m)}.
\]
Set $a=\lceil 2\log|\cD|\rceil + 1 = o(m)$ (so eventually $2a<m$). Choose an invertible matrix $S\in\mathrm{GL}_m(\FF_2)$ whose first $a$ rows separate all elements of $\cD$ (under a uniform random $S\in\mathrm{GL}_m(\FF_2)$, each nonzero difference $x\oplus y$ maps uniformly to $\FF_2^m\setminus\{0\}$, landing in $\{0\}^a\times\FF_2^{m-a}$ with probability $(2^{m-a}-1)/(2^m-1) < 2^{-a}$; union-bounding over $\binom{|\cD|}{2}<|\cD|^2/2$ pairs leaves positive probability). Apply the linear reversible circuit $|x\rangle\mapsto |Sx\rangle$ locally at every terminal, which transforms offsets $v_i\mapsto S v_i$ and the phase label $u\mapsto S^{-\top} u$ (since $u\cdot x = (S^{-\top} u)\cdot(Sx)$). All terminals measure and broadcast their first $a$ qubits in the computational basis: their pairwise XORs reveal the $a$-bit prefixes of $Sv_2,\dots,Sv_t$, uniquely identifying $v_2,\dots,v_t$ on the good event, and terminals $2,\dots,t$ apply Pauli-$X$ corrections to zero all remaining $m-a$ offset bits. Because $|\Phi_{u',0}\rangle$ factors bit-by-bit across all $m$ qubits, measuring the first $a$ bits leaves the remaining $m-a$ qubits in the pure phase-error state $|\Phi_{u'',0}\rangle$, where $u''\in\FF_2^{m-a}$ is the suffix of $S^{-\top} u$ and belongs to a known candidate set $\cD'\subseteq\FF_2^{m-a}$ of size at most $|\cD|$.

Choose a second matrix $T_2\in\mathrm{GL}_{m-a}(\FF_2)$ such that the first $a$ rows of $T_2^{-\top}$ separate $\cD'$. Apply $|y\rangle\mapsto |T_2 y\rangle$ locally at every terminal (mapping $u''\mapsto T_2^{-\top} u''$), measure the first $a$ qubits at all terminals in the Hadamard basis, and broadcast the outcomes; for each measured bit, the parity of the $t$ announced outcomes equals the corresponding bit of $T_2^{-\top} u''$, uniquely identifying $u''$ on the good event, which terminal~$1$ removes by applying Pauli-$Z$ gates on the suffix of $T_2^{-\top} u''$ (the remaining $m-2a$ qubits). (On invalid syndromes, apply any fixed default operation.) This deterministic $\LOCC$ postprocessing outputs $m-2a = m(1-o(1))$ GHZ qubits with conditional fidelity at least $1-\delta_l/\epsilon_l\to 1$ while keeping the combined success probability unchanged. For unconditional protocols ($p_l=1$), this preserves $p=1$ and proves $C_{\GHZ}^{\LOCC}$ and $C_{\GHZ}^{\SEP}$ (and hence $C_{\CKA}$ via Theorem~\ref{thm:cka-catalysts}(b) applied before amortization, see Section~\ref{subsec:direct-cat}) are invariant under arbitrary exact pure catalysis and $o(n)$ consumables. (Note that if a protocol only satisfies $p_l\to 1$ and the catalyst is guaranteed back only on success, a failure can destroy the catalyst, so this proof preserves the probability exponent $E_p=0$ rather than $p_n\to 1$ in that variant.)
\end{proof}

\subsection{Direct fixed-length catalytic converses and assisted capacity brackets}\label{subsec:direct-cat}

We now prove Theorem~\ref{thm:cka-catalysts}(d), giving a direct fixed-length proof of the four main inequalities under catalysis without any block simulation. Write each of the four unassisted inequalities in the unified form $p(KF)^\nu \le Q$ using Table~\ref{tab:four-bounds}.

\begin{table}[!htbp]
\centering
\caption{Fixed-length bounds $p(KF)^\nu\le Q$ for Theorem~\ref{thm:cka-catalysts}(d).}
\label{tab:four-bounds}
\smallskip
\small
\begin{tabular}{@{}lll@{}}
\toprule
Inequality & Exponent $\nu$ & Bound $Q$ \\
\midrule
Basic crossing bound~\eqref{eq:basic-h8} & $5$ & $N^5 D^{-1/6}$ \\
Group bound from~\eqref{eq:group-basic-rec} (Theorem~\ref{thm:helpers}(a)) & $s$ & $B$ \\
Pairwise-helper bound from~\eqref{eq:group-dyadic-rec} (Theorem~\ref{thm:helpers}(a)) & $s+a/2-1$ & $B$ \\
Sharpened crossing bound~\eqref{eq:sharp-h8} & $11/3$ & $N^{11/3}\eta^2$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:cka-catalysts}(d)]
Let $|\tau\rangle$ be a unit auxiliary vector on arbitrary local registers of total product dimension $L=\prod_{v\in V} L_v$ (possibly jointly entangled across helpers and terminals), first allowing consumption. Trace away any auxiliary output registers by refining in local product bases as usual. In each product Kraus record $z$, insert a product basis word $|\alpha\rangle$ ($1\le \alpha\le L$) into the auxiliary inputs, yielding ordinary unassisted network Kraus operators $K_{z,\alpha}$. For each fixed $\alpha$, isometric precomposition preserves $\sum_z K_{z,\alpha}^* K_{z,\alpha} \le I$. Let $|\psi_{z,\alpha}\rangle$ be the resulting unnormalized output vectors (using the same unanimous group compression for all $\alpha$ in the group bounds, and the same grouped-$B'$ input copy isometry and unanimous output coisometry in the crossing bounds). Then the actual output vectors are
\[
  |\psi_z\rangle = \sum_{\alpha=1}^L \tau_\alpha |\psi_{z,\alpha}\rangle,
  \qquad \sum_z \|\psi_z\|_2^2 \le p,
  \qquad \sum_z |\langle G|\psi_z\rangle|^2 = pF.
\]
No bound by $p$ on $\sum_z \|\psi_{z,\alpha}\|_2^2$ is required. For each record $z$ and each site (or compressed group), let the discarded subspace be the \emph{linear span} of all subspaces discarded across the $L$ slice proofs $\alpha=1,\dots,L$, costing at most the sum of their dimensions, and let $P_z$ be the resulting product of retaining projectors. Then for every $z$,
\[
  |\langle (I-P_z)G|\psi_z\rangle| \le \|(I-P_z)G\|_2\,\|\psi_z\|_2,
\]
while by Cauchy--Schwarz in $\alpha$ (using $\sum_\alpha |\tau_\alpha|^2=1$),
\[
  \sum_z |\langle G|P_z|\psi_z\rangle|^2
  \le \sum_{\alpha=1}^L \sum_z |\langle G|P_z|\psi_{z,\alpha}\rangle|^2.
\]
Every comparison input used inside a slice proof has total weight at most~$1$ summed over $z$, hence at most $L$ summed over both $\alpha$ and $z$. Zero-weight slices contribute zero. We verify that every retained estimate persists under the smaller common projections $P_z$:

\begin{itemize}
\item \emph{Group bounds.} Fixing $\alpha$ restores exact product helper bras and original network budgets $L_j,B_j$ (never treating a superposition of helper products as independent helpers). For a $j_0$-fold power in the pairwise-helper bound, each slice has at most $J\le \prod_e (1+j_0\lceil\log D'_e\rceil)$ dyadic pieces (where $D'_e$ bounds the original Schmidt dimension at helper $e$, independent of $L$). Low supports discarded in any slice stay killed under $P_z$, and extra output projections only decrease $\|T_i\|_{\op}$ and $\|T_i\|_F$. Putting $A=a,J=1$ for the first group bound and $A=a+J$ for the pairwise bound yields
\[
  \sqrt{pF} \le \sqrt{\frac{LAHp}{K}} + J\sqrt{\frac{LB}{K}}\,H^{(1-\nu)/2}.
\]
Setting $H=KF/(4LA)$ for $F>0$ yields $p(KF)^\nu \le 4J^2 (4A)^{\nu-1} L^\nu B$.

For the sharper first group bound $p(KF)^s\le LB$, keep terminal auxiliary inputs as open columns of the group matrices $G_v$, and use the maximally mixed comparison input across \emph{all} registers. Writing $L_T=\prod_{v\in T} L_v$ and $L_H=\prod_{v\notin T} L_v$, each terminal budget $N_v$ becomes $N_v L_v$, multiplying $B$ by $L_T$. Contracting the tensor product of normalized helper arrays with $|\tau\rangle$ along just the helper auxiliary indices yields a vector on outer ports and terminal auxiliary indices of Euclidean norm at most~$1$ (by matrix Frobenius Cauchy--Schwarz), and the compressed output equals the image of this vector under the enlarged group matrices times $\sqrt{u L_H}$ (because the Bell normalizations cancel only the original helper ports in $u$). The open terminal auxiliary indices form disjoint local lists as required by~\eqref{eq:row-holder}. Repeating the proof of~\eqref{eq:group-basic-rec} with $B L_T L_H = BL$ in place of $B$ (and no extra discarded dimensions) gives $p(KF)^s\le 4(4a)^{s-1} LB$.

\item \emph{Crossing bounds.} Fixing $\alpha$ restores the four local helper bras with original crossing ranks $s_0,\chi$ (in~\eqref{eq:basic-h8}, under the exact inventory of Proposition~\ref{prop:basic-crossing}, $D$ and $D^{3/2}$; in~\eqref{eq:sharp-h8}, the independently rounded $s_0,\chi$ and $D_0$ of Section~\ref{subsec:sharp-crossing}); grouping extra $B_*$ terminals multiplies auxiliary dimensions and leaves $L$ unchanged. In~\eqref{eq:basic-h8}, $P_z$ removes at most $4LN/t^2$ dimensions in total while keeping all four retained slice matrices bounded in operator norm by $t$. In~\eqref{eq:sharp-h8}, let $Q_{B,z}$ be the computational-basis coordinate projector at $B$ deleting the union over $\alpha$ of discarded row labels, let $Q_{A,z},Q_{C,z}$ discard the spans of deleted left singular spaces at $A,C$, and set $P_z=Q_{A,z}\otimes Q_{B,z}\otimes I_{B'}\otimes Q_{C,z}$, removing at most $4LN/t^2$ dimensions in total while keeping full $\psi_z$ in the truncation error. Since $\Pi_{\mathrm{eq}}|G\rangle=|G\rangle$ and $P_z$ commutes with $\Pi_{\mathrm{eq}}$ (as $Q_{B,z}$ is diagonal in the computational basis), we have $\langle G|P_z|\psi_z\rangle=\sum_\alpha \tau_\alpha\langle G|P_z\Pi_{\mathrm{eq}}|\psi_{z,\alpha}\rangle$; within each slice $\alpha$, $\Pi_{\mathrm{eq}}\psi_{z,\alpha}$ is represented by $M^{(\alpha)}_{i,x}$ and the slice-dependent $q_{z,\alpha}, l_{x,\alpha}$ persist because $Q_{B,z}$ only deletes rows and decreases absolute sums. Restoring Alice's two true Bell pairs on both comparison inputs per slice gives $\sum_{\alpha,z} v_{z,\alpha} \|\xi_{z,\alpha}\|_2^2 \le 2L$ and $\sum_{\alpha,z} v_{z,\alpha}\le 2L$, while Alice's common projection $Q_{A,z}$ acts outside $(u,v)$ and preserves rank $\le s_0$, and Bob/Charlie's common projection precedes each slice's spectral split so Lemma~\ref{lem:bessel} applies directly. Denoting the spectral threshold by $\Lambda$, we obtain for~\eqref{eq:basic-h8} and~\eqref{eq:sharp-h8} respectively
\begin{align*}
  \sqrt{pF} &\le 2\sqrt{\frac{LN}{K}}\Bigl(\frac{\sqrt{p}}{t} + t^4 D^{-1/12}\Bigr), \\
  \sqrt{pF} &\le 2\sqrt{\frac{LN}{K}}\,\frac{\sqrt{p}}{t} + \sqrt{\frac{2L}{K}}\Bigl(t^2\sqrt{s_0\Lambda} + t^4\sqrt{\chi}\,\frac{D_0}{\Lambda}\Bigr).
\end{align*}
For $p>0$, optimizing $t^5=\sqrt{p}\,D^{1/12}$ yields $p^{1/5}KF\le 16 L N D^{-1/30}$, and optimizing $\Lambda^{3/2}=t^2 D_0\sqrt{\chi/s_0}$ and $t^{11/3}=\sqrt{p}/\eta$ yields $\sqrt{pF}\le(2+2\sqrt{2})\sqrt{LN/K}\,p^{4/11}\eta^{3/11}$ and hence $p^{3/11}KF\le (2+2\sqrt{2})^2 L N \eta^{6/11}$. Raising to the power $\nu=5$ or $\nu=11/3$ gives $p(KF)^\nu \le C^\nu L^\nu Q$ with $C=16$ and $C=(2+2\sqrt{2})^2$ respectively.
\end{itemize}

\emph{Removing constants, mixed consumption, and exact pure return.}
In all four cases (and the sharper first group bound), applying the bound to $j_0$ independent repetitions consumes auxiliary dimension $L^{j_0}$ while raising $p,F,K,Q$ to their $j_0$-th powers, with a prefactor at most polynomial in $j_0+1$. Taking $j_0$-th roots as $j_0\to\infty$ proves
\begin{equation}\label{eq:cat-direct}
  p\Bigl(\frac{KF}{L}\Bigr)^\nu \le Q
\end{equation}
(and $p(KF)^s\le LB$ for the first group bound). For a mixed consumable ensemble $\sum_b \mu_b \rho_b$, convexity of $x\mapsto x^\nu$ ($\nu\ge 1$) with conditional success weights gives $pF^\nu \le \sum_b \mu_b p_b F_b^\nu$, preserving~\eqref{eq:cat-direct}. Notice that a single factor $L$ multiplying $Q$ cannot replace $L^\nu$ in general: consuming the target state $|G_T(K)\rangle$ itself gives $p=F=1$ with $L=K^4$ on $H_8$ (where $\nu=5$ in~\eqref{eq:basic-h8}) and $L=K^s$ in the pairwise group bound (where $\nu=s+a/2-1>s$ for $a>2$).

Now suppose a pure catalyst of finite dimension $L$ is returned \emph{exactly} on success. Apply the protocol sequentially to $j_0$ fresh independent network copies reusing that \emph{single} catalyst, tracing out its output only after the $j_0$-th run. Positivity and exact pure marginal return force the catalyst to factor out on every positive refined branch, so the $j_0$-fold sequential composition is a trace-nonincreasing $\SEP$ operation with parameters $p^{j_0}, F^{j_0}, K^{j_0}, Q^{j_0}$ and \emph{one} auxiliary input of dimension $L$. Applying~\eqref{eq:cat-direct} once yields $p(KF)^\nu \le L^{\nu/j_0} Q$; sending $j_0\to\infty$ at fixed block length recovers $p(KF)^\nu\le Q$ with zero loss. (Combining an exact catalyst of dimension $L$ with fresh consumables of dimension $S$ per run gives total dimension $LS^{j_0}$, hence $p(KF/S)^\nu\le Q$.)

\emph{Order of operations for keys, shields, and assisted capacity brackets.}
For a pure catalyst returned exactly on success, leave the catalyst untouched during conversion. Because the pure returned marginal factors out of a purification of each successful public transcript or refined record (and retaining private outcomes coherently preserves that marginal upon tracing the outcome registers), all ideal vectors, erasures, real-sign helper measurements, filters, and fallback outputs in Sections~\ref{subsec:privacy-sep}--\ref{subsec:cka-equiv} act exclusively on the non-catalyst registers. Hence the converted GHZ protocol still returns the exact catalyst, and the fixed-length catalytic bound applies \emph{after} conversion. For a mixed consumable supply of dimension $S$, grant a stronger pure input by placing a purifying register of dimension at most $S$ privately at one \emph{terminal}: ignoring it reproduces all original statistics without adding a helper, and increases total auxiliary log dimension to at most $2\log S$ (and forgetting it only relaxes secrecy against a purifying adversary). Combining Theorems~\ref{thm:helpers}(c), \ref{thm:crossed}, and~\ref{thm:cka-catalysts}(b) with~\eqref{eq:cat-direct} (at any positive rate, eventually $J=\lfloor K/n\rfloor\ge 1$, giving $F\to 1$) immediately yields both assisted and unassisted brackets in Table~\ref{tab:summary-separations} without block simulation:
\begin{align*}
  H_8:\quad & \frac{23}{6}\le C_{\CKA}=C_{\GHZ}^{\LOCC}\le C_{\GHZ}^{\SEP}\le \frac{43}{11}, \\
  \text{12-site Bell ($g=3$)}:\quad & \frac{33}{10}\le C_{\CKA}=C_{\GHZ}^{\LOCC}\le C_{\GHZ}^{\SEP}\le \frac{66}{19}. \qedhere
\end{align*}
\end{proof}

\section{Finite-length obstructions on cuts and the Bell triangle}\label{sec:finite-cuts}

In this section we prove Theorem~\ref{thm:finite-cuts}, analyze finite-length cut obstructions via complex algebraic cones, show that positive cut cost need not force literal bit loss, and examine progression masks, degeneration filters, and bounded-support maps on the binary Bell triangle.

\subsection{Quantitative rank-variety pencil lemma and three-block cut test}\label{subsec:pencil}

Our quantitative distance bound builds on the geometric-rank framework of Kopparty, Moshkovitz, and Zuiddam~\cite{KoppartyMoshkovitzZuiddam2023} and complements Vengrovski's stronger exact square subrank bound $s(s+1)/2$~\cite{Vengrovski2026} by controlling arbitrary approximate outputs regardless of how small the success probability $p>0$ is. We state first the algebraic cone lemma whose self-contained proof is given in Section~\ref{subsec:cone-proof}.

\begin{lemma}[Complex cones, linear sections, and polydisc saturation]\label{lem:cone-polydisc}
For a nonempty algebraic cone (zero locus of homogeneous polynomials) in $\CC^k$, let its dimension $d$ be the maximum number of algebraically independent linear coordinates on it.
\begin{enumerate}
\item[(a)] Intersecting a cone of dimension $d$ with $j$ homogeneous linear equations leaves a cone of dimension at least $d-j$.
\item[(b)] A nonempty cone of dimension $d$ contains a point $z\in\CC^k$ in the closed unit polydisc ($\max_i |z_i|\le 1$) with at least $d$ coordinates satisfying $|z_i|=1$.
\end{enumerate}
Moreover, every irreducible component of a complex algebraic cone contains the origin~$0$.
\end{lemma}

The final sentence is immediate: the Zariski closure of all scalar multiples of an irreducible component $C_0$ is irreducible (if two closed sets cover $\CC\cdot C_0$, each scalar line $\CC x$ lies in one of them by the univariate root bound, and the condition that a whole line lies in a closed set is closed in $x$ by equating polynomial coefficients) and contains $C_0$, hence equals $C_0$ by maximality and contains $0$.

\begin{lemma}[Quantitative pencil lemma]\label{lem:pencil}
Let $Y$ be a complex $K\times K\times K$ tensor. Suppose there is a complex algebraic cone in the first-mode bra space $\CC^K$ (with the bra coefficients $z=(z_1,\dots,z_K)^\top$ themselves as coordinates) of codimension at most $c\in\ZZ_{\ge 0}$ on which the contracted $K\times K$ matrix $\sum_{i=1}^K z_i Y_{i,:,:}$ has rank at most $q\in\ZZ_{\ge 0}$. Then for $I=\sum_{i=1}^K e_i^{\otimes 3}$ and $\Delta=(K-c-q)_+$,
\begin{equation}\label{eq:pencil-bound}
  \|I - Y\|_F^2 \ge \frac{\Delta(\Delta+1)}{2K}.
\end{equation}
The same bound holds with $Y$ replaced by any scalar multiple of $Y$.
\end{lemma}

\begin{proof}
Let $E\colon\CC^K\to\CC^{K\times K}$ be the linear map $E(z)=\sum_{i=1}^K z_i (I_{i,:,:}-Y_{i,:,:})$, with decreasing singular values $\beta_1\ge\dots\ge\beta_K$ and corresponding right singular vectors $v_1,\dots,v_K\in\CC^K$ for the Frobenius inner product, so $\|I-Y\|_F^2=\sum_{r=1}^K \beta_r^2$. For each integer $0\le j<\Delta$, intersect the given cone (of dimension at least $K-c$) with the $j$ complex-linear homogeneous equations $v_r^* z = 0$ ($1\le r\le j$). By Lemma~\ref{lem:cone-polydisc}, the section has dimension at least $K-c-j$ and contains a point $z\in\CC^K$ with $\|z\|_2\le\sqrt{K}$ (all $|z_i|\le 1$) and at least $K-c-j$ coordinates of modulus~$1$. Let $S\subseteq\{1,\dots,K\}$ be the set of indices with $|z_i|=1$ ($|S|\ge K-c-j$). On the coordinate subspace $\CC^S$, the ideal slice $\sum_i z_i I_{i,:,:}=\diag(z)$ is an isometry, while the actual slice $Y(z)=\sum_i z_i Y_{i,:,:}$ has rank at most $q$, hence has a kernel on $\CC^S$ of dimension at least $|S|-q\ge K-c-j-q=\Delta-j$. Restricting $E(z)=\diag(z)-Y(z)$ to an orthonormal basis of that kernel shows $\|E(z)\|_F^2 \ge \Delta-j$. On the other hand, orthogonality to $v_1,\dots,v_j$ gives $\|E(z)\|_F^2 \le \beta_{j+1}^2 \|z\|_2^2 \le K\beta_{j+1}^2$. Thus $\beta_{j+1}^2 \ge (\Delta-j)/K$. Summing over $j=0,\dots,\Delta-1$ yields~\eqref{eq:pencil-bound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite-cuts}(a)]
Let $\pi=\{V_1,V_2,V_3\}$ be a terminal partition. Let $a,b,c,h$ be the products over edges whose sets of incident blocks are exactly $\{1,2\},\{1,3\},\{2,3\},\{1,2,3\}$, respectively (empty products~$1$). Pool the sites inside each block and compress the terminal outputs inside each block to unanimous words in $[K]$ (this is a coisometry fixing the ideal GHZ vector $|G\rangle=K^{-1/2}I$). Edges internal to a single block are local; copy repeated crossing labels inside a block isometrically. Before applying the final local maps of blocks $V_2$ and $V_3$, contracting the first block's output with a bra $z\in\CC^K$ yields a block-diagonal matrix with $h$ blocks $X_\ell(z)\otimes I_c$ ($\ell=1,\dots,h$), where each $X_\ell(z)$ is an $a\times b$ linear matrix pencil in $z$ (global scalars are immaterial).

Fix an integer $0\le j\le\min(a,b)$. In the ambient space $\CC^K\times(\CC^{a\times b})^h$ of tuples $(z,A_1,\dots,A_h)$, the cone defined by the vanishing of all $(j+1)\times(j+1)$ minors of every $A_\ell$ has dimension at least $K + hj(a+b-j)$: at $j=0$ the matrices vanish, giving dimension $K$; for $j\ge 1$, on the open set where the top-left $j\times j$ minor of each $A_\ell$ is invertible, the first $j$ rows and $j$ columns of each $A_\ell$ vary freely as $j(a+b-j)$ independent coordinates while the remaining $(a-j)\times(b-j)$ block is uniquely determined by Schur complementation. Impose the $hab$ homogeneous linear equations $A_\ell = X_\ell(z)$ ($1\le\ell\le h$). By Lemma~\ref{lem:cone-polydisc}(a), the resulting cone has dimension at least
\[
  K + hj(a+b-j) - hab = K - h(a-j)(b-j).
\]
Because the projection $(z,A_1,\dots,A_h)\mapsto z$ has a linear inverse $z\mapsto(z,X_1(z),\dots,X_h(z))$ on this graph, the image cone in $\CC^K$ has the same dimension---hence codimension at most $h(a-j)(b-j)$---with no surjectivity assumption on the pencils $X_\ell$. On this cone, every block $X_\ell(z)\otimes I_c$ has rank at most $cj$, and the remaining local maps at blocks $V_2,V_3$ cannot increase rank, so the output slice has rank at most $q=hcj$.

For each normalized pure successful record $|\Psi\rangle$ \emph{before} output compression, its best scalar multiple approximating $|G\rangle$ has squared residual $1-|\langle G|\Psi\rangle|^2$. Output compression fixes $|G\rangle$ and cannot increase this squared distance; multiplying by $\sqrt{K}$ and applying Lemma~\ref{lem:pencil} with $c_{\mathrm{codim}}=h(a-j)(b-j)$ and $q=hcj$ (then minimizing over $0\le j\le\min(a,b)$) yields
\[
  1 - |\langle G|\Psi\rangle|^2 \ge \frac{(K-M)_+\bigl((K-M)_+ + 1\bigr)}{2K^2}
\]
(which holds equally when the compressed record is zero). Averaging over all successful branches proves the general three-block bound.

For the binary Bell triangle with side $s=2^n$ ($n\ge 1$) and all three triangle sites as recipients, taking the three singleton blocks gives $a=b=c=s$, $h=1$, and minimizing $(s-j)^2+sj = s^2-sj+j^2$ over $j\in\{0,\dots,s\}$ at $j=s/2$ gives $M=3s^2/4$. At $K=s^2$, $\Delta=s^2/4$, yielding
\begin{equation}\label{eq:triangle-gap}
  1 - F \ge \frac{(s^2/4)(s^2/4+1)}{2s^4} = \frac{1}{32} + \frac{1}{8s^2}.
\end{equation}
More generally, $F\to 1$ forces $(K-M)_+/K\to 0$, i.e., $K\le (3/4+o(1))s^2$, which for binary target dimensions $K=2^k$ (powers of~$2$) forces $K\le s^2/2$, a loss of at least one whole bit.
\end{proof}

\begin{remark}[Elementary determinant-pencil gap at $K=s^2$]\label{rem:det-pencil}
On the binary Bell triangle at $K=s^2$ ($s=2^n\ge 2$) with all three sites as recipients, an elementary self-contained contraction argument already proves $\|\Psi-G\|_2\ge 1/(32\sqrt{K})$ (and hence $1-F\ge 1/(2048K)$ for mixed outputs) without any algebraic geometry: contracting the first site against $(z,\epsilon_2,\dots,\epsilon_K)$ for fixed signs $\epsilon_j\in\{-1,1\}$ yields a pencil whose pre-map form is $X(z)\otimes I_s$, so its determinant is either identically zero or a scalar multiple of an $s$-th power and therefore has no simple zero. If $\delta=\|\Psi-G\|_2 < 1/(32\sqrt{K})$, averaging over uniform signs $\epsilon_j\in\{-1,1\}$ selects signs with $\|\sum_{i=2}^K \epsilon_i T_i\|_F\le\delta$ (where $T_i$ are the slices of $\Psi-G$). Multiplying the pencil by $\sqrt{K}$ and rows $2,\dots,K$ by $\epsilon_j$ yields $\diag(z,1,\dots,1)+E(z)$ with $\|E(z)\|_{\op}\le 2\sqrt{K}\delta < 1/16$ and $\|E'(z)\|_{\op}\le\sqrt{K}\delta < 1/16$ on $|z|\le 1$. The lower-right block $D(z)$ satisfies $\|D(z)^{-1}\|_{\op}\le 16/15$, and the scalar Schur complement $z+g(z)$ ($g=E_{11}-E_{12}D^{-1}E_{21}$) obeys $|g(z)|<1/4$ and $|g'(z)|<1/4$ on $|z|\le 1$. Iterating $z\mapsto -g(z)$ from $0$ converges to a unique fixed point in $|z|\le 1$ where $(z+g(z))'=1+g'(z)\ne 0$, giving a simple zero of the determinant, a contradiction. Theorem~\ref{thm:finite-cuts}(a) upgrades this lower bound of order $1/K$ to the constant gap $1/32+1/(8K)$.
\end{remark}

\subsection{Self-contained algebraic proof of the complex cone lemma}\label{subsec:cone-proof}

\begin{proof}[Proof of Lemma~\ref{lem:cone-polydisc}]
Let $A$ be the complex polynomial ring $\CC[Z_1,\dots,Z_k]$ modulo any set of homogeneous polynomials defining the nonempty cone (not necessarily radical), with degree-$n$ graded piece $A_n$.

\emph{Step 1: Linear parameters and homogeneous section bound.}
We construct linear forms $x_1,\dots,x_d\in A_1$, algebraically independent in $A$, such that $A$ is finitely generated as a module over $B=\CC[x_1,\dots,x_d]$ by homogeneous elements. Starting from the $k$ coordinate linear forms in $A_1$, let $r$ denote the current list length; if there is any nonzero polynomial relation among the current $r$ linear forms, its homogeneous components vanish separately; take a nonzero homogeneous relation $F\ne 0$. Choose a direction $v\in\CC^r$ with $F(v)\ne 0$, make $v$ the last coordinate axis by an invertible linear change of variables, and rescale so $F$ becomes monic in the last variable $t$. Then every power of $t$ reduces to a linear combination of $1,t,\dots,t^{\deg F - 1}$ over the remaining linear forms. Repeat on the remaining linear forms until no nonzero polynomial relation exists. Multiplying the finite lists of homogeneous module generators at each step shows that $A$ is finitely generated as a $B$-module by homogeneous elements of bounded degree $D_0$. Since $B\hookrightarrow A$, counting monomials of degree at most $N$ gives
\[
  \sum_{n=0}^N \dim_{\CC} A_n = \Theta\bigl((N+1)^d\bigr),
\]
so no larger algebraically independent tuple of linear forms can exist. Moreover, for any linear form $\ell\in A_1$, lifting homogeneous bases of the quotient $A/(\ell)$ and multiplying by powers of $\ell$ spans $A$ by induction on degree, whence $\sum_{n=0}^N \dim_{\CC} A_n \le (N+1)\sum_{n=0}^N \dim_{\CC} (A/(\ell))_n$. Comparing growth exponents shows that quotienting by one homogeneous linear form reduces $d$ by at most~$1$; iterating $j$ times proves part~(a) (once we verify below that $d$ matches the algebraic-independence dimension on the geometric zero locus).

\emph{Step 2: Points, integral lifting, and surjectivity.}
Localizing $A$ at the multiplicative set $B\setminus\{0\}$ gives a nonzero finite-dimensional algebra over the fraction field $\CC(x_1,\dots,x_d)$ (since $B\hookrightarrow A$ and $A$ is a finite $B$-module). Quotienting by a proper ideal of maximal dimension produces a field; the image $R$ of $A$ in that field is an integral domain containing $B$ and finite as a $B$-module. Let $X\subseteq\CC^k$ be the set of points obtained by evaluating $(Z_1,\dots,Z_k)$ under all $\CC$-algebra homomorphisms $R\to\CC$ (equivalently, the common zeros of all relations in $R$, a closed subset of the given cone).

We claim that whenever $C\subseteq R$ is a $\CC$-subalgebra over which $R$ is finitely generated as a module, every $\CC$-algebra homomorphism $\varphi\colon C\to\CC$ extends to $R$. Let $\mathfrak{m}=\ker\varphi$. If $\mathfrak{m}R=R$, then a finite generating column $u=(u_1,\dots,u_s)^\top$ of $R$ over $C$ satisfies $u=Mu$ for an $s\times s$ matrix $M$ with entries in $\mathfrak{m}$; multiplying by $\adj(I-M)$ shows $\det(I-M)u=0$, hence $\det(I-M)\cdot 1=0$ in $R$, contradicting $\varphi(\det(I-M))=1$. Thus $R/\mathfrak{m}R$ is a nonzero finite-dimensional $\CC$-algebra. Quotienting by a maximal proper ideal yields a finite-dimensional field extension $K/\CC$. Every element of $K$ satisfies a nonzero polynomial over $\CC$ by linear dependence of its powers, and every nonconstant complex polynomial has a root: its modulus tends to $+\infty$ at infinity and attains a global minimum; if the minimum value were nonzero, moving slightly so the first nonconstant Taylor term points opposite to that value would strictly decrease the modulus since higher terms are smaller order. Hence $K=\CC$, proving the extension claim. Applying this to $C=B$ shows that the projection $X\to\CC^d$, $p\mapsto (x_1(p),\dots,x_d(p))$, is surjective; in particular $x_1,\dots,x_d$ are algebraically independent on $X$ (and hence on the cone), identifying $d$ with the geometric dimension. If $d=0$, the origin $0\in X$ satisfies part~(b); assume $d>0$ henceforth.

\emph{Step 3: Nearby good $d$-tuples, properness, and openness.}
Since $A$ is generated over $B$ by homogeneous elements of degrees $\le D_0$, choosing $n>D_0$ gives $A_n = \sum_{i=1}^d x_i A_{n-1}$. Selecting a full-row-rank minor of this linear map yields a nonzero polynomial in the coefficients of the $d$ linear forms; on its dense Zariski-open nonvanishing locus, any $d$-tuple $y=(y_1,\dots,y_d)$ of linear forms satisfies $A_n = \sum_{i=1}^d y_i A_{n-1}$, hence by multiplying by coordinates satisfies $A_m = \sum_{i=1}^d y_i A_{m-1}$ for all $m\ge n$, so degrees $<n$ generate $A$ (and $R$) as a finite module over $\CC[y]$. Moreover, $y_1,\dots,y_d$ remain algebraically independent in $R$: let $R_{\le N}$ be the image of $\bigoplus_{m\le N} A_m$ in $R$. If $y_1,\dots,y_d$ satisfied a nonzero polynomial relation, eliminating multiples of its leading monomial in degree-lexicographic order would leave $O((N+1)^{d-1})$ standard monomials of degree at most $N$ in $\CC[y]$. The degree-controlled generation of $A$ over $\CC[y]$ (by homogeneous elements of degrees $<n$) then gives the same upper bound $\dim_{\CC} R_{\le N}=O((N+1)^{d-1})$. This contradicts the $\binom{N+d}{d}$ independent monomials of degree at most $N$ in $x_1,\dots,x_d$ (since $B\hookrightarrow R$).

For every such good $d$-tuple $y$, Step~2 shows the projection $\pi_y\colon X\to\CC^d$ is surjective. Representing multiplication by each coordinate $Z_r$ on a finite generating set of $R$ over $\CC[y]$ and taking the characteristic determinant shows that each $Z_r$ satisfies a monic polynomial over $\CC[y]$; hence $\pi_y$ has finite fibers, and because roots of a monic polynomial are bounded in terms of its coefficients and $X$ is closed, preimages of compact sets under $\pi_y$ are compact.

We next show that $\pi_y\colon X\to\CC^d$ is an \emph{open} map. Fix $p\in X$ and choose a linear form $g$ separating the finitely many points of the fiber $\pi_y^{-1}(\pi_y(p))$ (avoiding finitely many hyperplanes). Since $g$ satisfies a monic polynomial over $\CC[y]$, let $P(y,T)$ be its monic minimal polynomial over the fraction field $\CC(y)$. We verify elementarily that $P$ has coefficients in $\CC[y]$: by induction on the number of variables using division over a field and Gauss's lemma (over a UFD, a product of primitive polynomials is primitive since reduction modulo any prime leaves two nonzero factors; clearing denominators and content transfers unique factorization from the fraction field to the UFD, and monic divisors of a monic polynomial over a UFD have unit leading coefficients and hence lie in the UFD), $\CC[y]$ is a UFD and $P\in\CC[y][T]$. Division by $P$ shows that every polynomial relation of $g$ over $\CC[y]$ is a multiple of $P$, so for every $y'\in\CC^d$ and every root $\zeta$ of $P(y',\cdot)=0$, the evaluation $(y,g)\mapsto(y',\zeta)$ is a well-defined $\CC$-algebra homomorphism $\CC[y,g]\to\CC$, which extends to a point of $X$ by Step~2. As $y'\to y(p)$, the product of $|\zeta-g(p)|$ over the roots $\zeta$ of $P(y',\cdot)$ equals $|P(y',g(p))|\to 0$, so there exist roots $\zeta\to g(p)$; by compactness of preimages of compact neighborhoods and separation of the fiber by $g$, lifts of these roots converge to $p$. Thus $\pi_y$ is open.

\emph{Step 4: Saturation on the polydisc.}
Choose arbitrarily small perturbations of the $k$ coordinate forms $Z_1,\dots,Z_k$ yielding an invertible linear list $\widetilde{Z}_1,\dots,\widetilde{Z}_k$ such that every $d$-element sublist is good in the sense of Step~3 (guaranteed by nonvanishing of the finite product of the determinant and all $\binom{k}{d}$ good-tuple polynomials). Let $K_0=\{p\in X : \max_{1\le i\le k}|\widetilde{Z}_i(p)|\le 1\}$, which is compact by properness of $\pi_y$. Moreover $0\in K_0$: by Step~2 there is a point $p_0\in X$ with $x(p_0)=0$, and $A_n=\sum_i x_i A_{n-1}$ forces every degree-$n$ monomial---in particular $Z_r^n$---to vanish at $p_0$, so $p_0=0\in X$.

Choose a point $p\in K_0$ maximizing the number $s$ of indices with $|\widetilde{Z}_i(p)|=1$. Suppose for contradiction that $s<d$. Holding those $s$ saturated coordinates fixed at their values at $p$, pick one additional index $i_0$ and maximize $|\widetilde{Z}_{i_0}|$ over the compact slice of $K_0$ where the $s$ coordinates are fixed. At a maximizer $q$ on this slice, no other coordinate outside the $s$ fixed ones can have modulus~$1$ (by maximality of $s$). Select a good $d$-sublist $y$ containing the $s$ fixed coordinates and $\widetilde{Z}_{i_0}$. On a neighborhood $U\subseteq X$ of $q$ where all unfixed coordinates have modulus strictly below~$1$, openness of $\pi_y(U)$ allows increasing $|\widetilde{Z}_{i_0}|$ while keeping the $s$ fixed coordinates unchanged and remaining inside $K_0$, contradicting maximality at $q$. Therefore $s\ge d$. Letting the perturbations $\widetilde{Z}\to Z$ along a sequence (keeping the inverse linear maps uniformly bounded), compactness yields a convergent subsequence in $X$ with the same $d$ coordinates satisfying $|Z_i|=1$ and all coordinates $|Z_i|\le 1$, proving part~(b).
\end{proof}

\subsection{Exact literal-cut attainment despite positive cut cost}\label{subsec:leaf-counterexample}

\begin{proof}[Proof of Theorem~\ref{thm:finite-cuts}(b)]
Take four terminals $V=\{A,B,C,D\}$ with $D_{AB}=D_{AC}=D_{BC}=2^{20n}$ and $D_{AD}=2^{31n}$ (binary weights $20$ on each triangle edge $AB,AC,BC$ and weight $31$ on the leaf edge $AD$). For any partition $\pi$ of $V$, restricting to $\{A,B,C\}$ shows that adding $D$ to $A$'s block costs zero in deficit, adding $D$ to another existing block changes the deficit by $-31$, and adding $D$ alone changes it by $r-31$ (all nonpositive for $r\le 31$), while merging $D$ with $A$ attains the triangle deficit. For the triangle $(20,20,20)$, the min-cut is $40$, the deterministic capacity is $30$, and the three-block deficit is $2r-60$. Therefore, on the four-site network,
\[
  \lambda = 31, \qquad \sigma = 30, \qquad d_w(31) = 2\cdot 31 - 60 = 2 > 0.
\]

We show that literal $31n$ exact GHZ bits are achievable for every $n\ge 1$. On each triangle edge, deterministically reduce $2^{20}$ to $3^{12}\le 2^{20}$ via Lemma~\ref{lem:dim-red} (since $3^{12}=531{,}441 < 1{,}048{,}576=2^{20}$). On each of the $12$ ternary triangles, retain locally at each of $A,B,C$ the pair words arising from the $6$ triples $(x,x+d,x+2d)\pmod{3}$ with $x\in\ZZ/3$ and $d\in\{1,2\}$. On any surviving triple $(x,y,z)$, the three differences $y-x$, $z-y$, and $(z-x)/2\equiv -(z-x)\pmod{3}$ all belong to $\{1,2\}$ and satisfy $(y-x)+(z-y)=2\cdot((z-x)/2)\pmod{3}$. Because $1+2\equiv 0\pmod{3}$, two elements of $\{1,2\}$ average to an element of $\{1,2\}$ if and only if they are equal. Thus all three differences agree, uniquely identifying $(x,d)$ at each of $A,B,C$ with $6$ surviving words out of $27$. Across $12$ copies this yields $6^{12}=2{,}176{,}782{,}336 > 2{,}147{,}483{,}648 = 2^{31}$ exact GHZ labels on $\{A,B,C\}$. Deterministically reduce $6^{12}$ to $2^{31}$ (Lemma~\ref{lem:dim-red}), repeat $n$ times to get $31n$ exact bits on $\{A,B,C\}$, and coherently copy $A$'s computational label to $D$ using the weight-$31$ Bell link $AD$.

To attain the optimal leading probability cost $2n+O(\sqrt{n})$ at the literal length $k=31n$ for all sufficiently large $n$, apply Theorem~\ref{thm:all-recipient}(d) on the triangle core alone at the \emph{interior} rate $r=31 < 40=\lambda_{\mathrm{core}}$ to obtain literal $31n$ exact bits on $\{A,B,C\}$ at log-cost at most $2n+O(\sqrt{n})$, then copy $A$'s label to $D$ over $AD$. More generally, attaching a leaf link to any core with $\sigma_{\mathrm{core}}<r<\lambda_{\mathrm{core}}$, with bounded rounding errors on the core and at least $\lfloor nr\rfloor$ binary units on the leaf, achieves the literal length $\lfloor nr\rfloor$ for all sufficiently large $n$ at cost $n d_{\mathrm{core}}(r)+O(\sqrt{n})$.
\end{proof}

\subsection{Bell-triangle masks, degeneration filters, and bounded-support obstruction}\label{subsec:triangle-obstructions}

On the all-recipient binary Bell triangle of side $s=2^n$ (writing $[s]=\{0,\dots,s-1\}$), the input state is $s^{-3/2}\sum_{x,y,z\in[s]}|x,y\rangle|x,z\rangle|y,z\rangle$ and at rate~$2$ the leading probability cost is $n$ bits. Before proving Theorem~\ref{thm:finite-cuts}(c), we record three complementary finite-length facts on the triangle.

\paragraph{One-column Behrend mask without teleportation.}
Take $s$ sufficiently large, set $L=\lfloor s/4\rfloor\ge 2$, and choose any nonempty $3$-term-progression-free subset $P\subseteq\{1,\dots,L\}$. Retaining locally at each site the pair words of the triples $(x,x+d,x+2d)$ ($0\le x<L$, $d\in P$) forces any surviving triple $(x,y,z)$ to have $y-x,z-y,(z-x)/2\in P$ with $(y-x)+(z-y)=2\cdot((z-x)/2)$, hence $y-x=z-y=(z-x)/2$, so all three sites decode $(x,d)$ with dimension $L|P|$ and exact probability $L|P|/s^3$. Taking $b=\lceil\sqrt{\log L}\rceil\ge 1$ and $q=\lfloor L^{1/b}/2\rfloor$, encoding $b$ digits from $[0,q)$ in base $2q$ (plus~$1$) avoids carries, and selecting a largest equal-squared-norm sphere yields a progression-free set $|P|\ge q^b/[1+b(q-1)^2]$ by strict convexity, giving $k=2n-O(\sqrt{n})$ and $-\log p=n+O(\sqrt{n})$ with local masks and no communication until the success flags are compared (a Behrend progression-free mask of the kind discussed by Alman and B\l asiok~\cite[p.~16:17]{AlmanBlasiok2023}, without efficient indexing).

\begin{proposition}[Normalization cost of degeneration filters on the Bell triangle]\label{prop:degen-norm}
Consider a local diagonal degeneration filter on the three word bases of the Bell triangle with integer exponents $s_i(w)$ ($i=1,2,3$) on the retained support, total $f(x,y,z)=\sum_{i=1}^3 s_i(w_i)$ of minimum $f_0$, and local minima $m_i=\min_w s_i(w)$. Let $K$ be the number of leading-plane triples, using orthogonal local relabelings to those triples and the single joint filter-success event. For $0<\epsilon<1$, the largest valid physical scaling $\epsilon^{s_i(w)-m_i}$ yields accepted squared overlap mass
\begin{equation}\label{eq:degen-mass}
  pF = \frac{K}{s^3}\,\epsilon^{2(f_0 - \sum_{i=1}^3 m_i)}.
\end{equation}
For the quadratic degeneration $f(x,y,z)=(x+y+z-g)^2$ with $4\mid s$, $g=3s/2$, and cyclic pair splitting, setting $(x_0,x_1,x_2,x_3)=(x,y,z,x)$,
\[
  f(x,y,z) = \sum_{i=0}^2\Bigl[\Bigl(x_i-\frac{g}{3}\Bigr)^2 + 2\Bigl(x_i-\frac{g}{3}\Bigr)\Bigl(x_{i+1}-\frac{g}{3}\Bigr)\Bigr],
\]
even after pre-masking each site to the pair words of the leading plane $x+y+z=g$, achieving $F\to 1$ in this implementation forces $\epsilon\to 0$ and incurs an extra log-probability loss $\Omega(s^2\log(1/\epsilon))$ beyond $\log(s^3/K)$.
\end{proposition}

\begin{proof}
Because every local filter must be a contraction, scaling $\epsilon^{s_i(w)}$ up to operator norm~$1$ divides by $\epsilon^{m_i}$, multiplying each leading amplitude by $\epsilon^{f_0-\sum_i m_i}$. With orthogonal local relabelings to the $K$ leading-plane triples and the single joint filter-success event, distinct triples map to orthogonal output words (no phase cancellation occurs; cf.~\cite{BugarVrana2025}), so $pF$ equals~\eqref{eq:degen-mass}. For the cyclic quadratic splitting above, substituting $(u,v)=(0,s-1)$ (which lies on the leading plane with third variable $s/2+1\in[0,s-1]$) gives $m_i \le (g/3)^2 - 2(g/3)(s-1-g/3) = -s^2/4+s$, whereas $f_0=0$. Both the leading plane $x+y+z=g$ and the adjacent plane $x+y+z=g+1$ contain $\Theta(s^2)$ triples inside the pre-masked pair supports (taking $x,y$ in the middle eighth of $[0,s)$), so the adjacent plane gives $1/F\ge 1+\Omega(\epsilon^2)$. Hence $F\to 1$ forces $\epsilon\to 0$, and $-\log p$ differs from $-\log(pF)$ by $o(1)$, incurring an extra log-probability loss $2(0-\sum m_i)\log(1/\epsilon)=\Omega(s^2\log(1/\epsilon))$ beyond $\log(s^3/K)$.
\end{proof}

\begin{remark}[Tightness of $O(\sqrt{n})$ for fixed quadratic-score lifts]\label{rem:sqrt-tight}
For the specific $b$-column base-$Q$ ($Q=2^a$) implementation on the triangle at $r=2$ with $C=(1,1,1)$, one fixed integer sum lift per column, and separate projection onto a fixed tuple of local quadratic scores, each lift holds at most $\lfloor(3Q^2+1)/4\rfloor$ triples (the counts for a sum of two digits are $1,2,\dots,Q,\dots,2,1$, whose maximum window of length $Q$ is $\lfloor(3Q^2+1)/4\rfloor$, equal to $3Q^2/4$ for even $Q=2^a$), losing at least $b\log(4/3)$ bits relative to $2ab$. Holding columns $2,\dots,b$ fixed, any single vertex's quadratic score in column~$1$ has nonzero mixed coefficient~$2$ and degree at most~$2$, admitting at most $2Q$ pairs (if degree $j\in\{1,2\}$ in the second variable, its leading coefficient has degree $\le 2-j$ in the first, leaving $\le 2-j$ exceptional first values with $Q$ solutions and $\le j$ solutions for all other values) and hence losing at least $a-1$ bits. Including $2(n-ab)$ bits for any unused input bits when $ab<n$, the total bit loss relative to $2n$ is at least $2(n-ab)+\max(b\log(4/3),a-1)=\Omega(\sqrt{n})$ in this protocol family.
\end{remark}

We now prove Theorem~\ref{thm:finite-cuts}(c), starting with a self-contained tripartite regularity and triangle-counting lemma (cf.\ Fox~\cite{Fox2011} for sharper bounds).

\begin{lemma}[Tripartite triangle-counting lemma]\label{lem:tripartite-removal}
For every $\gamma>0$ there exists $c_\gamma>0$ such that every tripartite graph on vertex classes $X,Y,Z$ of size $s$ containing at least $\gamma s^2$ edge-disjoint triangles contains at least $c_\gamma s^3$ triangles.
\end{lemma}

\begin{proof}
Fix $0<\epsilon<1/4$ with $14\epsilon<\gamma$. Call a pair of cells $(A,B)$ from different classes $\epsilon$-\emph{regular} if every $A'\subseteq A, B'\subseteq B$ with $|A'|\ge\epsilon|A|,|B'|\ge\epsilon|B|$ satisfy $|d(A',B')-d(A,B)|\le\epsilon$, where $d(A,B)$ is edge density. Start with the trivial partition $\{X\},\{Y\},\{Z\}$ and track the energy $\mathcal{E}=\sum_{\{A,B\}} |A||B| d(A,B)^2 / s^2 \le 3$ over unordered cross-class cell pairs. Whenever a partition is refined, the energy gain on each old pair $(A,B)$ equals $(|A||B|/s^2)$ times the weighted variance of the sub-pair densities (whose weighted mean is $d(A,B)$). If irregular pairs have total weight $\sum |A||B|/s^2 > \epsilon$, simultaneously refine every cell by all witnessing subsets of all its irregular incident pairs (taking $m$ cells to at most $m2^m$). On each irregular pair $(A,B)$, the witnessing rectangle $(A',B')$ has relative weight at least $\epsilon^2$ and density differing from $d(A,B)$ by more than $\epsilon$, contributing variance at least $\epsilon^2\cdot\epsilon^2=\epsilon^4$; hence $\mathcal{E}$ increases by at least $\epsilon^5$. The process terminates in at most $\lfloor 3/\epsilon^5\rfloor$ steps with at most a constant $M=M(\epsilon)$ total cells across all three classes.

Delete all edges belonging to irregular pairs (at most $\epsilon s^2$), all edges in pairs of density $<3\epsilon$ (at most $3\cdot 3\epsilon s^2=9\epsilon s^2$), and all edges incident to cells of size $<\epsilon s/M$ (at most $M\cdot(\epsilon s/M)\cdot 2s = 2\epsilon s^2$). The total number of deleted edges is at most $(\epsilon+9\epsilon+2\epsilon)s^2 = 12\epsilon s^2 < \gamma s^2$, so at least one triangle of the edge-disjoint family survives. Its three cells $A\subseteq X, B\subseteq Y, C\subseteq Z$ each have size $\ge \epsilon s/M$ and all three pairs are $\epsilon$-regular of density $\ge 3\epsilon$. All but at most $2\epsilon|A|$ vertices $x\in A$ have at least $2\epsilon|B|$ neighbors in $B$ and at least $2\epsilon|C|$ neighbors in $C$ (otherwise the failing subset of size $>\epsilon|A|$ violates $\epsilon$-regularity). For each such $x$, its neighborhoods in $B$ and $C$ have edge density at least $3\epsilon-\epsilon=2\epsilon$, yielding at least $(1-2\epsilon)(2\epsilon)^3 |A||B||C| \ge (1-2\epsilon)(2\epsilon)^3(\epsilon/M)^3 s^3$ triangles.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite-cuts}(c)]
Suppose for contradiction that on the all-recipient binary Bell triangle along a subsequence of $s=2^n\to\infty$, there exist successful $\SEP$ branches satisfying the $b$-sparsity hypothesis ($b\ge 1$) with $K=\Omega(s^2)$, $p=\Omega(1/s)$, and $F\to 1$.

\emph{Step 1: Reduction to normalized arrays.}
On the maximally mixed comparison input across all three Bell edges, let $u_z$ be the branch weight ($\sum_z u_z\le 1$) and normalize the three local Kraus matrices of branch $z$ to Frobenius norm $s$, yielding unnormalized output $\sqrt{u_z}\,s^{-3/2} T^{(z)}$ with
\[
  T^{(z)}_{ijk} = \sum_{x,y,z'\in[s]} A_i(x,y) B_j(x,z') C_k(y,z').
\]
Restricting to branches with branch infidelity at most $\sqrt{1-F}$ retains at least $1-\sqrt{1-F}$ of the successful mass $p=\Omega(1/s)$, so by $\sum u_z\le 1$ there exists a branch with fidelity $1-o(1)$ and $\|T\|_F^2 \ge cs^2$ for a fixed constant $c>0$. Relabel the two $b$-sparse parties as $B$ and $C$ (dropping the superscript $(z)$). Writing $I_{ijk}=\one_{i=j=k}$ and adjusting a global phase, we have
\[
  \|T - \alpha I\|_F = o(\alpha\sqrt{K}), \qquad \alpha = \|T\|_F/\sqrt{K} = \Omega(1),
\]
since the cut bound $KF\le s^2$ gives $K\le(1+o(1))s^2$. Moreover, because $\|A\|_F=\|B\|_F=\|C\|_F=s$ and $K=\Omega(s^2)$, Markov's inequality bounds all three row norms $\|A_i\|_2,\|B_i\|_2,\|C_i\|_2$ by a fixed constant on all but an arbitrarily small fraction of indices $i\in[K]$; on those indices $|T_{iii}|\le\|A_i\|_2\|B_i\|_2\|C_i\|_2=O(1)$ by~\eqref{eq:row-holder}, forcing $\alpha=O(1)$ and $\|T\|_F^2=O(s^2)$.

\emph{Step 2: Projecting away heavy first-party words.}
For each row $i$, list all pairs $(x,y)$ such that $B_i(x,z')\ne 0$ and $C_i(y,z')\ne 0$ for some common $z'$; there are at most $b^2$ such pairs per row. Call a pair $(x,y)$ \emph{heavy} if it appears in more than $M$ rows, where $M$ is a large fixed constant chosen below. There are at most $b^2 K/M$ heavy pairs; project the first output space away from the span of the columns of $A$ indexed by heavy pairs. This preserves $\|A\|_F\le s$, keeps $\|T\|_F^2=O(s^2)$, and changes $T$ from $\alpha I$ by at most $(b/\sqrt{M}+o(1))\alpha\sqrt{K}$ in Frobenius norm (since the first-party marginal of $K^{-1/2}I$ is uniform). Choosing $M$ and a row-norm cutoff $L$ sufficiently large leaves a positive-density set of indices $i$ ($\Omega(s^2)$ rows) on which $|T_{iii}|\ge c_0 > 0$ and $\max(\|A_i\|_2,\|B_i\|_2,\|C_i\|_2)\le L$. Keep $A,T$ for these projected arrays.

\emph{Step 3: Finite lists, slots, and coefficient boxes.}
In each retained row $i$, record only entries of $A_i$ with modulus at least $\rho>0$, where $b^2 L^2 \rho < c_0/(100b^2)$; there are at most $L^2/\rho^2$ such entries per row, and omitting smaller entries of $A$ changes $T_{ijk}$ by at most $b^2 L^2\rho$ on \emph{any} triple $(i,j,k)$ of retained rows (by $b$-sparsity at $B,C$ and Cauchy--Schwarz). Record all nonzero entries of $B_i$ and $C_i$ (at most $b$ each). Pass to a positive-density subfamily of $\Omega(s^2)$ retained rows sharing identical list sizes and identical within-row equality patterns among all $x,y,z'$ coordinate \emph{slots} (a slot is a variable position in a list entry, e.g., the $x$-coordinate of the second entry of $B$). Partition the bounded complex entry values into finitely many boxes so small that varying each of the three factors inside its box changes any triple product by at most $c_0/(100b^4)$, and pass to a positive-density subfamily with a common box pattern.

A \emph{diagonal term} is a choice of one list entry from each of $A,B,C$ whose coordinates match in $x,y,z'$ (at most $b^2$ terms, since $B,C$ have at most $b$ entries each). Choose a fixed occurrence of each matched variable as its \emph{reference slot} (its other occurrence takes the same value throughout the Step~3 family). By column sparsity of $B,C$, each value of a reference slot occurs in at most $bs$ rows; its pair $(x,y)$ occurs in at most $M$ rows (by Step~2), and $(x,z'),(y,z')$ occur in at most $b$ rows each.

\emph{Step 4: Frequent versus rare coincidences and common dictionaries.}
For each variable $v\in\{x,y,z'\}$ and each ordered pair of slots $(a,d)$ with $a$ a reference slot and $d$ any slot of variable $v$, record the multiplicity of the pair $(a(i),d(i))$ over the fixed Step~3 subfamily (all multiplicities below are measured before further thinning). Processing the finitely many pairs $(a,d)$ sequentially, pass to a subsequence of $s$ and a positive-density subfamily on which every ordered pair $(a,d)$ is either:
\begin{itemize}
\item \emph{frequent}: on every retained row $i$, the original multiplicity of $(a(i),d(i))$ is at least $\delta s$ (with a single common constant $\delta>0$); or
\item \emph{rare}: the maximum of those original multiplicities over retained rows is $o(s)$.
\end{itemize}
(At each step, if some fixed $\delta'>0$ survives on positive density along a subsequence, keep those rows; otherwise discard exceptional rows using a threshold tending to zero slowly enough to preserve density.)

For any fixed reference slot $a$ and value $u$, each frequent destination slot $d$ has at most $bs/(\delta s)=b/\delta$ frequent values paired with $u$. Form \emph{one common dictionary} for $(a,u)$ by taking the set union over all frequent destination slots $d$ of their frequent values paired with $u$, sorted in strictly increasing order without duplicates (bounded length). Thin again to a positive-density subfamily where every frequent destination slot $d$ occupies a fixed dictionary position across all retained rows. Then whenever two retained rows agree on the reference slot $a$, two frequent destination slots $d_1,d_2$ evaluated on those rows agree if and only if their fixed dictionary positions agree---equivalently, if and only if $d_1(i_0)=d_2(i_0)$ on a fixed representative retained row $i_0$.

On reference slots of a fixed variable, frequency is an equivalence relation: symmetry is immediate from joint multiplicity; reflexivity holds because a rare self-pair $(a,a)$ covers at most $s\cdot o(s)=o(s^2)$ rows; transitivity holds because if $(a_1,a_2)$ and $(a_2,a_3)$ are frequent, composing their bounded dictionaries leaves $O(1)$ possible $a_3$-values per $a_1$-value, so rarity of $(a_1,a_3)$ would cover at most $s\cdot O(1)\cdot o(s)=o(s^2)$ rows, contradicting positive density. Partition the diagonal terms into equivalence classes by equivalence in all three variables. Since the sum of all retained diagonal terms on a representative row has modulus at least $c_0 - b^2 L^2\rho$ and there are at most $b^2$ terms, at least one equivalence class $\mathcal{G}$ has sum of modulus at least $(c_0 - b^2 L^2\rho)/b^2$. Fix one term of $\mathcal{G}$ as reference, with values $(x_i,y_i,z'_i)$ on row $i$.

\emph{Step 5: Spurious triangles survive cancellation.}
Greedily select a maximal edge-disjoint subfamily of the triangles $(x_i,y_i,z'_i)$ across the retained rows. Because each pair $(x,y)$ occurs at most $M$ times and $(x,z'),(y,z')$ at most $b$ times each, each selected triangle eliminates at most $M+2b$ others, leaving $\Omega(s^2)$ edge-disjoint triangles. By Lemma~\ref{lem:tripartite-removal}, the tripartite graph formed by their edges contains $\Omega(s^3)$ triangles. Each triangle uniquely determines a triple of retained rows $(i,j,k)$ contributing its edges $(x,y)$, $(x,z')$, and $(y,z')$ respectively; at most $O(s^2)$ of these triples are diagonal ($i=j=k$).

For any triple of list slots across $(i,j,k)$, any required variable coincidence involving a \emph{rare} destination slot (relative to the shared reference variable on that edge) occurs on only $o(s^3)$ of these triangles: for instance, on the shared reference $x$ between rows $i$ and $j$, fix either opposite row (even if both slots are rare); this leaves at most $o(s)$ choices for the rare-side row matching both the reference $x$ and the prescribed destination value (by the Step~3 joint count), and the two edges determine the triangle; summing over $O(s^2)$ choices of the opposite row and finitely many slot triples gives $o(s^3)$. Outside this $o(s^3)$ exceptional set, every contributing term in $T_{ijk}$ uses frequent destinations at both ends of all three shared variables, so by the common dictionaries its coordinate equalities hold if and only if they hold on the representative row $i_0$. In particular, every diagonal term outside $\mathcal{G}$ differs from the chosen reference in at least one variable's equivalence class, hence has a rare slot in that variable and does not contribute, whereas every term in $\mathcal{G}$ has all slots frequent and all representative equalities satisfied. Thus the surviving contributions to $T_{ijk}$ are precisely the terms of $\mathcal{G}$, up to coefficient-box error at most $b^2\cdot c_0/(100b^4)$ and omitted $A$-tail at most $b^2 L^2\rho$, giving
\[
  |T_{ijk}| \ge \frac{c_0 - b^2 L^2\rho}{b^2} - \frac{c_0}{100b^2} - b^2 L^2\rho > \frac{c_0}{2b^2}
\]
on $\Omega(s^3)$ triples $(i,j,k)$, contradicting $\|T\|_F^2=O(s^2)$.
\end{proof}

\begin{remark}[Questions not resolved here]\label{rem:open-problems}
Three natural questions are not resolved here: (1)~determining the exact capacities inside the two intervals $33/10\le C_{\CKA}=C_{\GHZ}^{\LOCC}\le C_{\GHZ}^{\SEP}\le 66/19$ (twelve-site three-helper Bell network) and $23/6\le C_{\CKA}=C_{\GHZ}^{\LOCC}\le C_{\GHZ}^{\SEP}\le 43/11$ ($H_8$); (2)~characterizing the full three-terminal surface when the helper graph contains cycles; and (3)~determining the optimal unrestricted positive-cost sublinear overhead on the binary Bell triangle between the $1$-bit gap of Theorem~\ref{thm:finite-cuts}(a) and the constructive $O(\sqrt{n})$ overhead of Theorem~\ref{thm:all-recipient}(d) (in particular, whether $O(\log n)$ is achievable using dense local maps).
\end{remark}

\section{Exact symbolic verification and reproducibility}\label{sec:verify}

The standalone script \texttt{verify\_paperA.py} checks the following selected finite instances and algebraic identities. The proofs in the text supply the general protocols, converse arguments, and limiting steps. The script depends exclusively on the Python~3.9 or newer standard library (using \texttt{fractions.Fraction} and an exact Gaussian-rational $\QQ(\iu)$ arithmetic class, with zero floating-point operations or tolerances), refuses to run with assertions disabled (\texttt{-O}), and exits with status~$0$ and terminal line \texttt{PASS} when invoked via
\begin{center}
  \texttt{python3 -B verify\_paperA.py}
\end{center}
Specifically, \texttt{verify\_paperA.py} checks:
\begin{enumerate}
\item \emph{Sparse PSD star-check ranks (Appendix~\ref{app:sparse-psd}).} $18$ full-star rank instances on $15$ topologies (including $K_4,K_5$, doubled $C_4$, $K_{2,3}$, Fano plane, cyclic $3$- and $4$-uniform hypergraphs, tight cuts, parallel edges, and $H_8$ at $r=3,4$), verifying integer Gram matrices $\Sigma=C^\top C$, all $d\times d$ complementary minors, local star-check dimensions, witness partitions, and nonempty bilinear relation tests~\eqref{eq:app-rel} modulo $1000003$ (where five cases---Fano at $r=2$, cyclic $3$-uniform, cyclic $4$-uniform, $K_5$ tight cut, and $H_8$ at $r=3$---have both relation and annihilator spaces nonempty). Every complement has at most $d$ columns and is independent modulo $P$ by extension to a $d$-minor; using those pivots over $\QQ$ gives local kernel bases with denominators prime to $P$ reducing to the computed ones, so the nonzero stacked minor lifts and the witness partition in the script bounds the rational rank from above. The script also runs a separate exact rational relation test over $\QQ$ on two disjoint triangles of pair stars (full two-dimensional bases of relations and annihilators), and checks the Step~B Schur-complement tangent curve~\eqref{eq:app-schur}--\eqref{eq:app-tangent} over $\QQ$ (rank, PSD factorization, and sparsity at four rational parameters, exact derivative and curvature $H''(0)=10I_2$ at zero, and nonlinearity at $1/7$).
\item \emph{One-shot $\SEP$ and integer/recursive protocols (Sections~\ref{sec:model}--\ref{sec:all-recipient}).} A non-real $\QQ(\iu)$ mixed rank-$2$ trace-decreasing $\SEP$ instrument on the Bell triangle verifying Theorem~\ref{thm:all-recipient}(a); basis-word DP selection and inverse indexing for $Q=3,b=2$ (with helper Bell-swap composition); a small $Q=8,b=1$ box with corrected teleportation matrices up to a common scalar; a signed five-site carry enumeration ($p=1/65536$); three rounds of nine-site support intersection; three column-width examples; and six two-input modular-wrap tests rejecting the invalid code $(6,0)$ on inputs $(4,4)$.
\item \emph{Group bounds, pure Bell separations, and helper thresholds (Section~\ref{sec:helpers}).} Windmill partitions and helper-path invariance; local color partition certificates, equality partitions, announcement weights, and tight fractional covers for the three-group Bell family ($g\in\{3,4,5,8,16\}$); complex $\QQ(\iu)$ group rows with parallel helpers and non-real Schmidt bases verifying both group inequalities of Theorem~\ref{thm:helpers}(a); one four-site expected set-draw count; $\FF_2$ local linear announcements (with star-locality checks), forest couplings, edgewise bounds behind~\eqref{eq:neg-cover-bound}, and paired-plane Fourier-to-GHZ conversion.
\item \emph{Crossed family $H_8(w)$ (Section~\ref{sec:crossed}).} One non-real $\QQ(\iu)$ helper tensor saturating crossing ranks $(4,8)$, complex Hermitian projectors $P_u\ne P_u^\top$, exact Hermitian Schur-complement certificates for Lemma~\ref{lem:weighted-crossing} on a separate weighted-contraction test array, four direct comparison-input probabilities against the normalized weights $u_z, u_z q_z, u_z\|(G_A\otimes I)\phi\|^2, u_z q_z\|(G_A\otimes I)\phi\|^2$ on one record with a non-diagonal $J_{B'}$ (verifying nonzero unequal-output $i_B\ne i_{B'}$ amplitudes, exact agreement of $M$ with the equal-output projection $\Pi_{\mathrm{eq}}\psi$, and both crossing bounds~\eqref{eq:basic-h8} and~\eqref{eq:sharp-h8} with $0<\mathrm{hit}\le p\le 1$), partition sweeps for $m_B\in\{1,2,3\}$ at $w\in\{3/2,2,3\}$, connectivity and edge loads of the six half-weight terminal Steiner trees and three residual paths, the $16$ nonzero unnormalized Bell-label sums, their signs and two-label decodability, and time-sharing arithmetic at $w\in\{3/2,2,5/2,3\}$.
\item \emph{Private states, conference keys, and catalysis (Section~\ref{sec:cka-catalysts}).} Label-controlled Fourier erasure on non-real entangled shields with nonlocal twists and a degenerate local marginal; real integer two-support moments for $h=1,2,3$ and complex fourth-moment tests (for scalar $(1,\iu)$ and vector slices) against the real-part formula; a clipped $(1/2,1/4,1/4)$ mixture of two pairs; a $\nu=2$ entangled four-party catalyst example reused across $j=1,2,3$ runs; two scalar violations of the proposed single-$L$ bound; repetition inequalities at $l=2,3,4$; and binary label correction for the nine weight-one positions using three $3\times 3$ offset transforms followed by one three-bit phase transform.
\item \emph{Finite-length cut and triangle obstructions (Section~\ref{sec:finite-cuts}).} A non-real $\QQ(\iu)$ $K=5$ pencil with a rank-at-most-one hyperplane and three singular-value tests for Lemma~\ref{lem:pencil}; the non-real Bell-triangle gap~\eqref{eq:triangle-gap} with one rank-one reshape and a rank-two contracted triangle slice; the $(20,20,20;31)$ leaf network ternary progression mask; a finite Behrend sphere mask; the $s=8$ shifted quadratic-degeneration score histogram, leading/adjacent-plane counts, and normalized leakage~\eqref{eq:degen-mass} at $\epsilon=1/2$; and a two-tag Latin-square toy with coefficients $-1,2$ testing aggregate squared norms.
\end{enumerate}

\appendix
\section{Real sparse positive semidefinite matrices and local check ranks}\label{app:sparse-psd}

To make the achievability arguments of Section~\ref{sec:all-recipient} completely self-contained, we prove the real sparse positive semidefinite star-check rank theorem used there. The companion paper~\cite{QianRank2026} contains this theorem and extends it to arbitrary subspace families on affine Hermitian slices. Throughout this appendix all vector spaces are real and finite-dimensional, orthogonality is Euclidean, and a graph prescribes \emph{allowed} off-diagonal entries of a symmetric matrix (allowed entries may still vanish).

\begin{apptheorem}[Real sparse PSD star-check rank theorem]\label{thm:sparse-psd-app}
Let $G$ be a simple graph on $m$ coordinates, let $0\le r\le m$ be an integer, and set $d=m-r$. Let $\{S_i\}_{i\in I_0}$ be a finite indexed family of cliques of $G$ (called \emph{stars}; repeated cliques are permitted, and the stars need not cover the vertices or edges of $G$). When $d>0$, assume the connectivity condition
\begin{equation*}\label{eq:app-G}
  G[L]\text{ is connected whenever } L\subseteq [m],\ |L|>d. \tag{G}
\end{equation*}
For $d=0$ impose no graph condition. Then there exists an \emph{integral} $d\times m$ matrix $C$ of rank~$d$, with every $d$ columns linearly independent and Gram matrix $\Sigma=C^\top C$ vanishing on every pair of distinct nonadjacent coordinates, such that for any $m\times r$ basis matrix $B$ of $\ker C$, writing $E_S\subseteq\RR^m$ for the coordinate subspace supported on $S$ and $U_S=E_S\cap\ker B^\top=E_S\cap\im\Sigma$, we have simultaneously for \emph{every} subset $I\subseteq I_0$:
\begin{equation}\label{eq:app-main}
  \dim\sum_{i\in I} U_{S_i}
  = \min_{\pi\vdash I}\sum_{J\in\pi}\Bigl(\Bigl|\bigcup_{i\in J} S_i\Bigr| - r\Bigr)_+,
\end{equation}
where the empty partition costs~$0$. Conversely, when $d>0$, condition~\eqref{eq:app-G} is necessary even for the orthogonality and column-independence requirements alone.

In particular, for a finite multihypergraph on $V$ ($|V|\ge 2$) with $m$ nonempty hyperedge copies, let $G$ join intersecting copies and let $S_i=\{e:i\in e\}$ ($i\in V$). For every integer $0\le r\le \lambda$ (the unweighted minimum cut of the multihypergraph), condition~\eqref{eq:app-G} holds and~\eqref{eq:app-main} for $I=V$ becomes
\begin{equation}\label{eq:app-hypergraph}
  h = \dim\sum_{i\in V} U_{S_i}
    = \min_{\pi\vdash V}\sum_{J\in\pi}\Bigl(\Bigl|\bigcup_{i\in J} S_i\Bigr| - r\Bigr)
    = m - r - \max_{\pi\vdash V}\bigl[(|\pi|-1)r - c(\pi)\bigr],
\end{equation}
where $c(\pi)=\sum_e (t_e(\pi)-1)$ and the last maximum includes the one-block partition.
\end{apptheorem}

\subsection{Preliminary checks}\label{subsec:app-prelim}

\begin{itemize}
\item \emph{Necessity of~\eqref{eq:app-G}.} If $d>0$ and $L$ with $|L|>d$ splits into nonempty subsets $L_1,L_2$ with no edges between them, then column independence forces their column spans in $\RR^d$ to have dimensions $\min(d,|L_1|)$ and $\min(d,|L_2|)$, whose sum strictly exceeds~$d$. Orthogonal subspaces of $\RR^d$ cannot have dimensions summing above~$d$.
\item \emph{Hypergraph specialization~\eqref{eq:app-hypergraph}.} Removing fewer than $r$ edge copies cannot leave two nonempty groups of surviving edges with no edge in one group intersecting an edge in the other: otherwise the vertex unions of the two groups would be disjoint, defining a nontrivial bipartition of $V$ crossed only by removed copies, contradicting $r\le\lambda$. Hence~\eqref{eq:app-G} holds whenever $d>0$. Every singleton cut gives $|S_i|\ge r$, so every $(\cdot)_+$ drops out. For any partition $\pi\vdash V$, each edge copy $e$ belongs to $\bigcup_{i\in J} S_i$ for precisely $t_e(\pi)$ blocks $J\in\pi$, so $\sum_{J\in\pi}(|\bigcup_{i\in J} S_i|-r) = \sum_e t_e(\pi) - |\pi|r = m + c(\pi) - |\pi|r = (m-r) - [(|\pi|-1)r - c(\pi)]$, proving~\eqref{eq:app-hypergraph} from~\eqref{eq:app-main}.
\item \emph{Extreme cases $d=0$ and $r=0$.} If $d=0$ ($r=m$), take the empty-row $0\times m$ matrix $C$; every $U_{S_i}$ is zero and both sides of~\eqref{eq:app-main} vanish (in~\eqref{eq:app-hypergraph}, $r=m$ forces every copy to meet every vertex). If $r=0$ ($d=m$), take $C=I_m$; then $U_{S_i}=E_{S_i}$, $\sum_{i\in I} U_{S_i}=E_{\bigcup_{i\in I} S_i}$, and the one-block partition attains~\eqref{eq:app-main} for nonempty $I$ (covering disconnected hypergraphs with $\lambda=0$ and $m=0$).
\item \emph{Complementary minors and upper bound.} Assume $0<r<m$ henceforth. Restricting rows of $B$ to $P$ and columns of $C$ to $P^c$, for every $P\subseteq [m]$ with $|P|=r$ we have
\[
  B_P\text{ invertible} \iff C_{P^c}\text{ invertible},
\]
since failure on either side is equivalent to a nonzero vector in $\ker C$ supported on $P^c$. Thus every $r$ rows of $B$ are linearly independent, $\rank(B_S)=\min(r,|S|)$, and $\dim U_S=(|S|-r)_+$. For any representation obeying the independence condition and any partition $\pi\vdash I$, grouping summands inside each block gives $\sum_{i\in J} U_{S_i} \subseteq U_{\bigcup_{i\in J} S_i}$, proving the upper bound ($\le$) in~\eqref{eq:app-main}. Any star $S_i$ of size $<r$ contributes $U_{S_i}=\{0\}$, can stand alone in a partition at cost~$0$, and deleting it from any block cannot increase cost; hence we omit stars of size $<r$ without changing either side of~\eqref{eq:app-main}.
\end{itemize}

\subsection{Step A: Orthogonal representations in general position}\label{subsec:app-stepA}

We construct rational general-position orthogonal representations via a self-contained polynomial-identity adaptation of the corrected order-invariance argument of Lov\'asz, Saks, and Schrijver~\cite{LovaszSaksSchrijver1989,LovaszSaksSchrijver2000}, which also proves density of rational witnesses near every real general-position solution. Recall that a nonzero real polynomial cannot vanish on a nonempty open box (by induction on the number of variables), so the simultaneous nonvanishing of finitely many nonzero polynomials is dense and open, with rational points dense therein.

Under~\eqref{eq:app-G}, every vertex $v\in [m]$ has at most $d-1$ distinct nonneighbors (otherwise $v$ together with $d$ nonneighbors forms a disconnected set of size $d+1$). Assign independent variable vectors $x_v\in\RR^d$ ($v\in [m]$). For any total order on a subset $L\subseteq [m]$, define columns $c_v\in\RR^d$ sequentially by
\begin{equation}\label{eq:app-proj}
  c_v = \bigl(I_d - N(N^\top N)^{-1} N^\top\bigr) x_v,
\end{equation}
where $N$ is the matrix whose columns are the already-computed outputs $c_u$ for earlier nonneighbors $u$ of $v$ (using $I_d$ if $N$ is empty), defined wherever each Gram determinant $\det(N^\top N)$ is nonzero. Formula~\eqref{eq:app-proj} is rational with rational coefficients and enforces $c_u^\top c_v=0$ on every nonadjacent pair $\{u,v\}$.

Although the map $(x_v)\mapsto (c_v)$ itself depends on the vertex order, we prove by induction on $s=|L|$ that for every subset $L\subseteq[m]$ of size $s$ and every total order on $L$: (i)~the rational domain of~\eqref{eq:app-proj} contains a nonempty Zariski-open set of seeds; (ii)~generically every $\min(s,d)$ output columns are linearly independent; and (iii)~the set of polynomial identities in the \emph{labelled} outputs $(c_v)_{v\in L}$ (meaning polynomials vanishing identically as rational functions on the domain, equivalently after clearing denominators) is independent of the chosen order.

\emph{Base case $s\le d$.} Distinct standard basis vectors as seeds $x_v$ are pairwise orthogonal, hence fixed by~\eqref{eq:app-proj} in every order with all Gram determinants equal to~$1$ and independent outputs. Thus the minor and denominator nonvanishing tests hold on a nonempty Zariski-open set of seeds. Every linearly independent tuple $(c_v)_{v\in L}$ satisfying the required zeros is fixed when used as its own seeds in any order. Hence any polynomial identity for one order vanishes on all independent outputs of any second order; in the second order, the preimage of independent outputs contains the dense open seed set where the independence minor and denominators are nonzero, so clearing denominators proves the identity in the second order as well.

\emph{Inductive step $s>d$.} Fix a last vertex $v\in L$. By the induction hypothesis on the prefix $L\setminus\{v\}$, its generic outputs have every $d$ columns independent; since $v$ has at most $d-1$ nonneighbors in $L\setminus\{v\}$, the columns of $N$ are generically independent, so $\det(N^\top N)\not\equiv 0$ and the domain is nonempty Zariski-open. Given any polynomial $F$ in the $s$ labelled outputs, substitute~\eqref{eq:app-proj} for $c_v$ alone and multiply by a sufficient power of $\det(N^\top N)$. Because both $\det(N^\top N)$ and $N\adj(N^\top N)N^\top$ are invariant under column permutations of $N$ (conjugating $N^\top N$ by a permutation matrix), the resulting polynomial in the fresh seed $x_v$ has coefficients that are polynomials purely in the labelled prefix outputs $(c_u)_{u\in L\setminus\{v\}}$, with no dependence on the prefix order. Hence $F$ is an identity if and only if every $x_v$-coefficient is a prefix identity, which by induction is independent of the prefix order for fixed last vertex $v$.

If the last two vertices $u,v$ in an order are adjacent in $G$, neither projection uses the other, so interchanging them preserves the labelled outputs on their common nonempty domain. To change the last vertex from $v$ to an adjacent vertex $u\in L$, permute the prefix so $u$ is penultimate and interchange $u,v$. Since $G[L]$ is connected by~\eqref{eq:app-G} ($s>d$), walking along a path in $G[L]$ transfers order independence of identities to any last vertex in $L$. Finally, for any $d$-subset $D\subseteq L$, choose an order placing $D$ first; by the base case, $\det(C_D)\not\equiv 0$ on the dense domain, so $\det(C_D)$ is not an identity in \emph{any} order. Multiplying these $\binom{s}{d}$ nonzero rational functions proves simultaneous general position, completing the induction.

\emph{Density of rational witnesses near every real general-position solution.} Fix any real general-position solution $C_*$ and any order on $[m]$. Evaluating~\eqref{eq:app-proj} at the self-seed tuple $x_v=(C_*)_{:,v}$, every earlier nonneighbor list $N$ has independent columns, so every $\det(N^\top N)>0$ and~\eqref{eq:app-proj} fixes each column by orthogonality. By continuity of determinants, cofactors, and projections, the sequential rational map is continuous on an open neighborhood of the self-seed tuple on which all Gram determinants and all $d\times d$ minors stay nonzero. Picking rational seeds in arbitrarily small neighborhoods of $C_*$ produces rational general-position solutions converging to $C_*$.

\subsection{Step B: Simultaneous open set and smooth Schur-complement tangents}\label{subsec:app-stepB}

Let $\cX$ be the locus of real $m\times m$ PSD matrices $\Sigma$ of rank~$d$ vanishing on every nonedge of $G$ and having all $d\times d$ principal minors strictly positive. Diagonalizing $\Sigma$ and taking square roots of its $d$ positive eigenvalues expresses $\Sigma=C^\top C$ with $C\in\RR^{d\times m}$ of rank~$d$; each $d\times d$ principal minor equals the square of the corresponding $d\times d$ minor of $C$, so $\cX$ is precisely the image of real general-position Gram factors.

If all stars have size $<r$, both sides of~\eqref{eq:app-main} vanish and Step~A already provides a rational factor. Otherwise, fix an $r$-element subset $P\subseteq S_{i_0}$ inside one retained star $S_{i_0}$ ($|S_{i_0}|\ge r$) and set $Q=P^c$ ($|Q|=d$). Ordering coordinates as $(P,Q)$, every $\Sigma\in\cX$ takes the block form
\begin{equation}\label{eq:app-schur}
  \Sigma = \begin{pmatrix} H & X \\ X^\top & Z \end{pmatrix}, \qquad
  Z\succ 0, \qquad L = Z^{-1} X^\top, \qquad
  H = X Z^{-1} X^\top, \qquad B = \begin{pmatrix} I_r \\ -L \end{pmatrix}.
\end{equation}
Indeed, invertible block elimination produces diagonal blocks $H-XZ^{-1}X^\top$ and $Z\succ 0$, so $\rank(\Sigma)=d$ forces $H=XZ^{-1}X^\top$ and $\ker\Sigma=\im B$. For each retained star $S_i$ ($|S_i|\ge r$), fix an $r$-subset $P_i\subseteq S_i$. Since $B_{P_i}$ is invertible everywhere on $\cX$, giving coordinates on $S_i\setminus P_i$ the standard basis vectors and solving $a_{P_i} = -(B_{P_i}^\top)^{-1} B_{S_i\setminus P_i}^\top a_{S_i\setminus P_i}$ (with zeros outside $S_i$) defines a smooth rational basis matrix $N_i(\Sigma)$ for $U_{S_i}$ (empty matrix if $|S_i|=r$).

For each subfamily $I$ of retained stars, the concatenated matrix $N_I=[N_i]_{i\in I}$ attains a maximum integer rank on the nonempty locus $\cX$; choose one witnessing minor (determinant~$1$ if rank~$0$). Fix a vertex order from Step~A. Because Step~A's rational seed map covers all of $\cX$ via self-seeds, each chosen minor pulls back to a rational function on seed space with nonzero numerator. Multiplying all numerators, denominators, and Step~A's domain/general-position tests gives a single nonzero polynomial on seed space whose nonvanishing locus is dense near every self-seed tuple and contains rational seeds. Thus the intersection $\cO\subseteq\cX$ of the relative open sets where all chosen minors are nonzero is nonempty, relatively Euclidean open, dense in $\cX$, contains rational witnesses $\Sigma=C^\top C$, and simultaneously maximizes $\dim\sum_{i\in I} U_{S_i}$ for every $I$. (The general-position restriction in $\cX$ is essential: on $K_3$ with $m=3,r=1$ and star $S=\{1\}$, $\diag(1,1,0)$ gives $\dim U_S=1$, whereas rotating the kernel slightly drops it to~$0$.)

Because $P\subseteq S_{i_0}$ is a clique of $G$, every entry of the $P\times P$ block $H$ is allowed. Hence the allowed entries of $X$ and $Z$ (one variable per symmetric pair) serve as free smooth coordinates on $\cX$, subject only to open positivity and minor conditions, with $H=XZ^{-1}X^\top$ determined by~\eqref{eq:app-schur}.

Let $\cL$ be the vector space of real symmetric $m\times m$ matrices vanishing on all nonedges of $G$, and fix $\Sigma\in\cO$. For any $D=\bigl(\begin{smallmatrix}D_{11}&D_{12}\\D_{21}&D_{22}\end{smallmatrix}\bigr)\in\cL$ satisfying $B^\top D B=0$, define for small $|t|$
\[
  Z(t) = Z + t D_{22}, \qquad X(t) = X + t D_{12}, \qquad H(t) = X(t) Z(t)^{-1} X(t)^\top,
\]
and $\Sigma(t)=\bigl(\begin{smallmatrix}H(t)&X(t)\\X(t)^\top&Z(t)\end{smallmatrix}\bigr)$. Because the only nonlinear adjustment lies inside the allowed clique block $P\times P$, $\Sigma(t)\in\cL$. For sufficiently small $|t|$, $Z(t)\succ 0$ and all $d\times d$ principal minors and chosen rank minors stay nonzero by continuity, so $\Sigma(t)$ is a smooth curve in $\cO$ of rank~$d$. Differentiating $Z(t)Z(t)^{-1}=I$ gives $(Z^{-1})'(0)=-Z^{-1}D_{22}Z^{-1}$, whence
\begin{equation}\label{eq:app-tangent}
  H'(0) = D_{12} L + L^\top D_{21} - L^\top D_{22} L = D_{11} - B^\top D B = D_{11},
\end{equation}
so $\Sigma'(0)=D$. Conversely, differentiating $\Sigma(t)B(t)=0$ along any curve in $\cO$ and multiplying on the left by $B^\top$ yields $B^\top \Sigma'(0) B=0$. Thus the tangent space to $\cO$ at $\Sigma$ is precisely $\{D\in\cL : B^\top D B=0\}$.

\subsection{Step C: Differentiating a relation}\label{subsec:app-stepC}

Fix $\Sigma\in\cO$, any subfamily $I$ of retained stars, any linear relation $a_i\in U_{S_i}$ ($i\in I$) with $\sum_{i\in I} a_i=0$, and any annihilator $w\in(\sum_{i\in I} U_{S_i})^\perp$. Since $w\perp U_{S_i}$, we have $w|_{S_i}\perp \ker(B_{S_i}^\top)$ in $\RR^{S_i}$; because $B_{S_i}$ has full column rank~$r$, there exists a unique $z_i\in\RR^r$ with $w|_{S_i}=B_{S_i} z_i$. We prove the bilinear relation identity
\begin{equation}\label{eq:app-rel}
  W := \sum_{i\in I} a_i z_i^\top = 0.
\end{equation}

Along any Step~B curve $\Sigma(t)\in\cO$ through $\Sigma(0)=\Sigma$ with tangent $D=\Sigma'(0)\in\cL$ ($B^\top D B=0$), the concatenated basis matrix $N_I(t)$ has constant rank $\rho=\dim\sum_{i\in I} U_{S_i}(t)$ near $t=0$. Write $a_i=N_i(0) u_i$ and choose a $\rho\times\rho$ invertible pivot minor of $N_I(0)$. Holding the nonpivot entries of the concatenated vector $u$ constant and solving the $\rho$ pivot rows of $N_I(t)u(t)=0$ for the pivot entries by matrix inversion yields smooth vectors $a_i(t)=N_i(t)u_i(t)\in U_{S_i}(t)$ (for $\rho=0$, keep $u$ constant) with $a_i(0)=a_i$ and $\sum_{i\in I} a_i(t)=0$ identically (since the pivot rows span the row space by constant rank).

Holding $w$ and $z_i$ fixed at $t=0$, since $\dot{a}_i(0)$ is supported on $S_i$ and $B(t)^\top a_i(t)=0$, differentiating at $t=0$ gives
\[
  0 = \sum_{i\in I} w^\top \dot{a}_i
    = \sum_{i\in I} z_i^\top B^\top \dot{a}_i
    = -\sum_{i\in I} a_i^\top \dot{B} z_i
    = -\langle W, \dot{B}\rangle_F,
\]
where $\langle U,V\rangle_F = \tr(U^\top V)$. Since $B^\top W = \sum_{i\in I}(B^\top a_i)z_i^\top = 0$, every column of $W$ lies in $(\ker\Sigma)^\perp=\im\Sigma$, so there exists $Y\in\RR^{m\times r}$ solving $\Sigma Y=W$. Differentiating $\Sigma(t)B(t)=0$ gives $\Sigma\dot{B}=-DB$, hence
\[
  0 = \langle \Sigma Y, \dot{B}\rangle_F = \langle Y, \Sigma\dot{B}\rangle_F = -\langle Y, DB\rangle_F
\]
for every $D\in\cL$ with $\Phi(D):=B^\top D B = 0$. Therefore the linear functional $D\mapsto\langle Y,DB\rangle_F$ on $\cL$ vanishes on $\ker\Phi$ and factors as $\langle Y,DB\rangle_F = g(\Phi(D))$ for a linear functional $g$ on $\im\Phi\subseteq\Sym_r(\RR)$. Extend $g$ to all of $\Sym_r(\RR)$ by setting it to~$0$ on $(\im\Phi)^\perp$, and represent $g(H)=\langle T,H\rangle_F$ by a symmetric matrix $T\in\Sym_r(\RR)$. Since $\langle BT,DB\rangle_F = \tr(T^\top B^\top DB) = \langle T,\Phi(D)\rangle_F$, replacing $Y$ by $\widetilde{Y}=Y-BT$ preserves $\Sigma\widetilde{Y}=W$ while ensuring $\langle\widetilde{Y},DB\rangle_F=0$ for \emph{all} $D\in\cL$.

For each $i\in I$, $S_i$ is a clique, so $\cL$ contains every symmetric matrix supported on $S_i\times S_i$. Testing $\langle\widetilde{Y},DB\rangle_F=\tr(\widetilde{Y}_{S_i}^\top D_{S_i} B_{S_i})=0$ over all symmetric $D_{S_i}$ forces the symmetric part of $\widetilde{Y}_{S_i} B_{S_i}^\top$ to vanish:
\[
  \widetilde{Y}_{S_i} B_{S_i}^\top + B_{S_i} \widetilde{Y}_{S_i}^\top = 0.
\]
Right-multiplying by $a_i|_{S_i}$ kills the first term (as $B_{S_i}^\top a_i|_{S_i}=0$) and leaves $B_{S_i}\widetilde{Y}^\top a_i=0$; full column rank of $B_{S_i}$ forces $\widetilde{Y}^\top a_i=0$ for every $i\in I$. Consequently,
\[
  \|C\widetilde{Y}\|_F^2 = \tr(\widetilde{Y}^\top\Sigma\widetilde{Y})
  = \langle\widetilde{Y}, W\rangle_F
  = \sum_{i\in I} z_i^\top \widetilde{Y}^\top a_i = 0,
\]
whence $C\widetilde{Y}=0$ and $W=C^\top C\widetilde{Y}=0$, proving~\eqref{eq:app-rel}.

\subsection{Step D: Minimal dependent collections and partition recovery}\label{subsec:app-stepD}

Fix $\Sigma\in\cO$ and any subset $I$ of retained stars. For $J\subseteq I$, put $S_J=\bigcup_{i\in J} S_i$ and $L_J=\sum_{i\in J} U_{S_i}$, and call a block $J$ \emph{saturated} if $L_J=U_{S_J}$. Start with the partition of $I$ into singletons, each of which is saturated.

If the block subspaces $\{L_J\}$ are not in direct sum, select an inclusion-minimal dependent collection $\mathcal{D}$ of blocks: there exist vectors $a_J\in L_J$ ($J\in\mathcal{D}$), not all zero, with $\sum_{J\in\mathcal{D}} a_J=0$. By minimality of $\mathcal{D}$, every $a_J\ne 0$. Moreover, any scalar relation $\sum_{J\in\mathcal{D}}\alpha_J a_J=0$ must have all $\alpha_J$ equal: fixing $J_0\in\mathcal{D}$ and subtracting $\alpha_{J_0}$ times $\sum_{J\in\mathcal{D}} a_J=0$ yields a relation omitting $J_0$, forcing $(\alpha_J-\alpha_{J_0})a_J=0$ for all $J\in\mathcal{D}$ by minimality.

Set $I'=\bigcup_{J\in\mathcal{D}} J$ and let $w\in L_{I'}^\perp$. For each $J\in\mathcal{D}$, saturation $L_J=U_{S_J}$ gives $w\perp U_{S_J}$, hence a unique $z_J\in\RR^r$ with $w|_{S_J}=B_{S_J} z_J$; its restriction to each $i\in J$ gives the unique $z_i=z_J$. Decompose each $a_J=\sum_{i\in J} a_i$ with $a_i\in U_{S_i}$ and apply~\eqref{eq:app-rel} on $I'$ to obtain
\[
  0 = \sum_{i\in I'} a_i z_i^\top = \sum_{J\in\mathcal{D}} a_J z_J^\top.
\]
Each column of this matrix equation is a scalar relation among $\{a_J\}_{J\in\mathcal{D}}$, so all $z_J$ coincide with a single vector $z\in\RR^r$. Thus $w|_{S_{I'}}=B_{S_{I'}} z$, which implies $w\in U_{S_{I'}}^\perp$. Since $L_{I'}\subseteq U_{S_{I'}}$, we conclude $L_{I'}^\perp=U_{S_{I'}}^\perp$ and hence $L_{I'}=U_{S_{I'}}$, so the merged block $I'$ is saturated.

Replacing $\mathcal{D}$ by its union $I'$ strictly reduces the number of blocks while preserving saturation of every block. Repeating until the block subspaces are in direct sum yields a partition $\pi\vdash I$ whose block subspaces satisfy $\dim\sum_{i\in I} U_{S_i} = \sum_{J\in\pi}\dim L_J = \sum_{J\in\pi}\dim U_{S_J} = \sum_{J\in\pi}(|S_J|-r)_+$. Combined with the upper bound from Section~\ref{subsec:app-prelim}, this proves~\eqref{eq:app-main} simultaneously for all $I\subseteq I_0$. Choosing a rational factor $C$ from Step~B whose Gram matrix lies in $\cO$ and multiplying $C$ by a common positive denominator produces the desired integral witness, completing the proof of Theorem~\ref{thm:sparse-psd-app}.

\begingroup
\raggedright
\bibliographystyle{plainnat}
\bibliography{refs}
\endgroup
\end{document}